\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=17mm,right=17mm,top=22mm,bottom=22mm,
            includeheadfoot,headsep=5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,graphicx,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Restricted transport in permutohedron face lattices},pdfauthor={Giovanni Rossi}}
\newcommand{\g}{\gamma}
\newcommand{\st}{\preceq_{\rm st}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\pos}[1]{[#1]_+}
\newtheorem{mainresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Sset}{\mathcal S}
\newcommand{\Tset}{\mathcal T}

\newcommand{\St}[2]{\left\{\begin{matrix}#1\\#2\end{matrix}\right\}}
\newcommand{\Sta}[2]{\left\{\begin{matrix}#1\\#2\end{matrix}\right\}_{\!\geq2}}
\newcommand{\Pred}{\operatorname{Pred}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\barh}{\overline h}

\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newtheorem{conjecture}{Conjecture}
\title{Restricted transport in permutohedron face lattices: stochastic interlacing, essential covering relations
and singleton refinements}
\author{Giovanni Rossi\thanks{The present investigation grew out of the aim to provide an accurate reply to a kind email from Andr\'es Aguilera. His gesture of scientific generosity, which stimulated the development of a broader line of research, is most warmly acknowledged. This research combines AI-assisted mathematical exploration with exact arithmetic and reproducible computational verification. The accompanying computational supplement has DOI~\href{https://doi.org/10.5281/zenodo.25840946}{\texttt{10.5281/zenodo.25840946}}.}\\
Independent researcher\thanks{\texttt{roxyjean@gmail.com} ; ORCID 0000-0001-5215-4325}}
\date{\today}
\begin{document}
\maketitle
\vspace{-6mm}
\begin{abstract}
We study transport between uniform distributions on consecutive ranks of
the permutohedron face lattice. We allow a block of an ordered partition
to split only if at least one child is a singleton. For $1\le j\le n-2$,
let $X$ and $Y$ count nonsingleton blocks on the ranks with $j$ and
$j+1$ blocks, respectively. Their laws interlace stochastically if
and only if $2j+1\ge n$. In this range the counts admit a unique
joint law supported on $Y\le X\le Y+1$. We realize it by exhausting
each source and meeting the aggregate demand at each target count.
An exchange-chain argument gives strictly positive transport with both
individual marginals in an explicit range. At the coverage boundary $n=2j+1$, we solve
the partial transport problem for targets with
one or two singletons by an analytical reduction
to finitely many inequalities and network
feasibility problems, verified computationally
using exact arithmetic and independently
checkable flow certificates. In this two-layer problem, both incoming
classes of covers at a specified target composition are indispensable
precisely for $j\ge29$. Their separately attained minimum masses then
have ratio $1:4$, although any one labelled cover in either class can be omitted.
Two further thresholds govern equal division of the remaining supply.
Under equal first-layer commitments, this
rule first fails at $j=53$. Allowing the commitments
to vary postpones the first failure to $j=78$.
\end{abstract}



\section{Introduction and main results}
A probability distribution on a finite set may be regarded as an allocation
of one unit of mass among its elements. When the underlying set is a rank
of a graded poset, its covering relations provide natural channels through
which this mass can flow between consecutive ranks. This observation
motivates the following question:
\begin{quote}
\bfseries\raggedright
Which covering relations of a graded poset are essential for
transporting prescribed probability distributions between consecutive ranks?
\end{quote}

\begin{samepage}
Consider an ordered partition whose first three blocks have sizes
$1,1,3$ and whose remaining blocks all have size two. If a refinement
must produce a singleton, there are just two ways back to a predecessor.
We may merge the two singletons or merge the second singleton with
the block of size three. Can the prescribed masses force us to use both
kinds of merger while leaving us free to omit any one labelled cover?
Theorem~\ref{thm:corner} and Section~\ref{sec:tournaments} give
an affirmative answer.
\par
\end{samepage}

\subsection{From adjacent-rank matchings to restricted transport}
The nonempty faces of the permutohedron on $n$ labels are indexed by
ordered partitions of $[n]=\{1,\ldots,n\}$. A face with $j$ blocks has
dimension $k=n-j$. We direct each cover towards the facet obtained by
splitting one block into two nonempty consecutive blocks. Thus the number
of blocks increases by one and the dimension decreases by one.

The original motivation was the conjecture in~\cite{rossi} that the
smaller of every two consecutive levels can be matched into the larger.
Aguilera proved this conjecture and the Sperner property for the
permutohedron~\cite{aguileraA}. He subsequently established the
corresponding matching theorem for all finite irreducible Coxeter
complexes and proved normalized matching in specified ranges
of ranks~\cite{aguileraC}. His use of a Poisson equation to correct
local allocations is particularly relevant here.

A matching saturating the smaller level pairs each of its elements with
one neighbour. A normalized matching prescribes the distribution on
\emph{both} levels. In probability units it assigns nonnegative masses to
covers so that the incident masses at each element sum to the reciprocal
of the size of its level. The distinction matters when the levels have
different sizes. We impose a further condition on the support. A split
is allowed only if one or both of its children are singletons. We call
such a split a \emph{singleton refinement}.

For example, the block of size four in the one-block face on four
labels can split into parts of sizes $(1,3)$, $(2,2)$ or $(3,1)$.
The restriction keeps $(1,3)$ and $(3,1)$
and removes $(2,2)$. In general, a target has an allowed predecessor
precisely when it has a singleton block. A target with no singleton
requires at least $2(j+1)$ labels, and such a target exists whenever
$n\geq2(j+1)$. Thus every target has a permitted predecessor
precisely when $n<2(j+1)$. Since $n=j+k$, we obtain
\begin{equation}\label{eq:coverage}
 j\geq\lfloor n/2\rfloor
 \quad\Longleftrightarrow\quad 2j+1\geq n
 \quad\Longleftrightarrow\quad j+1\geq k.
\end{equation}
We call $n=2j+1$ the \emph{coverage boundary}. It occurs only for odd
$n$. For even $n$, the first covered value $j=n/2$ already satisfies
$2j+1>n$.

\subsection{Compositions and essential mass}
Let $x=(B_1|\cdots|B_j)$ be the ordered partition of $[n]$
representing a nonempty face of the permutohedron. Reading
the block sizes from left to right gives the word
\[
             a(x)=(|B_1|,\ldots,|B_j|).
\]
Its $j$ letters are positive integers with sum $n$. Thus the
possible words are precisely the compositions of $n$ into $j$ parts.

We shall use the terms \emph{composition} and
\emph{word of block sizes} interchangeably, often
abbreviating the latter to \emph{word} whenever
the context is unambiguous. A singleton block
corresponds to an occurrence of the letter $1$.

Relabelling preserves the word of block sizes. Let $w(a)$ count
the faces with word $a=(a_1,\ldots,a_j)$ and let $R_j(n)$ count
all faces with $j$ blocks. Then
\[
 w(a)=\frac{n!}{a_1!\cdots a_j!},\qquad
 R_j(n)=\sum_a w(a)=j!\St{n}{j},
\]
where the sum ranges over all compositions of $n$ into $j$ parts
and $\St{n}{j}$ denotes the Stirling number of the second kind,
following the notation of Graham, Knuth and
Patashnik~\cite[Section~6.1]{gkp1994}.

Each permitted composition edge represents a class of labelled covers.
The group of relabellings is transitive on each endpoint class, so the
number of incident covers in the class is constant on either side.
A flow on labelled covers can be summed over these classes, and a
composition flow can be lifted by spreading each entry uniformly over
its class. Hence the two feasibility problems are equivalent.

This equivalence leaves open the question of essentiality. Given a
nonempty set of feasible transports with prescribed marginals, define
the \emph{essential mass} of an edge to be its minimum entry over that
set. The edge is essential if this minimum is positive. We use the same
definition for a class of covers by minimizing its total mass.

For a cover $e$ and probability marginals $\mu,\eta$ on the source
and target levels, respectively, the max-flow min-cut theorem gives
\[
  \min_F F(e)=\max_{A}\bigl\{\mu(A)-\eta(N_{-e}(A))\bigr\}.
\]
Here $A$ ranges over source subsets, including the empty set, and
$N_{-e}(A)$ is the neighbourhood after deleting $e$. Indeed, the
largest deficit is exactly the least capacity that must be restored on
$e$ to make all cuts feasible.

\subsection{What the number of nonsingleton blocks determines}
Fix $n$. For $1\le r\le n$, give each of the $R_r(n)$ labelled
faces with $r$ blocks the same probability $1/R_r(n)$. Let $W_r$
be the word of block sizes of a face chosen in this way. Since
exactly $w(a)$ faces have word $a$, the probability of a composition
$a=(a_1,\ldots,a_r)$ of $n$ is
\[
                 \Prb(W_r=a)=\frac{w(a)}{R_r(n)}.
\]
Thus uniform sampling of faces generally gives unequal probabilities
to the words.

For a word $a=(a_1,\ldots,a_r)$, put
\[
  \nu(a)=\#\{i:a_i\ge2\}.
\]
This statistic counts the nonsingleton blocks of every face
represented by $a$.
Let $\mathcal C_{n,r}$ denote the set of compositions of $n$ into
$r$ positive parts. The random variable $X_{n,r}=\nu(W_r)$ has distribution
\[
  \Prb(X_{n,r}=m)=\sum_{\substack{a\in\mathcal C_{n,r}\\ \nu(a)=m}}\Prb(W_r=a)
                   =\frac{1}{R_r(n)}\sum_{\substack{a\in\mathcal C_{n,r}\\ \nu(a)=m}}w(a).
\]
For instance, when $n=4$ and $r=2$, the words $(1,3)$ and $(3,1)$
each represent four faces, whereas $(2,2)$ represents six. Hence
\[
 \Prb(X_{4,2}=1)=\frac{4+4}{14}=\frac47,\qquad
 \Prb(X_{4,2}=2)=\frac6{14}=\frac37.
\]

For the two consecutive ranks under consideration, write
\[
                  X=X_{n,j},\qquad Y=X_{n,j+1}.
\]
The two distributions specify how often each count occurs on its own rank.
A \emph{coupling} of $X$ and $Y$ is a joint distribution with these marginals.

Put $S=R_j(n)$, $T=R_{j+1}(n)$ and $\g=S/T$. A normalized transport
couples the words $W_j,W_{j+1}$ using only singleton refinements.
The prescribed probabilities of a source word $a$ and a target word
$b$ are $w(a)/S$ and $w(b)/T$, respectively. Multiplying the joint
probabilities by $S$ gives a nonnegative array $F$ supported on
the permitted edges and satisfying
\begin{equation}\label{eq:margins}
  \sum_b F(a,b)=w(a),\qquad \sum_a F(a,b)=\g w(b).
\end{equation}

Drawing a pair of words $(a,b)$ according to $F/S$ and applying
$\nu$ to each word gives a coupling of $X$ and $Y$. Splitting a
part of size two into two singletons lowers the count by one.
Splitting a singleton off a larger part preserves the count.
Thus every permitted edge $a\to b$ satisfies
\[
                   \nu(b)\leq\nu(a)\leq\nu(b)+1.
\]
Consequently, under the induced coupling,
\[
                   \Prb(Y\leq X\leq Y+1)=1.
\]
We write $A\st B$ when $\Prb(A\le t)\ge\Prb(B\le t)$ for all $t$.

\begin{mainresult}[Stochastic interlacing and aggregate transport.\enspace Proof in Sections~\ref{sec:interlacing}--\ref{sec:eligible}]\label{thm:counts}
For $1\leq j\leq n-2$,
\[
           Y\st X\st Y+1 \quad\Longleftrightarrow\quad j\geq\lfloor n/2\rfloor.
\]
In this range there is a unique joint distribution of the counts supported
on $Y\le X\le Y+1$. It is realized, after normalization, by a positive
allocation on every permitted composition edge that exhausts every source
and meets the total demand of each target class of fixed $\nu$.
\end{mainresult}

Indeed, put $P_m=\Prb(X\le m)$ and $Q_m=\Prb(Y\le m)$. Interlacing
means $Q_{m-1}\le P_m\le Q_m$. The only possible mass crossing from
a source count of at least $m$ to a target count below $m$ is
\[
       \Prb(X=m,Y=m-1)=Q_{m-1}-P_{m-1}.
\]
The remaining mass at source count $m$ stays at $m$. The proof must also
show that enough supply in this class belongs to compositions with a
two, the only sources able to decrease the count.

\subsection{Individual target demands}
Theorem~\ref{thm:counts} determines the total mass received by all target
compositions with a given number of nonsingleton parts. Within such a
layer, one composition may receive more than its prescribed mass and
another less. How can we transfer mass between them while preserving
the amount sent by each source?

The \emph{target exchange graph} $\mathcal X_{n,j}$ has as vertices
the compositions of $n$ into $j+1$ positive parts. Two distinct
vertices are adjacent when they can be obtained by two permitted
refinements of the same source composition. For instance, the three
refinements
\[
             (1,2,2),\qquad (2,1,2),\qquad (3,1,1)
\]
of $(3,2)$ form a triangle in $\mathcal X_{5,2}$. The first two
vertices have two nonsingleton parts each, whereas the third has
only one. Thus an exchange may also connect different layers.

Suppose two targets share a source. Decreasing the payment from this
source to the first target by $\varepsilon$ and increasing its payment
to the second by the same amount preserves the source total. Repeating
this operation along a path transfers $\varepsilon$ between its ends,
with zero net change at every intermediate target. The payments from
which mass is taken must suffice for these decreases.

We prove in Theorem~\ref{thm:exchange} that the graph is connected
precisely in the coverage region \eqref{eq:coverage}. In this region
its diameter, the maximum over pairs of targets of the minimum number
of exchanges joining them, satisfies
\[
       k-1\leq\operatorname{diam}(\mathcal X_{n,j})\leq 6(k-1).
\]
Connectivity allows us to correct every imbalance of total sum zero
if signed payments are allowed. The next theorem gives a range in which
a suitable initial allocation remains strictly positive on every
permitted edge after correction.

\begin{mainresult}[Strict normalized transport.\enspace Proof in Section~\ref{sec:harmonic}]\label{thm:large}
Let $1\leq j\leq n-2$, put $k=n-j$ and write $H_k=\sum_{s=1}^k 1/s$.
If
\[
                  j>4+\frac{k}{3}+\frac{26}{3}kH_k,
\]
there is a solution of \eqref{eq:margins} positive on every permitted edge.
\end{mainresult}

The proof selects each block of size $s+1$ with probability $s/k$ and
splits it into sizes $(1,s)$ or $(s,1)$ with equal probability. We then correct
the target loads by a potential on the exchange graph. With unrestricted
support and uniform deletion, the correction agrees, after a change of
holding probabilities and sign convention, with Aguilera's construction
in~\cite[\S6.1]{aguileraC}. On the restricted graph we couple deletions
using a cost depending on the lengths of the affected runs of missing cuts.
The harmonic numbers in Theorem~\ref{thm:large} arise from the change in
this cost when a run shortens.

The choice of initial allocation matters. At $(n,j,k)=(9,4,5)$ the
proportional allocation of the required downward mass among eligible
sources, followed by equal division within each direction, produces
two negative entries after the signed correction. An independent
strictly positive transport exists at this pair. Thus failure of this
correction alone cannot certify a failure of normalized transport.

\subsection{Two target layers at the coverage boundary}
Put $n=2j+1$ and let $X_s,Y_s$ denote the source and target compositions
with exactly $s$ singleton parts. We now ask for all demands in
$Y_1\cup Y_2$ to be met simultaneously. Only $X_0$ and $X_1$ can contribute.
All refinements of $X_0$ enter these layers, whereas sources in $X_1$
may also supply $Y_3$. We therefore require equality in every $X_0$ row
and impose the available supply as an upper bound on each $X_1$ row.

\begin{mainresult}[Two-layer transport at the
	coverage boundary.\enspace Proof in
	Subsection~\ref{sec:interior}]
	\label{thm:layers}
	For every $j\geq1$, this partial transport
	problem admits an allocation strictly positive
	on every permitted edge into $Y_1\cup Y_2$.
	Moreover, for every $j\geq4$, such an allocation
	can be chosen so that all sources belonging
	to $X_1$ simultaneously retain a strictly
	positive amount of unused supply.
\end{mainresult}

The proof combines an analytical decomposition
of the transport problem with exact computational
verification of a finite collection of auxiliary
inequalities and network allocations.

For $j\geq2$, removing both singletons from
a word in $Y_2$ leaves a three among $j-2$
twos. The two positions at which singletons
are reinserted form an unordered pair of gaps,
with coincidence allowed. This description
turns the allocation problem into a family
of triangular grids.

A source containing two threes contributes
to two different grids. Dividing its supply
consistently between them is the key step
in reducing the problem to a finite collection
of networks whose sizes are bounded
independently of $j$.

The existence of the required allocations
on these networks is established by explicit,
independently checkable integer-flow
certificates. Their assembly into a feasible
allocation for arbitrary $j$ is established
analytically in Section~\ref{sec:grids}.
The exact rank comparisons and finite
certificates entering the proof are detailed
in Subsections~\ref{sec:cert-ratios}
and~\ref{sec:cert-pieces}, respectively.

For $j\ge3$, consider the three compositions below, with exponents
indicating repetition.
\[
 x=(2,3,2^{j-2}),\qquad y=(1,1,3,2^{j-2}),\qquad z=(1,4,2^{j-2}).
\]
Only the first two boundaries of $y$ touch a singleton, so $x,z$ are its
only predecessors. In this example and in Theorem~\ref{thm:corner}
we measure mass in units of $w(x)$. Every $X_0$ source then supplies one unit, $z$
supplies $1/2$, and the demands in $Y_1,Y_2$ are respectively
$3\g$ and $2\g$. In particular the payment from $x$ to $y$ is at least $2\g-1/2$.

\subsection{Which covers are essential?}
Let $p$ be the mass sent from $x$ to $y$ and $q$ the mass sent along
the edge obtained by reversing both words. Write
\[
 d=3\g,\qquad h=1-d,\qquad
 L=\pos{2\g-\tfrac12},\qquad U=\min\{2\g,2h\},
\]
where $[u]_+=\max\{u,0\}$. The following result concerns all nonnegative
solutions of the partial problem, including those with zero entries.

\begin{mainresult}[Joint corner projection and
	essential covering relations.\enspace
	Proof in Section~\ref{sec:polygon}]
	\label{thm:corner}
	
	For every $j\geq3$, the set of attainable
	pairs of corner payments $(p,q)$ is precisely
	the polygon determined by the inequalities
	\[
	L\leq p,q\leq U,
	\qquad
	p+q\leq jh-d.
	\]
	The last inequality restricts the square
	$[L,U]^2$ for $j=3,4,5$, whereas for
	$j\geq6$ the entire square is attainable.
	
	For every $j\geq4$, the minimum masses
	transported along the two composition edges
	$x\to y$ and $z\to y$, minimized separately
	over all feasible allocations, are
	\[
	\min F(x,y)=L,
	\qquad
	\min F(z,y)=4L.
	\]
	Both classes of covering relations are
	essential precisely when $j\geq29$.
	
	Furthermore, for every $j\geq3$, requiring
	strict positivity on every permitted edge
	of the partial transport problem and strictly
	positive unused supply at every source in
	$X_1$ yields exactly the interior of the
	attainable polygon.
\end{mainresult}

The two lower bounds have different
combinatorial origins. The first follows
directly from the demand at $y$ and the
limited supply of its predecessor $z$.
The second arises from the simultaneous
requirements imposed by the first two
target compositions in $Y_1$.

Indeed, these two compositions together
require a mass $2d$ from the first two
sources in $X_0$, leaving at most
$2-2d=2h$ available for $x$ to send to $y$.
Consequently, the contribution from $z$
must be at least
\[
\pos{2\g-2h}=4L.
\]
The projection theorem establishes that
both lower bounds are individually attainable
and characterizes the compatibility of the
payments prescribed at opposite corners.

The proof proceeds by deriving the necessary
inequalities and constructing allocations
realizing every point of the resulting
polygon. For $j\geq4$, the construction
relies on the completion criterion of
Theorem~\ref{thm:fixed}, whose proof employs
the finite network certificates described
in Subsection~\ref{sec:cert-pieces}.
The exceptional case $j=3$ requires a
separate finite verification, followed
by a convexity argument.

Finally, the exact threshold $j=29$ follows
from the rank-ratio estimates of
Lemma~\ref{lem:ratioB}, combining the exact
finite comparisons described in
Subsection~\ref{sec:cert-ratios} with
analytical estimates valid for all remaining
parameter values.

The position of the singleton split matters even under rules that
leave some payments free. For $j\ge3$, if every top source commits the same total
to $Y_1$ and divides its remainder equally among its twos, completion
through $Y_2$ first fails at $j=53$. Allowing the totals committed to
$Y_1$ to vary while retaining equal division of the remainders moves
the first failure to $j=78$.

To return to individual covers, take $j\ge4$ and $p=q=\g$.
Fix the trailing $j-2$ labelled blocks of $y$. The remaining five labels
give twenty ordered choices for its first two singletons. Orient the
complete graph on these five labels so that each vertex has two outgoing
edges. If $A$ points to $B$, let the target beginning with $A|B$ receive
its entire demand from its $x$ predecessor, and the target beginning with
$B|A$ from its $z$ predecessor. Each unordered pair supplies one target
and each first label supplies two through the other class. These are
exactly the parent totals in the uniform lift. Reversing the orientation
selects the complementary twenty covers. Thus in the two-layer
problem any one of these covers may be omitted, even when both
classes are indispensable.

\begin{conjecture}\label{conj:transport}
For every $n\geq3$ and $\lfloor n/2\rfloor\leq j\leq n-2$, there exists a
normalized transport positive on every singleton-refinement edge.
\end{conjecture}
Exact flow certificates verify the conjecture for every such pair through
$n=21$. Whether coverage always suffices even for nonnegative transport
on the entire pair of ranks remains open.
\paragraph{The role of computation.}
Computational methods enter the present
investigation in several distinct capacities.
We distinguish exploratory computations,
finite computational verification and
certificate-based mathematical proofs.

Exploratory computations have been used to
identify structural properties, formulate
conjectures and investigate possible
obstructions to normalized transport.
Such computations carry no independent
deductive weight in the general results
established below.

Certain finite assertions are established
by exhaustive verification using exact
integer or rational arithmetic. These include
specific rank comparisons, feasibility tests
and counterexamples to proposed allocation
procedures.

A further role of computation concerns the
construction and verification of explicit
mathematical certificates. In particular,
the proofs concerning transport on the first
two target layers employ an analytical
reduction to a finite collection of network
feasibility problems. For each such problem,
an explicit allocation is supplied and its
validity can be checked independently of
the algorithm used to construct it.

The extension from these finitely many
certified configurations to arbitrarily
large parameter values is established by
analytical decomposition and assembly
arguments.

Whenever a mathematical result depends
essentially on finite computational verification,
we specify the nature and extent of this
dependence, distinguishing between direct
computational verification and reliance on
previously established auxiliary results
whose proofs involve such verification.

In particular, we identify the finite
assertions requiring computational verification
and explain how they enter the analytical
arguments establishing the general results.

All computational verifications entering
the proofs employ exact arithmetic.
The accompanying supplement provides the
relevant certificates, verification procedures
and reproduction instructions, as detailed
in Section~\ref{sec:certs}.
No formal proof-assistant certification
is claimed.
\paragraph{Plan of the paper.}
Section~\ref{sec:essential} treats essential mass for general finite ranks.
Sections~\ref{sec:preliminaries}--\ref{sec:eligible} prove
Theorem~\ref{thm:counts}. Section~\ref{sec:failure} exhibits an obstruction
to keeping the individual directional budgets fixed.
Sections~\ref{sec:exchange}--\ref{sec:harmonic} develop the exchange
argument for Theorem~\ref{thm:large}. The rest of the paper concerns
the coverage boundary. We prove a completion criterion before computing
the joint range of the two corner payments. We then return to labelled
covers and describe the finite calculations used in the proofs.

\noindent\textbf{Notation and units.} The parameters $j,k$ always satisfy $j+k=n$.
The number $j$ counts source blocks, while $k$ is the source face
dimension. The same letter $\nu$ counts nonsingleton blocks or,
equivalently, runs of missing cuts. Run layers are indexed by $\nu$.
The subscripts on $X_s,Y_s$ in the boundary problem instead count
\emph{singletons}. We use three units of mass.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Units & Supply of a source word $a$ & Demand of a target word $b$\\
\midrule
Probability & $w(a)/S$ & $w(b)/T$\\
Labelled source of mass one & $w(a)$ & $\gamma w(b)$\\
Boundary, top word of mass one & $w(a)/w(x)$ & $\gamma w(b)/w(x)$\\
\bottomrule
\end{tabular}
\end{center}
The finite boundary calculations multiply the last row by $600$.
This clears the denominators of the source capacities.

\section{Essential mass and the choice of covers}\label{sec:essential}
Let $A$ and $B$ be two consecutive ranks of a finite graded poset.
We regard $A$ as the source rank and $B$ as the target rank.
The set $G\subseteq A\times B$ specifies which covering relations may
carry mass, with each permitted cover oriented from $A$ to $B$.

For each $a\in A$ prescribe a supply $\mu(a)\geq0$, and for each
$b\in B$ prescribe a demand $\eta(b)\geq0$. For a transport to exist, the two measures must have
the same total mass, say
\[
                   M=\sum_{a\in A}\mu(a)=\sum_{b\in B}\eta(b).
\]
An entry $F(a,b)$ records the amount sent from $a$ to $b$. We write
$\mathcal P(G;\mu,\eta)$ for the set of all nonnegative arrays
$F\colon A\times B\to\mathbb R_{\geq0}$ satisfying
\[
\begin{aligned}
 F(a,b)&=0 &&\text{if }(a,b)\notin G,\\
 \sum_{b\in B}F(a,b)&=\mu(a) &&\text{for each }a\in A,\\
 \sum_{a\in A}F(a,b)&=\eta(b) &&\text{for each }b\in B.
\end{aligned}
\]
The row equations exhaust every supply and the column equations
meet every demand. A permitted entry may be zero. Whether it can
be zero in \emph{some} feasible array is the essentiality question
for that cover.

This transportation polytope may be empty even when the totals agree.
When $M=1$, its elements are precisely the joint probability distributions
with marginals $\mu$ and $\eta$ supported on $G$. For $M>0$, dividing
each entry by $M$ gives the corresponding probability interpretation
with marginals $\mu/M$ and $\eta/M$.

For $I\subseteq A$ and $J\subseteq B$ write
\[
 \mu(I)=\sum_{a\in I}\mu(a),\qquad
 \eta(J)=\sum_{b\in J}\eta(b).
\]
We write $N(I)$ for the set of targets joined to at least one source
in $I$, and $N(J)$ for the set of sources joined to at least one
target in $J$. All neighbourhoods are taken in the prescribed support
unless another graph is specified.

\subsection{Deletion and transport deficits}
Assume the common total is one. Join a new source to $a$ with
capacity $\mu(a)$, and $b$ to a new sink with capacity $\eta(b)$.
Give every cover capacity two. The trivial cut has capacity one.
A minimum cut therefore keeps all neighbours of its source-side
rows on the source side. Choosing exactly these neighbours minimizes
the cut cost for that choice of rows. The maximum flow value is
\[
 1-\max_{I\subseteq A}\{\mu(I)-\eta(N(I))\}.
\]
Consequently a transport with the prescribed marginals exists
if and only if the weighted Hall inequalities
\[
             \mu(I)\leq\eta(N_G(I))\qquad (I\subseteq A)
\]
hold. The subscript $G$ makes explicit the set of covers used to
form the neighbourhood. Taking complements in the cut gives the
equivalent test on target sets.

\begin{proposition}[Essential mass of one cover]\label{prop:essential}
Suppose $\mathcal P(G;\mu,\eta)\ne\varnothing$ and let $e=(a,b)\in G$.
Then
\[
 \min_{F\in\mathcal P(G;\mu,\eta)} F(e)
 =\max_{I\subseteq A}\{\mu(I)-\eta(N_{G-e}(I))\}.
\]
A positive maximum can only come from a set containing $a$ in
which no other row is adjacent to $b$.
\end{proposition}
\begin{proof}
Let $v_e$ denote the maximum flow value after deletion of $e$.
Applying the preceding cut formula to $G-e$ gives
\[
 v_e=1-\max_{I\subseteq A}
       \bigl\{\mu(I)-\eta(N_{G-e}(I))\bigr\}.
\]
Restore $e$ with capacity $c\geq0$. Since a feasible transport
exists on $G$, every cut in the original network had capacity at
least one. Thus any cut of capacity less than one in the network
with $e$ deleted must have crossed $e$ in the forward direction.
Restoring $e$ increases the capacity of every such cut by exactly
$c$. All other cuts already have capacity at least one.

The minimum cut capacity after deletion is $v_e$. Hence the least
capacity that restores a flow of value one is $1-v_e$, including
the case $v_e=1$ in which no restoration is needed. A flow of
value one with capacity $c$ on $e$ is precisely a feasible
transport with $F(e)\leq c$. It follows that
\[
 \min_{F\in\mathcal P(G;\mu,\eta)} F(e)
 =1-v_e
 =\max_{I\subseteq A}\bigl\{\mu(I)-\eta(N_{G-e}(I))\bigr\}.
\]

Finally, if $a\notin I$ or some other source in $I$ is adjacent to
$b$, deleting $e$ leaves the neighbourhood of $I$ unchanged.
The weighted Hall inequality for the feasible support $G$ then gives
\[
             \mu(I)\leq\eta(N_G(I))=\eta(N_{G-e}(I)).
\]
A positive deficit can therefore arise only when $a$ belongs to $I$
and is the unique neighbour of $b$ in $I$.
\end{proof}

For instance, take two rows and two columns, each of mass $1/2$,
and omit the lower left edge. The two diagonal entries are compulsory,
and the upper right entry is forced to vanish. Adding the missing
edge makes each of the four edges individually dispensable.
Their simultaneous deletion is of course impossible.

\subsection{Positive solutions and unused capacity}
Assume all masses are positive and the graph is connected. If every
edge carries positive mass, each nonempty proper subset $I\subset A$
satisfies $\mu(I)<\eta(N(I))$. Indeed, some edge enters $N(I)$ from
outside $I$, by connectedness. Conversely, if these strict inequalities
hold, first pay a common small amount $\epsilon$ on each edge. For
sufficiently small $\epsilon$ all residual masses are nonnegative,
each proper nontrivial inequality survives by finiteness, and the total
masses still agree. Applying the cut test to the residual instance
gives strict positivity. For disconnected graphs the same reasoning
applies in each component once its two masses agree.

We shall also need a partial version. Suppose the rows of $A_0$ must
be exhausted and the rows of $A_1$ have upper capacities. All demands
in a specified set $B'$ are exact. Introduce a dummy column adjacent
only to $A_1$, with demand equal to total available supply minus total
demand in $B'$. A negative difference rules out feasibility. Otherwise
the dummy entries are precisely the unused capacities. In particular
strict slack in all secondary rows means strict positivity in this
extra column. Nothing in this reduction specifies how to distribute
the unused amounts among the actual remaining targets.

\subsection{What passes to the quotient}
Let a finite group preserve the two marginals and the permitted edges.
For a row orbit $C$ and a column orbit $D$, the subgraph of edges between
them is biregular. If it has $M_{CD}>0$ edges, a payment $s_{CD}$
between these orbits can be lifted by assigning $s_{CD}/M_{CD}$ to
each edge. Each row then contributes $s_{CD}/|C|$ and each column
receives $s_{CD}/|D|$. Conversely, summing any feasible array over
orbit pairs recovers a feasible quotient array. These maps preserve
positivity, and preserve the total payment of any specified orbit pair.
They work unchanged for invariant partial problems.

It follows that the essential mass of a whole orbit pair can be
computed by Proposition~\ref{prop:essential} on the quotient.
The essential mass of an individual edge requires a separate analysis.
In the boundary problem a regular tournament will produce optimal
local supports with no edge in common.

\section{Combinatorial and probabilistic preliminaries}\label{sec:preliminaries}

We begin by recalling the combinatorial structure
of the permutohedron face lattice and introducing
the representations of its faces that will be used
throughout the investigation. Particular attention
is devoted to the relationships among ordered
partitions, compositions and sets of missing cuts,
and to the probability distributions induced by
uniform sampling on individual ranks.

\subsection{Rank, atomic size and integer-partition types}
We write $\mathcal F_n$ for the permutohedron face lattice.
On its nonempty faces we use dimension as rank, so that vertices
have rank zero. Adjoining the empty face as a bottom element and
giving it rank zero raises each of these ranks by one.
Rank and atomic size need to be distinguished. For example, in the
lattice $\Pi_n$ of unordered set partitions, the atomic size of
a partition $P$ is given by~\cite{rossi2026atomic}
\[
s(P)=\sum_{B\in P}\binom{|B|}{2}.
\]
It counts the atoms of $\Pi_n$ lying below $P$.

The same lattice-theoretic definition of atomic size applies
to $\mathcal F_n$, although its concrete expression is
different. Here the atoms are the vertices of the
permutohedron. Accordingly, the \emph{atomic size} of a
nonempty face corresponding to the ordered partition
$x=(B_1|\cdots|B_j)$ is
\[
V(x)=\prod_{i=1}^{j}|B_i|!.
\]
Indeed, this face is combinatorially a product of the
permutohedra associated with its blocks. Its atomic size
is therefore the number of vertices it contains.

The rank $r(x)=n-j$ and the atomic size $V(x)$ describe
different structural properties of the same face.
In particular, faces belonging to the same rank level
need not have the same atomic size.

Following \cite{rossi2026atomic}, the \emph{type} of a
face $x$ is the integer partition $\lambda(x)\vdash n$
obtained by arranging its block cardinalities in weakly
decreasing order. Write
\[
\lambda=(\lambda_1,\ldots,\lambda_j)
=1^{m_1}2^{m_2}\cdots n^{m_n},
\]
where $m_h$ denotes the multiplicity of the part $h$.
Then
\[
\sum_{h=1}^{n}hm_h=n,\qquad
\ell(\lambda)=\sum_{h=1}^{n}m_h=j.
\]
The type determines both rank and atomic size through the identities
\[
r(x)=n-\ell(\lambda(x)),
\qquad
V(x)=\prod_{i=1}^{j}\lambda_i!.
\]

The number of unordered partitions of type $\lambda$
is
\[
N_\lambda=
\frac{n!}{\prod_{h=1}^{n}(h!)^{m_h}m_h!}.
\]
Since each unordered partition into $j$ blocks admits
exactly $j!$ block orderings, the number of corresponding
permutohedral faces is
\[
N_\lambda^{\mathrm{ord}}
=
j!N_\lambda.
\]

The type forgets block positions. The natural orbits under relabelling are indexed
by compositions of $n$. This distinction becomes essential when studying
transport supported on restricted refinement relations.

\subsection{Rank-conditioned nonsingleton-block distributions}
In terms of the integer-partition type of a face $x$, the
statistic governing singleton-refinement transport is
\[
\nu(x)=\sum_{h=2}^{n}m_h=j-m_1.
\]
To determine when its rank-conditioned distributions interlace,
we first establish their explicit probability mass functions.

Recall from Section~1 that $\St{n}{j}$ counts the partitions
of $[n]$ into $j$ blocks. We also write $\Sta{n}{m}$ for the \emph{2-associated Stirling
	number of the second kind}, counting partitions of $[n]$
into $m$ blocks, each of size at least two.

The difference between these two enumerative quantities,
at the same block count, counts partitions having at least
one singleton block. Hence, by conditioning on the number
$s$ of singleton blocks,
\[
\St{n}{m}-\Sta{n}{m}
=
\sum_{s=1}^{m}\binom{n}{s}\Sta{n-s}{m-s}.
\]
We adopt the boundary conventions $\Sta{0}{0}=1$
and $\Sta{n}{0}=0$ for $n>0$.

The cardinality of the rank-$k$ level is
\[
|\mathcal F_{n,k}|=(n-k)!\St{n}{n-k}.
\]
Consequently, the total number of nonempty faces of the
permutohedron is the $n$th \emph{Fubini number}
\[
F_n=\sum_{j=1}^{n}j!\St{n}{j}.
\]

Under the uniform distribution on all nonempty faces,
the probability of observing a face of rank $n-j$
is $j!\St{n}{j}/F_n$. Conditional on this rank,
each face has probability $1/(j!\St{n}{j})$.

Since every unordered partition into $j$ blocks admits
exactly $j!$ orderings, forgetting the block order yields
the uniform distribution on unordered partitions of $[n]$
into $j$ blocks.

Let $X_{n,j}$ count the nonsingleton blocks of the ordered
partition corresponding to a uniformly random face of
rank $n-j$. For $1\leq j<n$, its support is
\[
\{1,\ldots,\min\{j,n-j\}\}.
\]
Indeed, the number $m$ of nonsingleton blocks cannot exceed
$j$, and the presence of $m$ nonsingleton blocks requires
at least $j+m$ elements. Conversely, every integer in this
range is attainable.

The probability mass function is
\begin{equation}\label{eq:law}
	\Prb(X_{n,j}=m)=
	\frac{\binom{n}{j-m}\Sta{n-j+m}{m}}{\St{n}{j}},
	\qquad
	1\leq m\leq\min\{j,n-j\}.
\end{equation}
Indeed, one chooses the $j-m$ singleton elements and
partitions the remaining $n-j+m$ elements into $m$
nonsingleton blocks. The probability mass is zero outside
the indicated support. At the remaining rank $j=n$, every ordered
partition consists of $n$ singletons. Hence $X_{n,n}$ is identically
zero and $\Prb(X_{n,n}=0)=1$.

Associated Stirling numbers and the distributions of block
counts in partitions without singleton blocks have been
studied, for example, in \cite{bona,beta}. Here they provide
the enumerative machinery for determining when the necessary
stochastic compatibility condition for singleton-refinement
transport holds.

\subsection{Distributions at adjacent ranks}

For the comparison of adjacent ranks, assume throughout that
$1\leq j\leq n-2$, so that $k=n-j\geq2$, and write
\[
X=X_{n,j},\qquad Y=X_{n,j+1}.
\]
These random variables describe the nonsingleton-block
counts at ranks $k$ and $k-1$, respectively.
Their supports are $[a]=\{1,\ldots,a\}$ and
$[b]=\{1,\ldots,b\}$, where
\[
a=\min\{j,k\},\qquad b=\min\{j+1,k-1\}.
\]

By \eqref{eq:law}, their probability mass functions are
\[
p_m=\Prb(X=m)=
\frac{\binom{n}{j-m}\Sta{k+m}{m}}{\St{n}{j}},
\qquad m\in[a],
\]
and
\[
q_m=\Prb(Y=m)=
\frac{\binom{n}{j+1-m}\Sta{k-1+m}{m}}{\St{n}{j+1}},
\qquad m\in[b].
\]
Both probability mass functions are extended by zero
outside their respective supports.

For every integer $m$, define the cumulative distribution
functions
\[
P_m=\Prb(X\leq m)=\sum_{i\leq m}p_i,
\qquad
Q_m=\Prb(Y\leq m)=\sum_{i\leq m}q_i.
\]
In particular, $P_m=Q_m=0$ for $m\leq0$, while
$P_m=1$ for $m\geq a$ and $Q_m=1$ for $m\geq b$.

\subsection{Ordered partitions, compositions and the Cut Model}
To represent the restricted refinement graph, we adopt the
\emph{Cut Model} introduced in \cite{rossi2026cuts}. Every nonempty face $x\in\mathcal F_n$ corresponds uniquely
to an ordered partition
\[
x=(B_1|\cdots|B_j),
\]
where the blocks are nonempty, pairwise disjoint, and their
union is $[n]$. The order of the blocks is part of the
definition of an ordered partition.

A \emph{composition} of $n$ into $j$ parts is an ordered
$j$-tuple of positive integers
\[
\mathbf b=(b_1,\ldots,b_j),
\qquad \sum_{i=1}^{j}b_i=n.
\]
Every nonempty face $x$ determines a composition
\[
\mathbf b(x)=(|B_1|,\ldots,|B_j|).
\]

Two nonempty faces determine the same composition if and
only if their corresponding ordered partitions can be
obtained from one another by relabelling the elements of
$[n]$, without permuting the block positions. Thus
compositions of $n$ index the orbits of the natural action
of the symmetric group on the nonempty faces of the
permutohedron.

The number of faces corresponding to a composition
$\mathbf b$ is its multiplicity
\[
\frac{n!}{\prod_{i=1}^{j}b_i!}.
\]
All these faces have rank $n-j$ and atomic size
$\prod_{i=1}^{j}b_i!$.

The set $[n-1]$ indexes the possible cut positions between
$n$ consecutively arranged elements. They index positions in a word.

A composition $\mathbf b=(b_1,\ldots,b_j)$ determines
the set of \emph{retained cuts}
\[
C(\mathbf b)=
\left\{\sum_{i=1}^{h}b_i:1\leq h\leq j-1\right\}
\]
and its complementary set of \emph{missing cuts}
\[
D(\mathbf b)=[n-1]\setminus C(\mathbf b).
\]

We call any subset $D\subseteq[n-1]$ a
\emph{missing-cut configuration}, or simply a
\emph{configuration}. The correspondence between
compositions of $n$ and configurations is bijective.

Indeed, given a configuration $D$, write its complement as
\[
[n-1]\setminus D=\{c_1<\cdots<c_{j-1}\},
\]
and put $c_0=0$ and $c_j=n$. The corresponding composition
is recovered uniquely as
\[
b_i=c_i-c_{i-1},\qquad 1\leq i\leq j.
\]

Consequently, a configuration $D$ represents precisely
the nonempty faces whose associated ordered partitions
have the composition determined by $D$. Their common
rank is
\[
k=|D|=n-j,
\]
whereas their common block count is
\[
j=n-|D|.
\]

The empty configuration $D=\varnothing$ represents
the $n!$ vertices of the permutohedron. The empty face
$\bot$ is not represented by a configuration.

The retained cuts separate consecutive blocks, whereas
the missing cuts occupy positions internal to blocks.
A binary refinement corresponds to restoring one missing
cut, thereby splitting one block into two nonempty
ordered blocks.

Thus, at the configuration level, refinement corresponds
to deletion of missing cuts. More generally, the quotient
order induced by facial inclusion coincides with ordinary
set inclusion on missing-cut configurations. Consequently,
the orbit poset of nonempty faces under relabelling is
isomorphic to the Boolean lattice
\((2^{[n-1]},\subseteq)\).

\subsection{Runs and integer-partition profiles}

For a configuration $D\subseteq[n-1]$, a \emph{run}
is a nonempty maximal interval of consecutive integers
contained in $D$. More precisely, a run has the form
\[
R=\{u,u+1,\ldots,v\}\subseteq D,
\]
where $u-1\notin D$ and $v+1\notin D$.

Denote by $\mathcal R(D)$ the collection of all runs of $D$
and by $\nu(D)=|\mathcal R(D)|$ their number. The length
of a run $R=\{u,\ldots,v\}$ is $|R|=v-u+1$.

Every nonempty configuration admits a unique decomposition
into its pairwise disjoint runs. For the empty configuration
we set $\mathcal R(\varnothing)=\varnothing$ and
$\nu(\varnothing)=0$.

For example, the top element $\top$ of $\mathcal F_n$,
corresponding to the ordered partition with the single
block $[n]$, determines the one-part composition
$\mathbf b^{\top}=(n)$, with retained-cut set
$C^{\top}=\varnothing$ and missing-cut configuration
$D^{\top}=[n-1]$. For $n\geq2$, this configuration consists
of a single run of length $n-1$. Thus
\[
\mathcal R(D^{\top})=\{[n-1]\},
\qquad \nu(D^{\top})=1.
\]
The top element therefore has rank $n-1$, but only one
nonsingleton block.
A run of length $s$ corresponds to a block of size $s+1$
in the associated composition. Consequently, $\nu(D)$
is exactly the number of nonsingleton blocks.

A run of length one is called a \emph{singleton run}.
It corresponds to a block of size two, not to a singleton
block. A singleton block contains no missing cuts and
therefore contributes no run.

\paragraph{Integer-partition profiles of missing cuts.}
For a configuration $D$ of cardinality $k$, arrange the
lengths of its runs in weakly decreasing order.
This gives an integer partition
\[
\mu(D)=(\mu_1,\ldots,\mu_m)\vdash k,
\qquad m=\nu(D).
\]
We call $\mu(D)$ the \emph{run-length profile} of $D$.

Equivalently, if $\lambda(x)\vdash n$ is the type of a face
having configuration $D$, then $\mu(D)$ is obtained by
subtracting one from every part of $\lambda(x)$ and
discarding the zero entries. Thus
\[
|\mu(D)|=k,\qquad \ell(\mu(D))=\nu(D).
\]

For example, let $n=9$ and consider the face corresponding
to the ordered partition
\[
x^*=(\{1,2,3,4\}|\{5,6\}|\{7,8\}|\{9\}),
\]
with associated composition $\mathbf b(x^*)=(4,2,2,1)$.
Its retained and missing cuts are, respectively,
\[
C=\{4,6,8\},\qquad D=\{1,2,3,5,7\}.
\]
The three runs of $D$ are
\[
\mathcal R(D)=
\bigl\{\{1,2,3\},\{5\},\{7\}\bigr\}.
\]
The corresponding integer partitions are
\[
\lambda=(4,2,2,1)\vdash9,\qquad
\mu=(3,1,1)\vdash5.
\]
Hence all faces represented by $D$ have rank five, three
nonsingleton blocks and atomic size
\[
V=4!\,2!\,2!=96.
\]

The run-length profile retains the lengths of the runs,
but not their order or their positions in $[n-1]$.
This distinction separates profile enumeration from
positional transport.

\subsection{Atomic size and factorial weights}
All faces corresponding to a given missing-cut configuration
$D$ have the same atomic size, which we denote by $V(D)$.
In terms of the runs of $D$,
\[
V(D)=\prod_{R\in\mathcal R(D)}(|R|+1)!.
\]

The number of ordered partitions having configuration $D$
is its factorial weight
\begin{equation}\label{eq:w}
	w(D)=n!\prod_{R\in\mathcal R(D)}
	\frac{1}{(|R|+1)!}.
\end{equation}
We thus obtain the identity
\[
\boxed{w(D)V(D)=n!}.
\]

The factorial weight is therefore inversely proportional
to the atomic size of the corresponding faces.
Although the original probability distribution is uniform
on faces of a given rank, its induced distribution on
missing-cut configurations is generally not uniform. For
any configuration $A$ with $|A|=h$, its probability under
the uniform distribution on rank $h$ is
\[
\frac{w(A)}{|\mathcal F_{n,h}|}.
\]

\subsection{The weighted directed singleton-refinement graph}
Orient the Hasse diagram on the nonempty faces of \(\mathcal F_n\) from higher-ranked to lower-ranked faces, that is, from coarser to finer ordered partitions, and restrict it to the two adjacent rank levels \(\mathcal F_{n,k}\) and \(\mathcal F_{n,k-1}\). Its arcs represent covering relations, each corresponding to a binary refinement of an ordered partition.

Retaining only the arcs corresponding to singleton
refinements yields a spanning directed subgraph of
this two-rank restriction of the Hasse diagram.

Passing to the quotient by relabelling, and assigning
to each configuration its factorial weight, gives the
\emph{weighted directed singleton-refinement graph}
on which our transport takes place.

Equivalently, this graph is obtained from the downward-
oriented Hasse diagram of the Boolean lattice $2^{[n-1]}$
by restricting it to ranks $k$ and $k-1$ and retaining
only those arcs corresponding to the deletion of a
run endpoint.

Consider the two adjacent rank levels $k$ and $k-1$.
Their respective missing-cut configuration spaces are
\[
\Sset=\{D\subseteq[n-1]:|D|=k\},
\qquad
\Tset=\{E\subseteq[n-1]:|E|=k-1\}.
\]
We refer to $D\in\Sset$ as a source configuration and
to $E\in\Tset$ as a target configuration.

A directed binary-refinement arc goes from $D$ to $E$ whenever
\[
E=D\setminus\{d\}
\]
for some $d\in D$.

Such a refinement is a singleton refinement precisely when
$d$ is an endpoint of a run of $D$.
A singleton run has only one distinct endpoint deletion.

We write $D\sim E$ when the refinement from $D$ to $E$
is a singleton refinement, and retain only such arcs
in the restricted refinement graph. The notation $D\sim E$
denotes an admissible arc directed from source to target.

There are two possible effects on the run count.
If the restored cut is an endpoint of a run of length
at least two, that run is shortened and the number of
runs is unchanged. If the restored cut constitutes a
singleton run, the run disappears and the number of
runs decreases by one.

Consequently,
\[
D\sim E
\quad\Longrightarrow\quad
\nu(E)\in\{\nu(D),\nu(D)-1\}.
\]

The permitted transitions of the run count thus have
exactly the directional support required by one-step
stochastic interlacing.

\subsection{Run layers and their weights}
For every integer $m\geq0$, define the source and target
\emph{run layers} by
\[
\Sset_m=\{D\in\Sset:\nu(D)=m\},
\qquad
\Tset_m=\{E\in\Tset:\nu(E)=m\}.
\]
These are subdivisions of the respective rank levels
according to their nonsingleton-block counts.

Their total factorial weights are
\[
S_m=\sum_{D\in\Sset_m}w(D),
\qquad
T_m=\sum_{E\in\Tset_m}w(E).
\]
The total source and target weights are therefore
\[
S=\sum_m S_m=j!\St{n}{j},
\qquad
T=\sum_m T_m=(j+1)!\St{n}{j+1}.
\]
Put
\[
\gamma=\frac{S}{T}.
\]

By construction, $S$ and $T$ are the cardinalities of
the rank-$k$ and rank-$(k-1)$ levels of $\mathcal F_n$,
respectively.

Since the number of runs is exactly the number of
nonsingleton blocks, the probability masses of the two rank-conditioned
distributions satisfy
\[
p_m=\frac{S_m}{S},
\qquad
q_m=\frac{T_m}{T}.
\]
Equivalently,
\[
P_m=\frac{1}{S}\sum_{i\leq m}S_i,
\qquad
Q_m=\frac{1}{T}\sum_{i\leq m}T_i.
\]

These identities establish the connection between
stochastic interlacing and aggregate transport on the
restricted refinement graph. Dividing a source-exhausting
allocation by $S$ gives a probability distribution on
source--target pairs. Prescribing the total incoming mass
$\gamma T_m$ in target run layer $m$ makes its projected
target marginal equal to $q_m$.

\section{Two statements about the run count}

We now formulate the two principal results concerning
the number of nonsingleton blocks. The first determines
when its distributions on consecutive ranks interlace
stochastically. The second establishes that the resulting
coupling can be realized through the permitted singleton
refinements, with the prescribed individual source masses
and aggregate target demands.

\subsection{Sharp stochastic interlacing}
The following theorem establishes the exact parameter
region in which these two distributions exhibit
one-step stochastic interlacing.

\begin{theorem}[Sharp stochastic interlacing.\enspace Proof in Section~\ref{sec:interlacing}]\label{thm:mainA}
Let $1\leq j\leq n-2$ and let $X=X_{n,j}$ and $Y=X_{n,j+1}$
be the corresponding nonsingleton-block counts. Then $X\st Y+1$
for every such $j$, and
\[
             Y\st X\quad\Longleftrightarrow\quad j\geq\lfloor n/2\rfloor.
\]
Consequently, a coupling satisfying $\Prb(Y\leq X\leq Y+1)=1$ exists
precisely in this range. Its joint distribution is unique among
couplings assigning positive mass only to pairs $(x,y)$ with
$y\leq x\leq y+1$.

More precisely, for every integer $m$ and every $1\leq j\leq n-2$,
\[
 Q_{m-1}\leq P_m,\qquad
 Q_{m-1}<P_m\quad\Longleftrightarrow\quad 1\leq m\leq b.
\]
If $j\geq\lfloor n/2\rfloor$, then for every integer $m$ we also have
\[
 P_m\leq Q_m,\qquad
 P_m<Q_m\quad\Longleftrightarrow\quad 1\leq m<a.
\]
\end{theorem}

\subsection{Sharp aggregate transport feasibility}
Theorem~\ref{thm:mainA} specifies the unique joint
distribution of the two run counts in the coverage
region \eqref{eq:coverage}. The following theorem establishes that
its masses can be realized using the permitted
singleton-refinement edges, while exhausting the
entire weighted source population.

\begin{theorem}[Sharp directionally eligible aggregate transport.\enspace Proof in Section~\ref{sec:eligible}]
	\label{thm:mainB}
	There exists a nonnegative allocation
	$F:\Sset\times\Tset\to\mathbb R_{\geq0}$, supported on
	singleton-refinement edges, satisfying
	\begin{align}
		\sum_{E\in\Tset}F(D,E)&=w(D)
		&&\text{for every }D\in\Sset,\label{eq:rows}\\
		\sum_{\substack{D\in\Sset\\ E\in\Tset_m}}F(D,E)&=\gamma T_m
		&&\text{for every }m\geq0,\label{eq:layers}
	\end{align}
	if and only if $j\geq\lfloor n/2\rfloor$.
	
	In the affirmative case the directional budgets can be
	constructed explicitly. No upper bound on the inflow
	at an individual target is asserted.
\end{theorem}

The support condition means that $F(D,E)=0$ whenever
$D\not\sim E$. Equation~\eqref{eq:rows} prescribes the
entire outgoing mass of each individual source, whereas
equation~\eqref{eq:layers} prescribes only the aggregate
incoming mass of each target run layer.

The distinction is essential. The stronger normalized
transport problem would require
\[
\sum_{D\in\Sset}F(D,E)=\gamma w(E)
\qquad\text{for every }E\in\Tset,
\]
thereby prescribing the incoming mass of every individual
target configuration. This positional feasibility
requirement is not asserted by Theorem~\ref{thm:mainB}.
We first establish the finite-composition comparison
needed in both proofs. The method is based on classical
convolution log-concavity and likelihood-ratio order
\cite{karlin,hoggar,shanthikumar,shaked,saumard}.
We give the details to obtain the exact strictness
statements and to make the subsequent arguments
self-contained.

\section{Product-weighted compositions and size bias}
\label{sec:kernel}
Let $g_s>0$ for all positive integers $s$, set $g_s=0$ for $s\leq0$,
and assume $g_s^2\geq g_{s-1}g_{s+1}$ for $s\geq2$. No summability
is required. For integers $r\geq1$ let $c_r=g^{*r}$, with convolution
on the integers, and put $c_0(t)=\mathbf1_{t=0}$. For fixed $N\geq1$
and $1\leq m\leq N$ give each ordered composition
$(s_1,\ldots,s_m)$ of $N$ into positive parts probability
\begin{equation}\label{eq:product}
 \frac{\prod_{i=1}^{m}g_{s_i}}{c_m(N)}.
\end{equation}
This is the usual product-weighted allocation setting.
For fixed $N$ and $m$ the normalizing sum is finite.
We denote expectation under this law by $\E_{N,m}$.

Recall that the $r$-fold convolution $c_r=g^{*r}$,
for $r\geq1$, is given by
\[
c_r(t)=
\sum_{\substack{s_1+\cdots+s_r=t\\s_1,\ldots,s_r\geq1}}
\prod_{i=1}^{r}g_{s_i}
=
[z^t]\left(\sum_{s\geq1}g_sz^s\right)^r.
\]
Here, following Graham, Knuth and
Patashnik~\cite[Section~5.4, p.~197, equation~(5.53)]{gkp1994},
the coefficient extraction operator $[z^t]$ selects
the coefficient of $z^t$ in a formal power series.
The second equality follows from the Cauchy product
of formal power series.

Thus $c_r(t)$ is the total weight of all compositions
of $t$ into exactly $r$ positive parts, each composition
being weighted by the product of its part weights.
This is the partition function of the corresponding
weighted allocation model
(cf.~\cite[Section~10, equations~(10.1)--(10.4)]{janson}),
after subtracting one from each part to obtain
nonnegative allocation coordinates.

In particular, $c_r(t)>0$ for $t\geq r$, whereas
$c_r(t)=0$ for $t<r$.

\begin{lemma}[Convolution and strict ratio comparison]
	\label{lem:ratio}
	For every integer $r\geq1$, the sequence $c_r=g^{*r}$
	is positive precisely at the integers $t\geq r$
	and is log-concave, that is,
	\[
	c_r(t)^2\geq c_r(t-1)c_r(t+1).
	\]
	Moreover, the ratio
	\[
	\mathcal Q_r(t)=\frac{c_{r+1}(t)}{c_r(t)}
	\]
	satisfies
	\[
	\mathcal Q_r(r)=0,\qquad
	\mathcal Q_r(t+1)>\mathcal Q_r(t)
	\quad\text{for every integer }t\geq r.
	\]
\end{lemma}

\begin{proof}
	We first establish the preservation of log-concavity
	under convolution. For a nonnegative log-concave
	sequence $a=(a_v)_{v\in\mathbb Z}$ with interval
	support, the associated Toeplitz matrix
	\[
	A=(a_{j-i})_{i,j\in\mathbb Z}
	\]
	has nonnegative minors of order two
	\cite{karlin,brenti}.
	
	Indeed, every such minor, with increasing row and
	column indices, has the form
	\[
	\begin{vmatrix}
		a_{x+d} & a_{x+d+e}\\
		a_x     & a_{x+e}
	\end{vmatrix}
	=
	a_{x+d}a_{x+e}-a_xa_{x+d+e},
	\]
	where $x\in\mathbb Z$ and $d,e$ are positive integers.
	We therefore need to establish
	\[
	a_{x+d}a_{x+e}\geq a_xa_{x+d+e}.
	\]
	If the right-hand side vanishes, the inequality
	is immediate. Otherwise, the interval support
	assumption ensures that all intervening terms
	are positive. By log-concavity, the successive
	ratios $a_{v+1}/a_v$ are nonincreasing throughout
	the positive support. Consequently,
	\[
	\frac{a_{x+d}}{a_x}
	=
	\prod_{\ell=0}^{d-1}
	\frac{a_{x+\ell+1}}{a_{x+\ell}}
	\geq
	\prod_{\ell=0}^{d-1}
	\frac{a_{x+e+\ell+1}}{a_{x+e+\ell}}
	=
	\frac{a_{x+d+e}}{a_{x+e}},
	\]
	which proves the required inequality.
	
	For two such sequences supported on the nonnegative
	integers, the product of their associated Toeplitz
	matrices represents their convolution. By the
	Cauchy--Binet formula~\cite[Section~1.1]{pinkus},
	each minor of order two of the product is a sum
	of products of nonnegative minors of order two,
	and is therefore nonnegative. Only finitely many
	intermediate indices contribute to the entries
	of any fixed minor. Taking adjacent rows and
	columns establishes log-concavity of the convolution.
	
	Induction on $r$ now proves the log-concavity
	of $c_r$. Its positive support follows directly
	from the representation of $c_r(t)$ as the total
	weight of compositions of $t$ into $r$ positive parts.
	
	We next establish the strict ratio comparison.
	For every fixed integer $h\geq1$, the ratio
	\[
	\frac{c_r(t-h)}{c_r(t)}
	\]
	is nondecreasing in $t\geq r$. Indeed, it vanishes
	for $r\leq t<r+h$, whereas for $t\geq r+h$ we have
	\[
	\frac{c_r(t-h)}{c_r(t)}
	=
	\prod_{\ell=0}^{h-1}
	\frac{c_r(t-\ell-1)}{c_r(t-\ell)}.
	\]
	Each factor is nondecreasing in $t$ by the
	log-concavity just established. Hence
	\[
	\mathcal Q_r(t)
	=
	\sum_{h\geq1}g_h\frac{c_r(t-h)}{c_r(t)}
	\]
	is nondecreasing.
	
	To establish strictness, observe that when $t$
	increases to $t+1$, the summand corresponding
	to $h=t-r+1$ increases from zero to
	\[
	g_{t-r+1}\frac{c_r(r)}{c_r(t+1)}>0.
	\]
	No other summand decreases. It follows that
	\[
	\mathcal Q_r(t+1)>\mathcal Q_r(t)
	\qquad(t\geq r).
	\]
	Finally, $\mathcal Q_r(r)=0$ because
	$c_{r+1}(r)=0$ and $c_r(r)>0$.
\end{proof}

Let $L_m$ be the length of the part containing a uniformly chosen one
of the $N$ units in a composition drawn from \eqref{eq:product}.
This is the size-biased part length (cf.\ \cite{patil}).

Write $F_m(t)=\Prb(L_m\leq t)$ and
$p_m(s)=\Prb(L_m=s)$ for its cumulative distribution
function and probability mass function, respectively.

\begin{proposition}[Strict size-biased ordering]\label{prop:sb}
For $1\leq m<N$, we have $L_{m+1}\st L_m$, with
\[
  F_{m+1}(t)>F_m(t)
  \qquad\text{for every integer }1\leq t\leq N-m.
\]
For $2\leq m<N$, the ratio $p_{m+1}(s)/p_m(s)$ is strictly
decreasing in $s$ on $\{1,\ldots,N-m+1\}$ and equals zero
at $s=N-m+1$.
\end{proposition}
\begin{proof}
For $m\geq2$, symmetry and the chance $s/N$ of sampling a unit in a
part of size $s$ give the mass
\[
 p_m(s)=\frac{ms g_s c_{m-1}(N-s)}{N c_m(N)},
 \qquad 1\leq s\leq N-m+1.
\]
It is positive throughout this support. Consequently the ratio on
that support is
\[
 \frac{p_{m+1}(s)}{p_m(s)}=
 \frac{(m+1)c_m(N)}{m c_{m+1}(N)}\mathcal Q_{m-1}(N-s),
\]
strictly decreasing by Lemma~\ref{lem:ratio}. For any two finite
probability masses $v_i,w_i$ with CDFs $V_t,W_t$ the identity
\begin{equation}\label{eq:cross}
 V_t-W_t=\sum_{\substack{i\leq t\\ h>t}}(v_iw_h-w_iv_h)
\end{equation}
follows by expanding $V_t(1-W_t)-W_t(1-V_t)$. With $v=p_{m+1}$
and $w=p_m$ all terms are nonnegative by the ratio comparison. The
pair $(1,N-m+1)$ gives a positive term at every interior threshold.
When $m=1$, $L_1=N$ is deterministic, and the two-part law is positive
throughout $1,\ldots,N-1$. This gives the same strict CDF conclusion.
\end{proof}

\begin{corollary}[Additive statistics and equality]\label{cor:add}
Let $\psi$ be a real function on the positive integers. If
$h(s)=\psi(s)/s$ is nonincreasing, then
\[
 \E_{N,m+1}\sum_{i=1}^{m+1}\psi(s_i)
 \geq \E_{N,m}\sum_{i=1}^{m}\psi(s_i)\qquad(1\leq m<N).
\]
For nondecreasing $h$ the inequality is reversed. In either case
equality at a step holds exactly when $h$ is constant on
$\{1,\ldots,N-m+1\}$.
\end{corollary}
\begin{proof}
	Recall that $L_m$ denotes the length of the part
	containing a uniformly chosen one of the $N$ units
	of a random composition of $N$ into $m$ positive
	parts, distributed according to \eqref{eq:product}.
	
	Conditional on a composition $(s_1,\ldots,s_m)$,
	the probability of selecting a unit belonging to
	its $i$th part is $s_i/N$. Consequently,
	\[
	\E\bigl[h(L_m)\mid(s_1,\ldots,s_m)\bigr]
	=
	\sum_{i=1}^{m}\frac{s_i}{N}h(s_i)
	=
	\frac1N\sum_{i=1}^{m}\psi(s_i).
	\]
	Taking expectations yields
	\[
	\E_{N,m}\sum_{i=1}^{m}\psi(s_i)
	=
	N\E h(L_m).
	\]
	The same identity holds for compositions into
	$m+1$ positive parts.
	
	We may therefore compare the expectations of the
	two additive statistics by comparing the distributions
	of the size-biased part lengths $L_m$ and $L_{m+1}$
	studied in Proposition~\ref{prop:sb}.
	Both random variables take values in
	$\{1,\ldots,N-m+1\}$, with respective distribution
	functions $F_m$ and $F_{m+1}$.
	
	By telescoping $h$ over this common range, we obtain
	\begin{align*}
		&\E_{N,m+1}\sum_{i=1}^{m+1}\psi(s_i)
		-\E_{N,m}\sum_{i=1}^{m}\psi(s_i)\\
		&\qquad =
		N\bigl(\E h(L_{m+1})-\E h(L_m)\bigr)\\
		&\qquad =
		N\sum_{t=1}^{N-m}
		\bigl(h(t)-h(t+1)\bigr)
		\bigl(F_{m+1}(t)-F_m(t)\bigr).
	\end{align*}
	By Proposition~\ref{prop:sb},
	\[
	F_{m+1}(t)-F_m(t)>0
	\qquad(1\leq t\leq N-m).
	\]
	Hence the difference of the expectations is
	nonnegative whenever $h$ is nonincreasing and
	nonpositive whenever $h$ is nondecreasing.
	
	In either case equality holds if and only if
	\[
	h(t)=h(t+1)
	\qquad(1\leq t\leq N-m),
	\]
	or, equivalently, if and only if $h$ is constant
	on $\{1,\ldots,N-m+1\}$.
\end{proof}In particular the expectations of the singleton count and of
$\sum_i s_i/(s_i+2)$ strictly increase with $m$ at fixed $N$.
For the former the ratio $h$ drops between 1 and 2, which belong to
the relevant range at every step. For the latter it decreases strictly.
Here the number of parts varies at fixed total. Efron's conditional
monotonicity theorem~\cite{efron} varies the conditioned sum at fixed
number of summands. Our comparison concerns marginal part lengths.
A coupling of the entire composition vectors would require further work.

\paragraph{Returning to the transport problem.}
We are now in a position to return to the two questions
formulated in Section~4. The preceding investigation
has established, for a general class of log-concave
part weights, how the distribution of a size-biased
part and the expectations of certain additive statistics
vary with the number of parts at fixed total.
In the permutohedron face lattice, the relevant parts
are the lengths of the runs of missing cuts, while
their weights are determined by the cardinalities
of the corresponding classes of labelled faces.

The specialization to factorial weights in
Section~\ref{sec:factorial} will allow us to express
ratios of consecutive-rank layer weights in terms
of the two additive statistics identified above.
Their strict monotonicity will yield the stochastic
interlacing of the nonsingleton-block counts in
Section~\ref{sec:interlacing}, thereby proving
Theorem~\ref{thm:mainA}. Once the unique coupling
of these counts has been determined, a further
question remains. Is there sufficient mass among
the source compositions admitting each required
direction of refinement to realize this coupling?
Section~\ref{sec:eligible} answers this question
affirmatively throughout the sharp interlacing
region, completing the proof of
Theorem~\ref{thm:mainB}.

\section{Factorial weights and marking identities}\label{sec:factorial}
We now specialize the general results of
Section~\ref{sec:kernel} to the factorial weights
arising from the face lattice of the permutohedron.
Our purpose is to establish explicit expressions
for the weights of the run layers and to derive
two marking identities through which the monotonicity
results of the preceding section can be brought
to bear on the comparison of consecutive ranks.
\subsection{The factorial kernel and its combinatorial origin}

In Section~\ref{sec:kernel} we considered ordered
compositions of a positive integer $N$ into $m$
positive parts, assigning to each composition
$(s_1,\ldots,s_m)$ a weight of the product form
\[
\prod_{i=1}^{m}g_{s_i}.
\]
We shall refer to the sequence of individual part
weights
\[
g=(g_s)_{s\geq1}
\]
as the \emph{weight kernel} of the composition model.
A kernel is said to be \emph{positive} if $g_s>0$
for every $s\geq1$, and \emph{log-concave} if
\[
g_s^2\geq g_{s-1}g_{s+1}
\qquad(s\geq2).
\]
As before, we extend the kernel to the integers
by setting $g_s=0$ for $s\leq0$.

We now identify the particular kernel arising from
the combinatorial structure of the permutohedron
face lattice.

Recall that a composition $a=(a_1,\ldots,a_j)$
of $n$ represents a class of labelled faces of
cardinality
\[
w(a)=\frac{n!}{a_1!\cdots a_j!}.
\]
Suppose that precisely $m$ of its parts are
nonsingletons. Reading these nonsingleton parts
from left to right, write their sizes as
\[
s_1+1,\ldots,s_m+1,
\qquad s_i\geq1.
\]
In the cut representation, the integers
$s_1,\ldots,s_m$ are precisely the lengths of
the maximal runs of missing cuts. Their sum is
the excess
\[
\sum_{i=1}^{m}s_i=n-j=k.
\]
Since every singleton part contributes a factor
$1!=1$ to the denominator of $w(a)$, we obtain
\[
w(a)
=n!\prod_{i=1}^{m}\frac{1}{(s_i+1)!}.
\]
Thus, apart from the common factor $n!$, the
cardinality of each class of labelled faces
factorizes into individual run weights.

This observation leads naturally to the
\emph{factorial kernel}
\[
\boxed{g_s=\frac{1}{(s+1)!}}
\qquad(s\geq1).
\]
Its first few terms are
\[
\frac12,\quad\frac16,\quad
\frac1{24},\quad\frac1{120},\quad
\frac1{720},\quad\ldots.
\]
The kernel is positive and strictly log-concave.
Indeed, its successive ratios satisfy
\[
\frac{g_{s+1}}{g_s}
=\frac{1}{s+2},
\]
which is strictly decreasing in $s$. Equivalently,
\[
\frac{g_s^2}{g_{s-1}g_{s+1}}
=\frac{s+2}{s+1}>1
\qquad(s\geq2).
\]
All the conclusions of Section~\ref{sec:kernel}
therefore apply to this specialization.

\subsection{Factorial convolution weights}

For integers $K\geq m\geq1$, write
\[
\Phi(K,m)
=
\sum_{\substack{s_1+\cdots+s_m=K\\
		s_1,\ldots,s_m\geq1}}
\prod_{i=1}^{m}\frac{1}{(s_i+1)!}
=c_m(K).
\]
Thus $\Phi(K,m)$ is the total factorial weight
of all ordered compositions of $K$ into exactly
$m$ positive parts.

In terms of ordinary generating functions, the
factorial kernel has generating function
\[
G(z)=\sum_{s\geq1}\frac{z^s}{(s+1)!}
=\frac{e^z-1-z}{z},
\]
and consequently
\[
\Phi(K,m)
=
[z^K]\left(\frac{e^z-1-z}{z}\right)^m.
\]
We adopt the conventions $\Phi(0,0)=1$ and
$\Phi(K,m)=0$ for infeasible indices, and take
binomial coefficients to be zero outside their
usual range.

Throughout this section, $\E_{K,m}$ denotes
expectation with respect to the probability
distribution
\[
\Prb(s_1,\ldots,s_m)
=
\frac{1}{\Phi(K,m)}
\prod_{i=1}^{m}\frac{1}{(s_i+1)!}
\]
on the ordered compositions of $K$ into $m$
positive parts.

We are now in a position to determine the total
mass carried by each run layer of the two consecutive
ranks under investigation. Recall that $S_m$ and
$T_m$ denote the total weights of the source and
target compositions, respectively, having exactly
$m$ nonsingleton parts. These quantities play a
central role in our investigation, since their
normalizations
\[
p_m=\frac{S_m}{S},
\qquad
q_m=\frac{T_m}{T}
\]
determine the probability distributions of the
two random variables $X$ and $Y$ introduced in
Section~1.

There are two distinct combinatorial contributions
to each of these layer weights. The first concerns
the possible lengths of the $m$ runs of missing
cuts and is captured by the factorial convolution
$\Phi(K,m)$. The second concerns the possible
placements of the singleton blocks among the
$m$ nonsingleton blocks, preserving the relative
order of the latter. While these placements give
rise to distinct compositions, they leave their
factorial weights unchanged.

For the source rank, the total length of the
runs is $k$ and the number of singleton blocks
is $j-m$. For the target rank, these quantities
become $k-1$ and $j+1-m$, respectively.
Combining the two contributions will provide
explicit expressions for $S_m$ and $T_m$ and,
in turn, prepare the comparison of their
likelihood ratios in Section~\ref{sec:interlacing}.
\begin{lemma}[Layer weights]\label{lem:weights}
The total weights of the source and target layers are
\begin{equation}\label{eq:weights}
 S_m=n!\binom jm\Phi(k,m),\qquad
 T_m=n!\binom{j+1}m\Phi(k-1,m).
\end{equation}
Moreover $(K+m)!\Phi(K,m)=m!\Sta{K+m}{m}$,
$S=j!\St{n}{j}$ and $T=(j+1)!\St{n}{j+1}$.
\end{lemma}
\begin{proof}
	Fix an ordered composition $(s_1,\ldots,s_m)$
	of the excess $k$ into $m$ positive parts.
	The corresponding nonsingleton blocks have sizes
	\[
	s_1+1,\ldots,s_m+1.
	\]
	To obtain a source composition of $n$ into $j$
	parts, we must insert the remaining $j-m$
	singleton parts while preserving the relative
	order of the nonsingleton parts.
	
	There are $m+1$ available positions for these
	insertions, namely before the first nonsingleton
	part, between consecutive nonsingleton parts,
	and after the last nonsingleton part.
	Each position may accommodate any nonnegative
	number of singleton parts.
	
	Writing $x_0,\ldots,x_m$ for their respective
	numbers, the admissible insertions are therefore
	in bijection with the nonnegative integer
	solutions of
	\[
	x_0+x_1+\cdots+x_m=j-m.
	\]
	By the classical \emph{stars-and-bars} argument,
	we represent the $j-m$ singleton parts by stars
	and the $m$ nonsingleton parts, in their prescribed
	order, by separating bars. Choosing the positions
	of the $m$ bars among the $j$ available positions
	gives
	\[
	\binom{(j-m)+m}{m}=\binom jm
	\]
	distinct placements.
	
	For example, if $j=6$, $m=3$ and the prescribed
	nonsingleton sizes are $(2,4,3)$, the arrangement
	\[
	\star\mid\star\star\mid\mid
	\]
	corresponds to $(x_0,x_1,x_2,x_3)=(1,2,0,0)$
	and yields the composition
	\[
	(1,2,1,1,4,3).
	\]
	
	Since each singleton part contributes a factor
	$1!=1$, every placement has the same weight
	\[
	n!\prod_{i=1}^{m}\frac1{(s_i+1)!}.
	\]
	Summing over all placements and all ordered
	compositions of $k$ into $m$ positive parts gives
	\[
	S_m
	=
	n!\binom jm
	\sum_{\substack{s_1+\cdots+s_m=k\\s_1,\ldots,s_m\geq1}}
	\prod_{i=1}^{m}\frac1{(s_i+1)!}
	=
	n!\binom jm\Phi(k,m).
	\]
	For the target layer, the number of blocks
	increases from $j$ to $j+1$, while the excess
	decreases from $k$ to $k-1$. The same argument
	therefore gives
	\[
	T_m=n!\binom{j+1}{m}\Phi(k-1,m).
	\]
	
	Finally, $(K+m)!\Phi(K,m)$ counts the ordered
	partitions of $[K+m]$ into $m$ nonsingleton
	blocks, classified according to their ordered
	block sizes. Equivalently, one may first form
	an unordered partition into $m$ nonsingleton
	blocks and then order these blocks in $m!$ ways.
	Hence
	\[
	(K+m)!\Phi(K,m)
	=m!\Sta{K+m}{m}.
	\]
	Summing the layer weights over all admissible
	values of $m$ counts all labelled faces in
	the respective ranks, yielding
	\[
	S=j!\St{n}{j},
	\qquad
	T=(j+1)!\St{n}{j+1}.
	\]
\end{proof}
In particular the normalized masses $p_m=S_m/S$, $q_m=T_m/T$ are
exactly the laws of $X,Y$ in Theorem~\ref{thm:mainA}. Their respective
positive supports are $[1,a]$ and $[1,b]$ on the integers, and masses
are extended by zero elsewhere. Conditional on run count $m$, the
ordered run shape has the law \eqref{eq:product} with total $k$ or
$k-1$, by the constant placement count.

\begin{lemma}[Singleton and excess marking]\label{lem:marking}
For $1\leq m\leq K$, let $Z_{K,m}=\E_{K,m}\#\{i:s_i=1\}$. Then
\begin{equation}\label{eq:Z}
 Z_{K,m}=\frac{m\Phi(K-1,m-1)}{2\Phi(K,m)}.
\end{equation}
For $1\leq m\leq k-1$, put $C_{k,m}=\E_{k-1,m}\sum_i s_i/(s_i+2)$.
Then
\begin{equation}\label{eq:C}
 (k-m)\Phi(k,m)=\Phi(k-1,m)C_{k,m}.
\end{equation}
Both statistics, $Z_{K,m}$ and $C_{k,m}$, are
strictly increasing functions of $m$ for fixed
$K$ and $k$, respectively, throughout their
respective admissible ranges. More precisely,
\begin{align*}
	Z_{K,m+1}&>Z_{K,m}
	&&\text{for }1\leq m<K,\\
	C_{k,m+1}&>C_{k,m}
	&&\text{for }1\leq m<k-1.
\end{align*}
\end{lemma}
\begin{proof}
	Both identities follow by weighted double counting
	of compositions with a distinguished part.
	We refer to the operation of distinguishing a part
	as \emph{marking}. Each possible choice of a mark
	is counted separately, with the weight of the
	underlying composition.
	
	For convenience, let $\mathcal C_{K,m}$ denote
	the set of ordered compositions of $K$ into $m$
	positive parts and write
	\[
	\omega(s_1,\ldots,s_m)
	=
	\prod_{i=1}^{m}\frac{1}{(s_i+1)!}
	\]
	for their factorial weight. Thus
	\[
	\Phi(K,m)
	=
	\sum_{\boldsymbol{s}\in\mathcal C_{K,m}}
	\omega(\boldsymbol{s}).
	\]
	
	\medskip
	\noindent\emph{Marking a singleton part.}
	Recall that
	\[
	Z_{K,m}
	=
	\E_{K,m}\#\{i:s_i=1\}
	\]
	is the expected number of parts of size one
	in a random factorially weighted composition
	of $K$ into $m$ positive parts.
	In the original ordered partition, each such
	part corresponds to a nonsingleton block
	of size two.
	
	By the definition of expectation,
	\[
	\Phi(K,m)Z_{K,m}
	=
	\sum_{\boldsymbol{s}\in\mathcal C_{K,m}}
	\omega(\boldsymbol{s})\#\{i:s_i=1\}.
	\]
	The right-hand side is precisely the total weight
	of all compositions in $\mathcal C_{K,m}$ with
	one distinguished part of size one.
	
	Removing the distinguished part produces a
	composition of $K-1$ into $m-1$ positive parts.
	Conversely, starting from any composition in
	$\mathcal C_{K-1,m-1}$, we may insert a
	distinguished part of size one in any of the
	$m$ available positions.
	
	Each insertion multiplies the factorial weight
	by
	\[
	g_1=\frac{1}{(1+1)!}=\frac12.
	\]
	Distinct insertion positions give distinct marked
	compositions, even when removing the marks would
	make the resulting compositions identical.
	
	Consequently, counting the same marked compositions
	by insertion rather than removal gives
	\[
	\Phi(K,m)Z_{K,m}
	=
	\frac{m}{2}\Phi(K-1,m-1),
	\]
	and division by $\Phi(K,m)$ proves
	\eqref{eq:Z}.
	
	\medskip
	\noindent\emph{Marking a unit of excess.}
	Consider now a composition
	$\boldsymbol{r}=(r_1,\ldots,r_m)$ of $k$ into
	$m$ positive parts. Each part $r_i$ contains
	$r_i-1$ units in excess of its minimum admissible
	size of one. Hence the total number of such
	units is independent of the composition and equals
	\[
	\sum_{i=1}^{m}(r_i-1)=k-m.
	\]
	We may therefore distinguish one unit of excess
	in exactly $k-m$ ways. Summing over all compositions
	in $\mathcal C_{k,m}$, the total weight of the
	resulting marked compositions is
	\[
	(k-m)\Phi(k,m).
	\]
	
	Alternatively, suppose that the distinguished
	unit belongs to a part $r_i\geq2$. Removing
	this unit shortens that part to
	\[
	s_i=r_i-1\geq1,
	\]
	leaving all other parts unchanged. The resulting
	composition $\boldsymbol{s}$ belongs to
	$\mathcal C_{k-1,m}$.
	
	Conversely, given a composition
	$\boldsymbol{s}\in\mathcal C_{k-1,m}$,
	we may increase its $i$th part from $s_i$
	to $s_i+1$. The enlarged part contains exactly
	$s_i$ units of excess, any one of which may
	be distinguished.
	
	The corresponding change in factorial weight
	is determined by the ratio
	\[
	\frac{g_{s_i+1}}{g_{s_i}}
	=
	\frac{(s_i+1)!}{(s_i+2)!}
	=
	\frac{1}{s_i+2}.
	\]
	Thus the total weight of all marked compositions
	obtained by enlarging the $i$th part of
	$\boldsymbol{s}$ is
	\[
	\omega(\boldsymbol{s})
	\frac{s_i}{s_i+2}.
	\]
	Summing first over the $m$ possible choices
	of the part to be enlarged and then over all
	compositions in $\mathcal C_{k-1,m}$ gives
	\begin{equation*}
		(k-m)\Phi(k,m)
		=
		\sum_{\boldsymbol{s}\in\mathcal C_{k-1,m}}
		\omega(\boldsymbol{s})
		\sum_{i=1}^{m}\frac{s_i}{s_i+2}
		=
		\Phi(k-1,m)
		\E_{k-1,m}\sum_{i=1}^{m}\frac{s_i}{s_i+2}
		=
		\Phi(k-1,m)C_{k,m},
	\end{equation*}
	which proves \eqref{eq:C}.
	
	\medskip
	\noindent\emph{Strict monotonicity.}
	It remains to establish the strict increase
	of $Z_{K,m}$ and $C_{k,m}$ with $m$ at fixed
	total. We apply Corollary~\ref{cor:add}
	separately to the two additive statistics.
	
For the first statistic, take
\[
\psi_1(s)=\mathbf1_{\{s=1\}}.
\]
The corresponding function $h_1$ is given by
\[
h_1(s)
=
\frac{\psi_1(s)}{s}
=
\frac{\mathbf1_{\{s=1\}}}{s}
=
\begin{cases}
	1,&s=1,\\
	0,&s\geq2.
\end{cases}
\]
Thus $h_1=\psi_1$, since the indicator function
is nonzero only when $s=1$.

The function $h_1$ is nonincreasing and satisfies
$h_1(1)>h_1(2)$. For every $1\leq m<K$, both
integers $1$ and $2$ belong to the relevant range
$\{1,\ldots,K-m+1\}$. The equality criterion
of Corollary~\ref{cor:add} therefore yields
\[
Z_{K,m+1}>Z_{K,m}.
\]
	
	For the second statistic, recall that
	\[
	C_{k,m}
	=
	\E_{k-1,m}\sum_{i=1}^{m}\frac{s_i}{s_i+2}.
	\]
	Accordingly, in Corollary~\ref{cor:add} we take
	\[
	\psi_2(s)=\frac{s}{s+2}.
	\]
	Although $\psi_2$ is strictly increasing, the
	function governing the comparison of expectations
	is
	\[
	h_2(s)
	=
	\frac{\psi_2(s)}{s}
	=
	\frac{1}{s+2},
	\]
	which is strictly decreasing on the positive
	integers.
	
	Applying Corollary~\ref{cor:add} with fixed
	total $N=k-1$, we therefore obtain
	\[
	C_{k,m+1}>C_{k,m}
	\qquad(1\leq m<k-1).
	\]
	This completes the proof.
	\end{proof}
The related beta-moment formula for associated Stirling numbers is
discussed in~\cite{beta}. We do not need it for these marking
arguments or the proofs below.

\section{Stochastic interlacing and aggregate coupling}
\label{sec:interlacing}

We now return to the stochastic interlacing problem
formulated in Theorem~\ref{thm:mainA}. Recall that
a singleton refinement either preserves the number
of nonsingleton blocks or decreases it by one.
Accordingly, a source composition belonging to
layer $m$ can contribute only to target layers
$m$ and $m-1$. These two possibilities naturally
lead us to compare the corresponding layer weights
through the ratios
\[
\frac{S_m}{T_m}
\qquad\text{and}\qquad
\frac{S_m}{T_{m-1}}.
\]
Since normalization of the source and target weights
multiplies both ratios by the same positive constant
$T/S$, their monotonicity properties are preserved
when passing to the corresponding probability
distributions.

The marking identities established in
Lemma~\ref{lem:marking} allow us to express these
ratios in terms of the expectations $C_{k,m}$ and
$Z_{k,m}$, whose strict monotonicity follows from
the size-biased comparison developed in
Section~\ref{sec:kernel}. We shall see that the
two ratios exhibit opposite monotonicity properties
throughout the coverage region. These properties
will yield the two stochastic inequalities
\[
Y\st X\st Y+1,
\]
and subsequently determine the unique joint
distribution of the two counts compatible with
the permitted directions of refinement.

\begin{lemma}[Opposite monotonicity of layer likelihood ratios]
	\label{lem:layers}
	On the common positive supports of the quantities
	appearing in each quotient,
	\begin{align}
		\frac{S_m}{T_m}
		&=
		\frac{j+1-m}{(j+1)(k-m)}C_{k,m},
		\label{eq:ratio1}\\
		\frac{S_m}{T_{m-1}}
		&=
		\frac{(j+2-m)(j+1-m)}{2(j+1)Z_{k,m}}.
		\label{eq:ratio2}
	\end{align}
	The first ratio is strictly increasing with $m$
	whenever $j\geq\lfloor n/2\rfloor$. The second ratio is strictly
	decreasing with $m$ without this restriction.
\end{lemma}

\begin{proof}
	We establish the two identities separately,
	using the expressions for the layer weights
	obtained in Lemma~\ref{lem:weights} and the
	marking identities of Lemma~\ref{lem:marking}.
	
	\medskip
	\noindent\emph{The same-layer ratio.}
	By \eqref{eq:weights},
	\begin{equation*}
		\frac{S_m}{T_m}
		=
		\frac{\binom jm}{\binom{j+1}m}
		\frac{\Phi(k,m)}{\Phi(k-1,m)}
		=
		\frac{j+1-m}{j+1}
		\frac{\Phi(k,m)}{\Phi(k-1,m)}.
	\end{equation*}
	The excess-marking identity \eqref{eq:C} gives
	\[
	\frac{\Phi(k,m)}{\Phi(k-1,m)}
	=
	\frac{C_{k,m}}{k-m},
	\]
	which proves \eqref{eq:ratio1}.
	
	On the common positive support we have $k-m>0$.
	Moreover,
	\[
	\frac{j+1-m}{k-m}
	=
	1+\frac{j+1-k}{k-m}.
	\]
	By \eqref{eq:coverage}, $j\geq\lfloor n/2\rfloor$ is equivalent
	to $j+1\geq k$. Under this condition the expression is positive
	and nondecreasing in $m$. Since $C_{k,m}$ is
	positive and strictly increasing in $m$ by
	Lemma~\ref{lem:marking}, their product, divided
	by the positive constant $j+1$, is strictly
	increasing.
	
	\medskip
	\noindent\emph{The downward ratio.}
	Again by \eqref{eq:weights},
	\begin{equation*}
		\frac{S_m}{T_{m-1}}
		=
		\frac{\binom jm}{\binom{j+1}{m-1}}
		\frac{\Phi(k,m)}{\Phi(k-1,m-1)}
		=
		\frac{(j+2-m)(j+1-m)}{m(j+1)}
		\frac{\Phi(k,m)}{\Phi(k-1,m-1)}.
	\end{equation*}
	The singleton-marking identity \eqref{eq:Z} gives
	\[
	\frac{\Phi(k,m)}{\Phi(k-1,m-1)}
	=
	\frac{m}{2Z_{k,m}},
	\]
	which proves \eqref{eq:ratio2}.
	
	The common positive support requires $m\geq2$.
	Since $k\geq2$, we have $Z_{k,1}=0$, and the
	strict monotonicity established in
	Lemma~\ref{lem:marking} implies $Z_{k,m}>0$
	throughout this support.
	
	The numerator
	\[
	(j+2-m)(j+1-m)
	\]
	is positive and strictly decreasing in $m$,
	whereas the denominator $2(j+1)Z_{k,m}$
	is positive and strictly increasing.
	Consequently, the second ratio is strictly
	decreasing, independently of the condition
	$j+1\geq k$.
	
	In both comparisons, a common positive support
	containing fewer than two indices requires no
	monotonicity comparison.
\end{proof}

We are now ready to prove the first of the two
theorems stated in Section~4. The preceding lemma
provides the likelihood-ratio comparisons needed
to establish stochastic interlacing. We first
derive the two stochastic inequalities separately
and then determine the joint distribution of
the two counts.

\begin{proof}[Proof of Theorem~\ref{thm:mainA}]
	Recall that the probability mass functions of
	$X$ and $Y$ are given by
	\[
	p_i=\Prb(X=i)=\frac{S_i}{S},
	\qquad
	q_i=\Prb(Y=i)=\frac{T_i}{T},
	\]
	with corresponding cumulative distribution
	functions
	\[
	P_m=\Prb(X\leq m),
	\qquad
	Q_m=\Prb(Y\leq m).
	\]
	Their respective positive supports are the integer
	intervals $[1,a]$ and $[1,b]$, where
	\[
	a=\min\{j,k\},
	\qquad
	b=\min\{j+1,k-1\}.
	\]
	As before, the probability masses are extended
	by zero outside their respective supports.
	
	\medskip
	\noindent\emph{The inequality $X\st Y+1$.}
	We first compare the distributions of $X$ and
	$Y+1$, whose probability masses are $p_i$ and
	$q_{i-1}$, respectively. Their positive supports
	are $[1,a]$ and $[2,b+1]$, with $a\leq b+1$.
	On their common positive support, the likelihood
	ratio
	\[
	\frac{p_i}{q_{i-1}}
	=
	\frac{T}{S}\frac{S_i}{T_{i-1}}
	\]
	is strictly decreasing by \eqref{eq:ratio2}.
	
	Applying the identity \eqref{eq:cross} with
	$v_i=p_i$ and $w_i=q_{i-1}$, we obtain
	\[
	P_m-Q_{m-1}
	=
	\sum_{\substack{i\leq m\\ h>m}}
	\bigl(p_iq_{h-1}-q_{i-1}p_h\bigr).
	\]
	Every summand is nonnegative. Indeed, a negative
	summand would require $q_{i-1}p_h>0$ with $i<h$.
	The relative positions of the two supports would
	then force both $i$ and $h$ to belong to their
	common positive support. The strict decrease of
	the likelihood ratio would consequently give
	\[
	\frac{p_i}{q_{i-1}}
	>
	\frac{p_h}{q_{h-1}},
	\]
	contradicting the assumed negativity.
	
	Moreover, for every $1\leq m\leq b$, the pair
	$(i,h)=(1,b+1)$ contributes the strictly positive
	quantity
	\[
	p_1q_b-q_0p_{b+1}=p_1q_b>0.
	\]
	Outside this range the two cumulative probabilities
	coincide. Hence
	\[
	Q_{m-1}\leq P_m,
	\qquad
	Q_{m-1}<P_m
	\quad\Longleftrightarrow\quad
	1\leq m\leq b.
	\]
	This establishes $X\st Y+1$ without any further
	restriction on $j$ and $k$.
	
	\medskip
	\noindent\emph{The inequality $Y\st X$
		and the sharp parameter condition.}
	Suppose first that $j+1\geq k$. Then $a\geq b$,
	and \eqref{eq:ratio1} implies that the likelihood
	ratio
	\[
	\frac{p_i}{q_i}
	=
	\frac{T}{S}\frac{S_i}{T_i}
	\]
	is strictly increasing on the common positive
	support.
	
	Applying \eqref{eq:cross} with $v_i=q_i$
	and $w_i=p_i$ gives
	\[
	Q_m-P_m
	=
	\sum_{\substack{i\leq m\\ h>m}}
	\bigl(q_ip_h-p_iq_h\bigr).
	\]
	On the common positive support, the strict increase
	of the likelihood ratio implies
	\[
	q_ip_h-p_iq_h>0
	\qquad(i<h).
	\]
	Any additional index belonging exclusively to
	the support of $X$ occurs at its right endpoint
	and therefore contributes only nonnegative terms.
	
	If $a=b\geq2$, the pair $(i,h)=(1,a)$ contributes
	a strictly positive term for every $1\leq m<a$,
	by the strict likelihood-ratio comparison.
	If $a>b$, the same conclusion follows from
	\[
	q_1p_a-p_1q_a=q_1p_a>0,
	\]
	since $q_a=0$ and $p_a>0$.
	Consequently,
	\[
	P_m\leq Q_m,
	\qquad
	P_m<Q_m
	\quad\Longleftrightarrow\quad
	1\leq m<a.
	\]
	The strict inequality range is empty when $a=1$.
	
	Conversely, suppose that $j+1<k$. In this case
	$a=j$ and $b=j+1$, whence
	\[
	P_j=1>Q_j.
	\]
	The inequality $Y\st X$ therefore fails.
	We have thus established
	\[
	Y\st X
	\quad\Longleftrightarrow\quad
	j+1\geq k.
	\]
	
	\medskip
	\noindent\emph{Existence and uniqueness of the coupling.}
	Any coupling supported on $Y\leq X\leq Y+1$
	necessarily satisfies
	\[
	Q_{m-1}\leq P_m\leq Q_m
	\]
	for every integer $m$, since the corresponding
	events satisfy the inclusions
	\[
	\{Y\leq m-1\}
	\subseteq
	\{X\leq m\}
	\subseteq
	\{Y\leq m\}
	\]
	on the support of the coupling.
	
	Conversely, suppose that $j+1\geq k$, so that
	both cumulative probability inequalities hold.
	Define a joint distribution on the permitted
	pairs of counts by
	\begin{align}
		\Prb(X=m,Y=m-1)
		&=Q_{m-1}-P_{m-1},
		\label{eq:downprob}\\
		\Prb(X=m,Y=m)
		&=P_m-Q_{m-1},
		\label{eq:sameprob}
	\end{align}
	and assign zero probability to all other pairs.
	
	Both quantities are nonnegative by stochastic
	interlacing. Their sum at source count $m$ is
	\begin{equation*}
		(Q_{m-1}-P_{m-1})+(P_m-Q_{m-1})
		=P_m-P_{m-1}=p_m.
	\end{equation*}
	Similarly, the total probability received at
	target count $m$ is
	\begin{equation*}
		(P_m-Q_{m-1})+(Q_m-P_m)
		=Q_m-Q_{m-1}=q_m.
	\end{equation*}
	The prescribed marginal distributions are
	therefore satisfied.
	
	To establish uniqueness, observe that in any
	coupling supported on $Y\leq X\leq Y+1$,
	the only way for the source count to exceed
	$m-1$ while the target count does not exceed
	$m-1$ is to have $X=m$ and $Y=m-1$.
	Consequently,
	\begin{equation*}
		\Prb(X=m,Y=m-1)
		=
		\Prb(Y\leq m-1)-\Prb(X\leq m-1)
		=
		Q_{m-1}-P_{m-1}.
	\end{equation*}
	This forces the probability in
	\eqref{eq:downprob}. The prescribed source
	marginal then forces the remaining probability
	in \eqref{eq:sameprob}. Hence the joint
	distribution of the two counts is unique.
\end{proof}

By Theorem~\ref{thm:mainA}, stochastic interlacing holds precisely
in the region
\[
 j\geq\lfloor n/2\rfloor
 \quad\Longleftrightarrow\quad 2j+1\geq n
 \quad\Longleftrightarrow\quad j+1\geq k.
\]
We call this the \emph{sharp interlacing region}, or simply the
\emph{sharp region}. By \eqref{eq:coverage}, the local requirement
that every target composition admit a permitted predecessor thus
characterizes the existence of a coupling of the run counts
supported on $Y\leq X\leq Y+1$.

We next translate the probabilities of this
unique coupling into amounts of mass to be
transported between the corresponding run layers.
Recall that multiplication by $S$ converts
probability units into the original units of
source mass.

\begin{corollary}[Aggregate directional amounts]
	\label{cor:u}
	Throughout the sharp interlacing region $j\geq\lfloor n/2\rfloor$,
	put
	\begin{equation}\label{eq:u}
		u_m=S(Q_{m-1}-P_{m-1}),
		\qquad 1\leq m\leq k.
	\end{equation}
	The unique coupling of the two run counts
	determines a corresponding decomposition of
	the total source mass $S_m$ into two directional
	amounts:
	\begin{itemize}
		\item the \emph{downward amount} $u_m$, transported
		from source layer $m$ to target layer $m-1$,
		thereby decreasing the number of nonsingleton
		blocks by one,
		
		\item the \emph{same-layer amount} $S_m-u_m$,
		transported from source layer $m$ to target
		layer $m$, thereby preserving the number
		of nonsingleton blocks.
	\end{itemize}
	
	These amounts satisfy the bounds and boundary
	conditions
	\begin{equation}\label{eq:bounds}
		0\leq u_m\leq S_m,\qquad
		u_1=0,\qquad u_k=S_k,
	\end{equation}
	as well as the aggregate target balance equations
	\begin{equation}\label{eq:balance}
		S_m-u_m+u_{m+1}=\gamma T_m,
		\qquad 1\leq m<k.
	\end{equation}
	
	For every nonempty intermediate source layer,
	that is, whenever $2\leq m<k$ and $S_m>0$,
	the downward amount $u_m$ and the same-layer amount
	$S_m-u_m$ are both strictly positive. Equivalently,
	\[
	0<u_m<S_m.
	\]
	
	Furthermore, on the aggregate transport graph
	with source capacities $S_m$ and target capacities
	$T_m$, the maximum transportable mass is
	$\min\{S,T\}$.
\end{corollary}
\begin{proof}
Scale \eqref{eq:downprob}--\eqref{eq:sameprob} by $S$. The boundary
conditions follow since the target support is at most $k-1$.
If $2\leq m<k$ and $S_m>0$, then $1\leq m-1<a$ and $m\leq b$,
so both strict CDF comparisons apply. For $S\leq T$ the resulting
aggregate flow respects both capacities and has volume $S$. If $S>T$,
scale it by $1/\gamma$ to obtain volume $T$ respecting both capacities.
The total capacities give the opposite bound.
\end{proof}

\section{Directional eligibility and aggregate transport}
\label{sec:eligible}
The unique coupling established in Section~\ref{sec:interlacing}
determines the amount $u_m$ of mass that must be transported from
source layer $m$ to target layer $m-1$. We must now show that
enough of the supply in layer $m$ belongs to sources that admit
a downward refinement.

Recall from Section~\ref{sec:preliminaries} that
\[
                   \Sset_m=\{D\in\Sset:\nu(D)=m\}
\]
is the set of source configurations having exactly $m$ runs of
missing cuts, equivalently $m$ nonsingleton blocks. Their total
factorial weight is
\[
                   S_m=\sum_{D\in\Sset_m}w(D).
\]
A downward refinement is possible precisely when at least one
of these runs has length one. Indeed, deleting the unique missing
cut of such a run splits a block of size two into two singleton
blocks, decreasing the nonsingleton count by one.

For $D\in\Sset$, let $z(D)$ denote the number of its singleton runs.
Define the \emph{eligible downward weight} of source layer $m$ by
\begin{equation}\label{eq:W}
 W_m=\sum_{\substack{D\in\Sset_m\\z(D)>0}}w(D).
\end{equation}
Thus $W_m$ is the part of $S_m$ carried by sources that can send
mass to layer $m-1$. Our objective is to prove
\[
                        u_m\leq W_m
\]
for every source layer in the sharp region.

If $m<k$, the $m$ positive run lengths sum to $k$, so at least one
run has length at least two. Every source in this layer therefore
admits a refinement preserving the run count. If $m=k$, all runs
are singletons and every permitted refinement decreases the count.
In this case $u_k=W_k=S_k$ by Corollary~\ref{cor:u}.

To estimate $W_m$ in the intermediate layers we shall need a bound
on the probability that a given run has length one. We first prove
a general estimate for the probability $\Prb(H=1)$ when $H$ is a
positive integer-valued random variable with a log-concave law.
\begin{lemma}[First atom of a log-concave law]\label{lem:atom}
If $H$ is a positive integer-valued random variable with log-concave
mass function of interval support and finite mean, then
$\Prb(H=1)\leq1/\E H$.
\end{lemma}
\begin{proof}
	For every positive integer $s$, write
	\[
	p_s=\Prb(H=s),
	\qquad
	B_s=\Prb(H\geq s)=\sum_{v\geq s}p_v.
	\]
	If $p_1=0$, the assertion is immediate.
	Suppose therefore that $p_1>0$.
	
	For every $s$ belonging to the positive support
	of $H$, we have
	\[
	\frac{B_s}{p_s}
	=
	\sum_{h\geq0}\frac{p_{s+h}}{p_s}.
	\]
	We claim that this expression is nonincreasing
	in $s$.
	
	Indeed, for every fixed positive integer $h$,
	whenever $p_{s+h}>0$, the interval support
	assumption allows us to write
	\[
	\frac{p_{s+h}}{p_s}
	=
	\prod_{i=0}^{h-1}
	\frac{p_{s+i+1}}{p_{s+i}}.
	\]
	By log-concavity, each successive ratio
	$p_{v+1}/p_v$ is nonincreasing in $v$ throughout
	the positive support. Hence the displayed product
	is nonincreasing in $s$.
	
	If the support has a finite upper endpoint,
	then $p_{s+h}$ vanishes whenever $s+h$ exceeds
	that endpoint. The corresponding ratio is zero
	and remains zero for all larger values of $s$
	within the positive support. Thus monotonicity
	is preserved also in this case.
	
	Since the summand corresponding to $h=0$ is
	identically one, summing over $h$ yields
	\[
	\frac{B_s}{p_s}
	\leq
	\frac{B_1}{p_1}
	=
	\frac{1}{p_1},
	\]
	where the last equality follows from $B_1=1$.
	Consequently,
	\[
	p_s\geq p_1B_s.
	\]
	This inequality also holds beyond the upper
	endpoint of a finite support, where both sides
	vanish.
	
	Using the identity $B_{s+1}=B_s-p_s$, we obtain
	\[
	B_{s+1}\leq(1-p_1)B_s.
	\]
	Iteration, starting from $B_1=1$, gives the
	geometric upper bound
	\[
	B_s\leq(1-p_1)^{s-1}.
	\]
	Finally, by the tail sum formula for positive
	integer-valued random variables,
	\[
	\E H
	=
	\sum_{s\geq1}\Prb(H\geq s)
	=
	\sum_{s\geq1}B_s
	\leq
	\sum_{s\geq1}(1-p_1)^{s-1}
	=
	\frac{1}{p_1}.
	\]
	Rearranging gives
	\[
	\Prb(H=1)\leq\frac1{\E H},
	\]
	as claimed.
\end{proof}

\begin{corollary}[Singleton count estimate]\label{cor:atom}
For the general product-weighted law of Section~\ref{sec:kernel},
let $Z$ count the singleton parts of a composition of $N$ into
$\ell$ positive parts. Then $\E Z\leq \ell^2/N$.
\end{corollary}
\begin{proof}
	Let $(s_1,\ldots,s_\ell)$ be a random composition
	of $N$ into $\ell$ positive parts, distributed
	according to the product-weighted probability
	law \eqref{eq:product}. Recall that
	\[
	\sum_{i=1}^{\ell}s_i=N
	\]
	and that the number of singleton parts is the
	random variable
	\[
	Z=\sum_{i=1}^{\ell}
	\mathbf1_{\{s_i=1\}}.
	\]
	
	If $\ell=1$, the only possible composition is
	$(N)$. In this case $Z=1$ when $N=1$ and $Z=0$
	otherwise, so the asserted inequality holds.
	Suppose henceforth that $\ell\geq2$.
	
	\medskip
	\noindent\emph{The distribution of an individual part.}
	Let $H=s_1$ denote the size of the first part.
	Since the remaining $\ell-1$ parts must all be
	positive, the possible values of $H$ are
	\[
	1\leq s\leq N-\ell+1.
	\]
	Fixing the first part at $s$ leaves a composition
	of $N-s$ into $\ell-1$ positive parts.
	The total weight of all such compositions is
	$c_{\ell-1}(N-s)$, while the first part contributes
	the additional factor $g_s$. Consequently,
	\begin{equation*}
		\Prb(H=s)
		=
		\frac{g_s}{c_\ell(N)}
		\sum_{\substack{s_2+\cdots+s_\ell=N-s\\
				s_2,\ldots,s_\ell\geq1}}
		\prod_{i=2}^{\ell}g_{s_i}
		=
		\frac{g_s c_{\ell-1}(N-s)}{c_\ell(N)}.
	\end{equation*}
	
	\medskip
	\noindent\emph{Log-concavity of the marginal distribution.}
	By assumption, the weight kernel $g$ is
	log-concave. By Lemma~\ref{lem:ratio}, the
	convolution sequence $c_{\ell-1}$ is also
	log-concave. Reversing the order of its indices
	preserves log-concavity, so the sequence
	\[
	s\longmapsto c_{\ell-1}(N-s)
	\]
	is log-concave as well.
	
	The pointwise product of two nonnegative
	log-concave sequences is log-concave. Indeed,
	writing $p_s=\Prb(H=s)$, we obtain
	\begin{equation*}
		p_s^2
		=
		\frac{g_s^2c_{\ell-1}(N-s)^2}{c_\ell(N)^2}
		\geq
		\frac{g_{s-1}g_{s+1}}{c_\ell(N)^2}
		c_{\ell-1}(N-s+1)c_{\ell-1}(N-s-1)
		=p_{s-1}p_{s+1}.
	\end{equation*}
	Since the kernel is positive, the support of $H$ is
	$\{1,\ldots,N-\ell+1\}$. Thus $H$ satisfies
	all the hypotheses of Lemma~\ref{lem:atom}.
	
	\medskip
	\noindent\emph{Expected number of singleton parts.}
	The product weight
	\[
	\prod_{i=1}^{\ell}g_{s_i}
	\]
	is invariant under permutations of the parts.
	Consequently, the random variables
	$s_1,\ldots,s_\ell$ are exchangeable and,
	in particular, have the same expectation.
	By linearity of expectation,
	\[
	N
	=
	\E\left(\sum_{i=1}^{\ell}s_i\right)
	=
	\sum_{i=1}^{\ell}\E s_i
	=
	\ell\E H.
	\]
	Hence
	\[
	\E H=\frac{N}{\ell}.
	\]
	Applying Lemma~\ref{lem:atom} now gives
	\[
	\Prb(H=1)
	\leq\frac{1}{\E H}
	=\frac{\ell}{N}.
	\]
	Finally, exchangeability and linearity of
	expectation yield
	\begin{equation*}
		\E Z
		=
		\sum_{i=1}^{\ell}
		\E\mathbf1_{\{s_i=1\}}\\
		=
		\sum_{i=1}^{\ell}\Prb(s_i=1)\\
		=
		\ell\Prb(H=1)\\
		\leq\frac{\ell^2}{N},
	\end{equation*}
	as claimed.
\end{proof}
\begin{lemma}[Marked eligible population]
	\label{lem:elig}
	Suppose that $j\geq\lfloor n/2\rfloor$ and
	$2\leq m\leq\lfloor k/2\rfloor$, where $k=n-j$.
	Let $(s_1,\ldots,s_{m-1})$ be a random composition
	of $k-1$ into $m-1$ positive parts, distributed
	according to the factorial-weighted law of
	Section~\ref{sec:factorial}, and let
	\[
	Z=\sum_{i=1}^{m-1}
	\mathbf1_{\{s_i=1\}}
	\]
	denote its number of singleton runs.
	Then
	\begin{equation}\label{eq:insert}
		\frac{W_m}{T_{m-1}}
		=
		\frac{(j+1-m)(j+2-m)}{2(j+1)}
		\E\left[\frac1{Z+1}\right].
	\end{equation}
\end{lemma}

\begin{proof}
	Recall that $W_m$ is the total weight of the
	source compositions belonging to layer $m$
	and admitting at least one downward refinement.
	Such a refinement is possible precisely when
	at least one of the $m$ runs of missing cuts
	has length one, corresponding to a block of
	size two in the underlying ordered partition.
	
	\medskip
	\noindent\emph{The weight of the eligible population.}
	Write
	\[
	\Phi_{\geq2}(k,m)
	=
	\sum_{\substack{r_1+\cdots+r_m=k\\
			r_1,\ldots,r_m\geq2}}
	\prod_{i=1}^{m}\frac1{(r_i+1)!}
	\]
	for the total factorial weight of the run shapes
	having no singleton runs. The restriction
	$r_i\geq2$ concerns run lengths and therefore
	corresponds to nonsingleton blocks of size
	at least three.
	
	It follows that the total factorial weight of
	the eligible run shapes is
	\[
	\Phi(k,m)-\Phi_{\geq2}(k,m).
	\]
	Accounting for all possible placements of the
	singleton blocks, as in Lemma~\ref{lem:weights},
	we obtain
	\[
	W_m
	=
	n!\binom jm
	\bigl(\Phi(k,m)-\Phi_{\geq2}(k,m)\bigr).
	\]
	
	\medskip
	\noindent\emph{Insertion of a marked singleton run.}
	Consider an ordered composition
	\[
	\boldsymbol{s}
	=(s_1,\ldots,s_{m-1})
	\]
	of $k-1$ into $m-1$ positive parts.
	Write
	\[
	z(\boldsymbol{s})
	=
	\#\{i:s_i=1\}
	\]
	for its number of singleton runs and
	$\omega(\boldsymbol{s})$ for its factorial weight.
	
	There are exactly $m$ positions at which a
	distinguished part of size one may be inserted,
	namely before the first part, between consecutive
	parts, or after the last part.
	
	Each insertion produces an eligible composition
	of $k$ into $m$ positive parts and multiplies
	the original factorial weight by
	\[
	g_1=\frac1{2!}=\frac12.
	\]
	The resulting composition contains exactly
	$z(\boldsymbol{s})+1$ singleton runs, one of
	which is distinguished.
	
	\medskip
	\noindent\emph{Accounting for the marking multiplicity.}
	The insertion procedure enumerates marked
	eligible compositions. Our objective, however,
	is to determine the total weight of the underlying
	unmarked compositions, with each counted exactly
	once.
	
	To see the distinction, consider the run shape
	$(1,1,4)$. Either of its first two parts may
	be distinguished and subsequently removed,
	in both cases yielding the shorter shape $(1,4)$.
	Thus the same unmarked composition occurs twice
	in the insertion procedure.
	
	More generally, an eligible composition
	$\boldsymbol{r}$ containing $q$ singleton runs
	admits exactly $q$ possible choices of the
	distinguished singleton. Removal of any one
	of them produces a shorter composition
	$\boldsymbol{s}$ satisfying
	\[
	z(\boldsymbol{s})=q-1.
	\]
	Consequently, assigning to each marked occurrence
	the fraction
	\[
	\frac1q
	=\frac1{z(\boldsymbol{s})+1}
	\]
	of its factorial weight ensures that the total
	contribution of all its marked occurrences is
	exactly $\omega(\boldsymbol{r})$.
	
	Summing over the $m$ insertion positions and
	over all shorter compositions therefore gives
	\begin{equation*}
		\Phi(k,m)-\Phi_{\geq2}(k,m)
=
		\frac m2
		\sum_{\boldsymbol{s}\in\mathcal C_{k-1,m-1}}
		\frac{\omega(\boldsymbol{s})}
		{z(\boldsymbol{s})+1}
		=
		\frac m2\Phi(k-1,m-1)
		\E\left[\frac1{Z+1}\right],
	\end{equation*}
	where the last equality follows from the
	definition of the factorial-weighted probability
	distribution.
	
	\medskip
	\noindent\emph{Comparison with the target population.}
	By Lemma~\ref{lem:weights},
	\[
	T_{m-1}
	=
	n!\binom{j+1}{m-1}\Phi(k-1,m-1).
	\]
	Combining the preceding identities yields
	\[
	\frac{W_m}{T_{m-1}}
	=
	\frac{\binom jm}{\binom{j+1}{m-1}}
	\frac m2
	\E\left[\frac1{Z+1}\right].
	\]
	Finally,
	\[
	\frac{\binom jm}{\binom{j+1}{m-1}}
	=
	\frac{(j+1-m)(j+2-m)}{m(j+1)},
	\]
	and substitution proves \eqref{eq:insert}.
\end{proof}

It is important to distinguish the preceding
insertion argument from an actual transport
construction. The argument operates on ordered
run shapes and determines the total weight of
the eligible source population. Once the positions
of the singleton blocks are prescribed, some of
the insertions considered above may be unavailable.
The resulting positional constraints will become
central when we address individual target demands.

\begin{lemma}[Strict rank-ratio bound]
	\label{lem:rank}
	For every $1\leq j\leq n-2$,
	\[
	\gamma=\frac ST<\frac{j}{2(n-j)}=\frac{j}{2k}.
	\]
\end{lemma}

\begin{proof}
	We establish the inequality by double counting
	the permitted singleton-refinement edges between
	the two consecutive ranks of labelled ordered
	partitions. This is a restricted version of the
	adjacent-rank degree argument
	(cf.~\cite{rossi}).
	
	\medskip
	\noindent\emph{Counting from the source rank.}
	Consider a source face
	\[
	x=(B_1|\cdots|B_j)
	\]
	and write $b_i=|B_i|$ for its block sizes.
	Recall that
	\[
	\sum_{i=1}^{j}b_i=n,
	\qquad
	\sum_{i=1}^{j}(b_i-1)=n-j=k.
	\]
	
	Let $d_{\mathrm{sing}}(b)$ denote the number of
	ordered refinements of a block of size $b$ into
	two nonempty blocks, at least one of which is
	a singleton.
	
	If $b=1$, no refinement is possible.
	If $b=2$, the two elements form singleton
	blocks that can be arranged in exactly two
	different orders.
	
	If $b\geq3$, there are $b$ possible choices
	of the element forming the singleton block.
	For each such choice, the singleton may precede
	or follow the complementary block. Since the
	complementary block contains at least two
	elements, these $2b$ refinements are distinct.
	
	Consequently,
	\[
	d_{\mathrm{sing}}(b)
	=
	\begin{cases}
		0,&b=1,\\
		2,&b=2,\\
		2b,&b\geq3.
	\end{cases}
	\]
	Equivalently,
	\[
	d_{\mathrm{sing}}(b)
	=
	2(b-1)+2\mathbf1_{\{b\geq3\}}.
	\]
	Summing over the blocks of $x$, its degree
	in the singleton-refinement graph is therefore
	\begin{equation*}
		\deg_{\mathrm{sing}}(x)
		=
		\sum_{i=1}^{j}d_{\mathrm{sing}}(b_i)
		=
		2\sum_{i=1}^{j}(b_i-1)
		+2\sum_{i=1}^{j}\mathbf1_{\{b_i\geq3\}}
		=
		2k+2\#\{i:b_i\geq3\}
		\geq2k.
	\end{equation*}
	Since there are $S$ labelled source faces,
	the total number of permitted edges is at
	least $2kS$.
	
	\medskip
	\noindent\emph{Counting from the target rank.}
	Consider now a target face
	\[
	y=(C_1|\cdots|C_{j+1}).
	\]
	Each predecessor is obtained by merging two
	consecutive blocks. There are exactly $j$
	boundaries at which such a merger may be
	performed.
	
	A merger corresponds to a permitted singleton
	refinement precisely when at least one of the
	two adjacent blocks is a singleton. Hence
	\[
	\deg_{\mathrm{sing}}(y)
	=
	\#\bigl\{i:
	1\leq i\leq j,\,
	\min\{|C_i|,|C_{i+1}|\}=1
	\bigr\}
	\leq j.
	\]
	Since there are $T$ labelled target faces,
	the total number of permitted edges is at
	most $jT$.
	
	\medskip
	\noindent\emph{Double counting.}
	Since $k\geq2$, the source rank contains labelled
	faces of composition
	\[
	(k+1,1,\ldots,1),
	\]
	whose first block has size at least three.
	Every such face has degree strictly greater
	than $2k$. Consequently, denoting the set of
	permitted labelled edges by
	$\mathcal E_{\mathrm{sing}}$, we obtain
	\[
	2kS
	<|\mathcal E_{\mathrm{sing}}|
	\leq jT.
	\]
	Dividing by $2kT$ yields
	\[
	\gamma=\frac ST<\frac{j}{2k},
	\]
	as claimed.
\end{proof}

\begin{proposition}[Strict eligible-weight bound]
\label{prop:W}
Suppose that $j\geq\lfloor n/2\rfloor$.
Then
\[
             0\leq u_m\leq W_m
\]
for every source layer $m$.
Moreover, for every $2\leq m<k$ such that
$S_m>0$, both inequalities are strict,
\[
             0<u_m<W_m.
\]
\end{proposition}
\begin{proof}
By \eqref{eq:coverage}, the hypothesis is equivalent to $j\geq k-1$.
Consider first $2\leq m\leq k/2$. All relevant layers have positive
weight. Let $Z$ be the number of singleton runs in the factorial-weighted
composition of $k-1$ into $m-1$ parts used in Lemma~\ref{lem:elig}.
The function $z\mapsto 1/(1+z)$ is convex and decreasing on $[0,\infty)$.
Jensen's inequality gives the first comparison below, and the bound
on $\E Z$ in Corollary~\ref{cor:atom} gives the second.
\[
 \E\left[\frac1{1+Z}\right]\geq\frac1{1+\E Z}
 \geq\frac1{1+(m-1)^2/(k-1)}.
\]
Substitution into the marking identity \eqref{eq:insert} yields

\begin{equation}\label{eq:Wlower}
 \frac{W_m}{T_{m-1}}\geq
 \frac{(j+1-m)(j+2-m)}{2(j+1)(1+(m-1)^2/(k-1))}.
\end{equation}
After division by $j/(2k)$, the right side equals
\[
 \frac{k}{1+(m-1)^2/(k-1)}
 \left(1-\frac{m-1}{j}\right)
 \left(1-\frac{m-1}{j+1}\right).
\]
Both parenthesized factors are positive and nondecreasing in $j$
for $j\geq k-1$. Evaluating this normalized lower bound at $j=k-1$
and multiplying back by $j/(2k)$ gives
\begin{equation}\label{eq:decisive}
 \frac{W_m}{T_{m-1}}\geq\frac{j}{2k}
 \frac{(k-m)(k+1-m)}{k-1+(m-1)^2}>\frac{j}{2k}>\gamma.
\end{equation}
For the first strict comparison, the numerator of the middle fraction
exceeds its denominator by
\[
 (k-m)(k+1-m)-\bigl(k-1+(m-1)^2\bigr)=k(k-2m)+m>0.
\]
The final strict comparison is the rank bound of Lemma~\ref{lem:rank}.
To see why this suffices, recall that target layer $m-1$ receives
$S_{m-1}-u_{m-1}$ from its own layer. The balance equation
\eqref{eq:balance} and the bounds \eqref{eq:bounds} therefore give
\[
  u_m=\gamma T_{m-1}-(S_{m-1}-u_{m-1})
       \leq\gamma T_{m-1}<W_m.
\]

If $m>k/2$, a composition of $k$ into $m$ runs cannot have every run
of length at least two. Hence $W_m=S_m$ and the result follows from
Corollary~\ref{cor:u}, including its strict intermediate-layer bound.
Finally $u_1=W_1=0$, since the one-run shape has length $k\geq2$.
At $m=k$, $u_k=W_k=S_k$, also when that layer is empty ($j=k-1$).
When $k=2,3$ the lower-half estimate is not needed. Strict positivity
of $u_m$ in every nonempty intermediate layer was proved in
Corollary~\ref{cor:u}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mainB}]
Assume $j+1\geq k$. For each source $D\in\Sset_m$ assign downward
reserve
\begin{equation}\label{eq:reserve}
 \rho_m(D)=\begin{cases}
  w(D)u_m/W_m,&z(D)>0,\\
  0,&z(D)=0.
 \end{cases}
\end{equation}
When $W_m=0$ there is no eligible source in that layer and $u_m=0$.
By Proposition~\ref{prop:W} these reserves belong to $[0,w(D)]$ and
sum to $u_m$. Distribute each positive reserve over the available
singleton-run deletions and each positive complementary budget over
the available endpoint deletions of longer runs, for example equally
within each direction. Both directions exist whenever their assigned
budgets are positive. A downward edge requires $z(D)>0$, and a
same-layer edge exists unless $m=k$, in which case the complement
vanishes. Thus each source is exhausted and \eqref{eq:balance} gives
exactly \eqref{eq:layers}. Conversely, any allocation satisfying
\eqref{eq:rows} and \eqref{eq:layers},
after division by $S$ and projection onto
the corresponding run counts, induces a
coupling of $X$ and $Y$ supported on
\[
Y\leq X\leq Y+1.
\]
By Theorem~\ref{thm:mainA}, the existence
of such a coupling necessarily implies
\[
j\geq\lfloor n/2\rfloor.
\]
This completes the proof of
Theorem~\ref{thm:mainB}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counts}]
The stochastic interlacing assertion and
the uniqueness of the corresponding joint
distribution of the two counts follow from
Theorem~\ref{thm:mainA}.

Theorem~\ref{thm:mainB} establishes that
this joint distribution can be realized
through the permitted singleton refinements,
with exact individual source masses and
aggregate target demands.

It remains to establish strict positivity
on every permitted composition edge.
For every nonempty intermediate source layer,
Proposition~\ref{prop:W} gives
\[
0<u_m<W_m.
\]
Consequently, every source admitting a
downward refinement receives a strictly
positive downward reserve, while retaining
a strictly positive complementary budget
for same-layer refinements. A source in that layer with $z(D)=0$
can refine only within the layer and retains its entire mass for
that purpose, by \eqref{eq:reserve}.

At $m=1$ the unique run has length $k\ge2$, so only the same-layer
direction is available. If the layer $m=k$ is present, all runs
are singletons and only the downward direction is available.
In either case the full supply goes in the only permitted direction.

Dividing each positive directional budget
equally among the permitted refinements
in that direction therefore assigns strictly
positive mass to every permitted composition
edge, without altering the prescribed
source masses or aggregate target demands.
\end{proof}

\section{Aggregate versus positional feasibility}\label{sec:failure}
\subsection{An example on four labels}
Consider $(n,j,k)=(4,2,2)$. Write $12,23,13$ for the source sets
of missing cuts and $1,2,3$ for the target sets. The sources represent
the words $(3,1),(1,3),(2,2)$, with respective weights $4,4,6$.
All three targets have weight $12$. The target count $Y$ is always
one, while $X$ is one or two with probabilities $4/7$ and $3/7$.
The two directional totals are forced. All six units of the third
source move down a run layer and the other eight units stay in their
layer. Equal division in each row gives the left array below.
\[
 \begin{array}{c|rrr}
      &1&2&3\\\hline
 12&2&2&0\\
 23&0&2&2\\
 13&3&0&3\\\hline
    &5&4&5
 \end{array}
 \qquad\longrightarrow\qquad
 \begin{array}{c|rrr}
      &1&2&3\\\hline
 12&5/3&7/3&0\\
 23&0&7/3&5/3\\
 13&3&0&3\\\hline
    &14/3&14/3&14/3
 \end{array}
\]
Moving $1/3$ from each end to the middle, within the first two
rows, restores the exact margins. All directional budgets survive.
At larger sizes even the freedom to redistribute within each
direction may be insufficient.

\subsection{An obstruction with fixed reserves}
Theorem~\ref{thm:mainB} prescribes the total inflow at each run layer
but not the distribution within it. In increasing pairs ($\gamma\leq1$),
a stronger problem is to impose additionally
\begin{equation}\label{eq:poscap}
 \sum_D F(D,E)\leq w(E)\qquad\text{for every target }E.
\end{equation}
Fully normalized transport would require the exact individual margin
$\gamma w(E)$ instead. In decreasing pairs the aggregate allocation
can be scaled by $1/\gamma$ to saturate the target layers while using
only a fraction of each source capacity, but again individual target
margins do not follow. Neither stronger positional statement is
asserted by the present results.

\begin{proposition}[An obstruction to proportional eligible reserves]
\label{prop:obstruction}
For $(n,j,k)=(16,11,5)$ the reserves \eqref{eq:reserve} cannot be
realized subject to \eqref{eq:poscap}, regardless of the choice of
allocation within either direction.
\end{proposition}
\begin{proof}
For brevity scale all weights by dividing by $K=16!/1440$. Formula
\eqref{eq:weights} yields
\[
\begin{array}{c|rrrrr|r}
 m&1&2&3&4&5&\text{total}\\\hline
 S_m/K&22&1760&17325&39600&20790&79497\\
 T_m/K&144&6600&39600&44550&0&90894
\end{array}
\]
Hence $\gamma=26499/30298<1$. Every three-run source has a singleton
run, so $W_3=S_3$, and \eqref{eq:u} gives
\[
 \frac{u_3}{W_3}=
 \frac{\gamma(144+6600)-(22+1760)}{17325}
 =\frac{125978}{530215}>\frac29.
\]
Consider $E=\{1,2,4,5\}$ in $[15]$. Its two run lengths are 2 and 2,
so $w(E)=40K$. For each $a=7,\ldots,15$, $D_a=E\cup\{a\}$ has
weight $20K$ and exactly one singleton run. Its only downward edge
is to $E$. Thus the nine sources force total inflow at least
$180K(u_3/W_3)>40K$, violating \eqref{eq:poscap}.
\end{proof}

At this pair every normalized transport must change some individual
directional budgets.
The global amount $u_m$ is forced, whereas the prescription
$\rho_m(D)$ is a choice. To see the loss incurred by forgetting position,
consider the source $(2,2)$ at $n=4$. It reaches the type of $(1,2,1)$
but neither singleton split yields that particular ordering.

\section{Sharp connectivity and linear diameter}
\label{sec:exchange}

The obstruction established in
Section~\ref{sec:failure} concerns the amounts
assigned to particular directions of refinement
at individual sources. To correct the target
loads, we now allow these amounts to change,
while preserving the total mass sent by
each source.

Recall from Subsection~1.4 that
$\mathcal X_{n,j}$ denotes the
\emph{target exchange graph} associated with
the singleton-refinement transport problem
between ordered partitions of $[n]$ into
$j$ and $j+1$ blocks.

Its vertices are the target compositions
of $n$ into $j+1$ positive parts, and two
distinct vertices are adjacent precisely
when they admit a common permitted predecessor.

We now describe this graph in terms of
missing cuts. Put
\[
N=n-1,\qquad r=k-1=n-j-1.
\]
Under the correspondence between compositions
and sets of missing cuts established in
Section~\ref{sec:preliminaries}, the vertex
set of the exchange graph is
\[
V(\mathcal X_{n,j})
=\Tset
=\{U\subseteq[N]:|U|=r\}.
\]

For two distinct targets $U,V\in\Tset$,
we write $U\asymp V$ whenever they are
adjacent in $\mathcal X_{n,j}$. Thus
\[
U\asymp V
\quad\Longleftrightarrow\quad
\exists D\in\Sset:
\ D\sim U,\quad D\sim V.
\]

Since $|U|=|V|=r$ and $|D|=r+1$,
such a common predecessor, whenever it
exists, is necessarily unique and satisfies
\[
D=U\cup V.
\]
Consequently, adjacent targets differ by
the exchange of exactly one missing cut.

There is, however, an additional requirement
on this exchange. If $x\notin U$ and $y\in U$,
then the exchange from $U$ to
\[
V=(U\cup\{x\})\setminus\{y\}
\]
is permitted precisely when both $x$ and $y$
are endpoints of runs in the common
predecessor $D=U\cup\{x\}$.

In the binary-word representation, a one
denotes a missing cut. We first insert a one
at site $x$, examine the endpoint status of
both sites in the resulting word, and then
remove the one at site $y$. The order of
these operations matters, since an insertion
may transform a previously eligible endpoint
into an interior site of a run.
\begin{theorem}\label{thm:exchange}
The target exchange graph $\mathcal X_{n,j}$ is connected if and only
if $j\geq\lfloor n/2\rfloor$. Throughout this region,
\[
           r\leq\operatorname{diam}(\mathcal X_{n,j})\leq6r,
           \qquad r=k-1.
\]
\end{theorem}
\begin{proof}
\emph{Necessity.}
If $j<\lfloor n/2\rfloor$, then $n\geq2(j+1)$. A target composition with all
$j+1$ parts at least two has no permitted predecessor and hence is
isolated. Since $1\leq r<N$, the graph contains other vertices.

\medskip
\noindent\emph{Connectivity in composition notation.}
Assume $j\geq\lfloor n/2\rfloor$. By \eqref{eq:coverage} this means
$j+1\geq k$, or equivalently $N\geq2r$. A singleton part can
be moved past a part $a\geq2$ in one exchange. Indeed, merging the
two gives $a+1$, whose two endpoint refinements give $(1,a)$ and
$(a,1)$. We may therefore bring any two consecutive occurrences of
a singleton together by successive exchanges.

The excess of a target above the all-ones word of the same length
is $r$. If the number $m$ of nonsingleton parts is less than $r$,
some part $a$ is at least three. There are also at least two
singletons, since $j+1-m\geq r+1-m\geq2$. Bring two together and
merge them into a two. The resulting source admits two refinements
of interest. Splitting the new two recovers the old target, whereas
splitting $a$ into $(1,a-1)$ gives a new target. The two is now
retained and $a-1$ is still a nonsingleton, so the count increases
from $m$ to $m+1$.

After finitely many repetitions the $r$ nonsingletons are all twos.
Moving the singletons to the right gives a common target consisting
of $r$ twos followed by $j-k+2$ ones. This proves connectivity.
When $r=1$, the union of any two distinct one-site sets has both
sites as endpoints, so the graph is complete. This also covers
$j=1$, $k=2$.

\medskip
\noindent\emph{A uniform bound on the number of exchanges.}
The preceding construction may move a singleton through many parts.
To bound the distance independently of $j$, we write the common
target as the binary word
\[
                         (10)^r0^{N-2r}.
\]
Keep an initial segment of copies of $10$ fixed. The remaining suffix
has length $L$ and contains $t$ ones, where $L\geq2t$. If $t>0$,
we shall obtain $10$ at the start of this suffix in at most three
exchanges. Number its sites from the left, starting at one. The site
immediately before this suffix, if present, is zero.

\begin{itemize}
\item If the suffix starts with $10$, the next pair is ready.
For $00$, insert at site one and remove the rightmost old one.
The inserted one has a zero on its right, and the removed one has
a free right end in the common source.

\item For $01$, if site three is zero or absent, insert at site one
and remove the one at site two. These are the two ends of a run of
length two. If site three is one, insert farther to the right at
a vacant last site or at one site of a pair of adjacent zeros in the
tail beginning at site three. Remove the one at site two, which
still has a zero on its left. We have reached the case $00$.

\item For $11$, use the same choice of an insertion site in the tail
and remove the first one. It has a free left end. The suffix now
starts with $01$, already treated above.
\end{itemize}

It remains to justify the two choices in the tail. A nonempty tail
ending in one and containing no adjacent zeros has at most as many
zeros as ones, since every zero is followed by a distinct one. If it
also starts in one, the inequality is strict. In the case $11$, the
tail has $L-t$ zeros and $t-2$ ones, hence strictly more zeros. In
the case $01$ requiring an auxiliary insertion, it has $L-t-1$ zeros
and $t-1$ ones and starts in one. Both cases therefore admit the
required insertion. The inserted site is an endpoint because either
the word ends there or the other zero of the pair remains vacant.

For example, starting with $1100$, the construction gives
\[
              1100\ \longrightarrow\ 0101\
                    \longrightarrow\ 1001\ \longrightarrow\ 1010.
\]
The first two exchanges use the common source $1101$, and the
last uses $1011$. Thus the first two steps could be combined into a
single exchange. The construction only requires an upper bound.
After fixing a pair $10$, the new suffix satisfies $L-2\geq2(t-1)$.
Thus at most $3r$ exchanges suffice to reach the common target.
Reversing the path from a second vertex proves the upper bound $6r$.

Finally, $N\geq2r$ allows two disjoint $r$-sets. One exchange can
introduce at most one element of the destination set, so their
distance is at least $r$.
\end{proof}

\section{Signed correction, sign test and exact failure}\label{sec:signed}
Throughout this section assume $j\geq\lfloor n/2\rfloor$, so every
target has a permitted predecessor. We wish to redistribute
mass within each source row so that the resulting column sums are
exactly the prescribed target demands. Many different redistributions
can have the same effect on the columns. We select one by minimizing
a quadratic cost and then determine when it respects the sign of
every payment.

\subsection{The discrepancy and the exchange chain}
Let $F_0$ be any array supported on the permitted edges, strictly
positive there, with row sums $w(D)$. For $D\in\Sset$ and $E\in\Tset$
put
\[
  p_D(E)=\frac{F_0(D,E)}{w(D)},\qquad
  M(E)=\sum_{D\in\Sset}F_0(D,E),\qquad
  b(E)=M(E)-\gamma w(E).
\]
Thus $p_D$ is the distribution of a child of $D$, $M(E)$ is the
initial load at $E$, and $b(E)$ is its excess over demand. A negative
excess is a deficit. Coverage gives $M(E)>0$ for every $E$, and
\[
               \sum_{E\in\Tset}b(E)=S-\gamma T=0.
\]
If $F_0$ realizes the aggregate quotas, the excesses sum to zero
even within each layer. The following construction uses only the
displayed global identity.

Starting at $E$, choose a source $D$ with probability $F_0(D,E)/M(E)$
and then a child $E'$ of $D$ with probability $p_D(E')$. The first
choice traces a unit of incoming mass back to its source. The second
redistributes it according to the original row law. The transition
matrix $K$ and the associated conductances $c$ satisfy
\[
 c(E,E')=\sum_{D\in\Sset}w(D)p_D(E)p_D(E'),\qquad
 K(E,E')=\frac{c(E,E')}{M(E)}.
\]
Indeed, summing $c(E,E')$ over $E'$ gives $M(E)$. Symmetry of $c$
gives detailed balance for the probability distribution $\pi(E)=M(E)/S$,
since $\pi(E)K(E,E')=c(E,E')/S$. The chain can return to $E$ in
one step. Its transitions between distinct states are precisely the
edges of $\mathcal X_{n,j}$, so Theorem~\ref{thm:exchange} gives
irreducibility.

\subsection{The potential equation and the corrected array}
Define the weighted graph Laplacian $L=\operatorname{diag}(M)(I-K)$.
For a real function $h$ on the targets,
\[
 (Lh)(E)=\sum_{E'\in\Tset}c(E,E')\bigl(h(E)-h(E')\bigr),\qquad
 h^{\mathsf T}Lh
 =\frac12\sum_{\substack{E\in\Tset\\E'\in\Tset}}c(E,E')\bigl(h(E)-h(E')\bigr)^2.
\]
The factor $1/2$ accounts for the two orders of each pair. The
quadratic form vanishes exactly when $h$ is constant along every
exchange edge and hence, by connectivity, constant on all targets.
The range of the symmetric matrix $L$ is therefore the space of
vectors of sum zero. In particular,
\[
                              Lh=b
\]
has a solution unique up to addition of a constant. One may require
$\sum_E\pi(E)h(E)=0$ or prescribe the value at a single target.

For each source write $\barh_D$ for the mean potential of its
children and define the corrected payments by
\[
     \barh_D=\sum_{E\in\Tset}p_D(E)h(E),\qquad
     F_h(D,E)=F_0(D,E)\bigl(1+\barh_D-h(E)\bigr).
\]
Adding a constant to $h$ leaves every payment unchanged. The mean
of the factor in parentheses under $p_D$ is one, so each source
still sends exactly $w(D)$. For a fixed target, expanding the definition of the row mean gives
\[
  \sum_D F_0(D,E)\barh_D
   =\sum_{E'}\left(\sum_D w(D)p_D(E)p_D(E')\right)h(E')
   =\sum_{E'}c(E,E')h(E').
\]
The term involving $h(E)$ contributes $-M(E)h(E)$. Hence the
net change at the target is
\[
 \sum_D\bigl(F_h(D,E)-F_0(D,E)\bigr)
   =\sum_{E'}c(E,E')h(E')-M(E)h(E)=-(Lh)(E)=-b(E).
\]

The new load is consequently $M(E)-b(E)=\gamma w(E)$. At this
stage we have proved both margin equations for a signed array.

\subsection{Quadratic minimization and the sign test}
Among signed arrays with the required margins and support, consider
the cost
\[
        \mathcal E(F)=\frac12\sum_{D\sim E}
                      \frac{(F(D,E)-F_0(D,E))^2}{F_0(D,E)}.
\]
Here and below a sum over $D\sim E$ counts each permitted source--target
pair once. Write any competing array as $F_h+H$. Every row sum and
every column sum of $H$ is zero. Consequently the cross term in the
expansion of the cost is
\[
 \sum_{\substack{(D,E)\in\Sset\times\Tset\\D\sim E}}
       (\barh_D-h(E))H(D,E)
 =\sum_D\barh_D\sum_E H(D,E)-\sum_E h(E)\sum_D H(D,E)=0.
\]
It follows that
\[
   \mathcal E(F_h+H)=\mathcal E(F_h)
           +\frac12\sum_{D\sim E}\frac{H(D,E)^2}{F_0(D,E)}.
\]
The last sum is strictly positive whenever $H\ne0$, proving
uniqueness of the signed minimizer.

The largest fractional decrease imposed on an individual payment is
\[
                 \Lambda=\max_{D\sim E}\bigl(h(E)-\barh_D\bigr).
\]
Since $F_0$ is positive on the support, the minimizer is nonnegative
exactly when $\Lambda\leq1$ and strictly positive there exactly when
$\Lambda<1$. If $\Lambda>1$, the signed minimizer has a negative
entry. The existence of a different array satisfying the margins
and the sign constraints remains a separate question.

\paragraph{A sufficient oscillation bound.}
Write $\mathcal C(D)=\{E:D\sim E\}$ for the children of $D$. For any
nonempty set $B$ of targets, let $\osc_B f=\max_B f-\min_B f$.
A row mean lies between the smallest and largest values in the row,
so $\Lambda\leq\max_D\osc_{\mathcal C(D)}h$.
To estimate these oscillations, put $f(E)=b(E)/M(E)$. Its stationary
mean is zero because $\sum_E b(E)=0$. Dividing the potential equation
by $M$ gives $(I-K)h=f$. Finite irreducibility and positive holding
give geometric convergence to equilibrium, and the solution of
stationary mean zero is
\[
                    h=\sum_{t\geq0} K^t f.
\]
Indeed, applying $I-K$ to the sum through time $t$ gives
$f-K^{t+1}f$, which tends to $f$. Thus
\[
 \Lambda\leq\max_D\osc_{\mathcal C(D)}h
          \leq\sum_{t\geq0}\max_D\osc_{\mathcal C(D)}(K^tf).
\]
A bound of one on the right suffices. The middle quantity can exceed
one even when the sign test succeeds. At $(n,j,k)=(19,13,6)$ the
computed enclosures are
\[
 1.068<\max_D\osc_{\mathcal C(D)}h<1.070,\qquad
 0.495<\Lambda<0.496.
\]

\subsection{Two failures of positivity}
We call the allocation obtained from the proportional reserves
\eqref{eq:reserve} by equal division within each available direction
the \emph{canonical initialization}. We first vary the initialization
on the four-label example of Section~\ref{sec:failure}. We then keep
the canonical rule and vary the rank pair.

\paragraph{Dependence on the initial array at $(4,2,2)$.}
Order the sources as $12,23,13$ and the targets as $1,2,3$ in
missing-cut notation. The supplies are $4,4,6$, and the demand at
each target is $14/3$. Consider the initial array $F_0$ on the left
and the general signed solution $F(x)$ on the right.
\[
F_0=\begin{pmatrix}2/5&18/5&0\\0&2/5&18/5\\27/5&0&3/5\end{pmatrix},
\qquad
F(x)=\begin{pmatrix}x&4-x&0\\0&x+2/3&10/3-x\\14/3-x&0&4/3+x\end{pmatrix}.
\]
Once the first entry $x$ is fixed, the remaining entries follow
successively from the row and column sums. All permitted entries
are positive for $0<x<10/3$. On the other hand, the derivative of
$\mathcal E(F(x))$ is
\[
 \frac{25}{9}\left(x-\frac25\right)
 +\frac{25}{9}\left(x+\frac23-\frac25\right)
 +\frac{50}{27}\left(x-\frac{14}{3}+\frac{27}{5}\right).
\]
Its zero is $-2/15$, outside even the closed feasible interval.
For example, $x=1$ gives a strictly positive solution. Starting
instead with the canonical equal division in Section~\ref{sec:failure}
gives $x=5/3$ after correction and $\Lambda=1/6$.

\paragraph{Failure of the canonical initialization at $(9,4,5)$.}
Here $\gamma=74/331$. Consider the edge
\[
            D=\{1,3,5,6,7\}\ \longrightarrow\ E=\{1,5,6,7\}.
\]
The runs of $D$ have lengths $1,1,3$. Deleting site three removes
one of its two singleton runs, so this edge receives half the
downward reserve of $D$. The exact calculation gives
\[
 \begin{aligned}
 F_0(D,E)&=55080/331,\\
 1.122539&<h(E)-\barh_D=\Lambda<1.122540,\\
 -20.392&<F_h(D,E)<-20.391.
 \end{aligned}
\]
Reversing the word gives the other negative edge. All remaining
entries on the permitted support are nonnegative.

There are $\binom84=70$ targets. Fixing one potential at zero leaves
a system of order $69$, solved by fraction-free elimination. The
full fractions and all $70$ potentials are recorded in
\file{records/exact9.json}. Substitution checks the signed margins,
and a separate rational residual calculation bounds the oscillation
of the potential error by less than $5\cdot10^{-31}$. A positive
integer flow for the scaled margins in Section~\ref{sec:certs}
establishes strict feasibility on the very same support.

\subsection{Certifying the potential differences}
A numerical approximation is useful if we can control the error in
each factor $1+\barh_D-h(E)$. Let $v$ be a rational approximation,
$e=h-v$, $r=b-Lv$ and $d=|\Tset|$. Let $c_*$ denote the smallest
positive off-diagonal conductance. Then $Le=r$ and $\sum_E r(E)=0$.

List the targets in nondecreasing order of $e$. For a gap $\delta$
between two consecutive values, let $B$ be the set of targets above
the cut in this list. Summing the equations over $B$ cancels all
contributions from pairs inside $B$ by symmetry, leaving
\[
  \sum_{E\in B}r(E)
   =\sum_{\substack{E\in B\\E'\notin B}}
        c(E,E')\bigl(e(E)-e(E')\bigr)\geq c_*\delta.
\]
Every difference across the cut is at least $\delta$, and connectivity
ensures that some crossing conductance is positive. The sum on the
left is at most the sum of all positive residuals, equal to
$\|r\|_1/2$. Adding the bounds on the $d-1$ consecutive gaps gives
\[
                  \osc_{\Tset}(h-v)\leq
                  \frac{(d-1)\|r\|_1}{2c_*}.
\]
This bounds the error in every pair difference. It also bounds the
error in every difference from a row mean, since a row mean is a
convex combination of sibling values.

Finally, two distinct children of a row have that row as their unique
common predecessor. Hence $c(E,E')=w(D)p_D(E)p_D(E')$ for such a
pair. The smallest positive conductance contributed by $D$ uses its
two smallest positive child probabilities, counted with multiplicity.
Taking the minimum over rows gives $c_*$. The verifier evaluates
the residual and the corrected columns using rational arithmetic.

\section{Uniform deletion and Poisson correction
	on the unrestricted refinement graph}
\label{sec:aguilera}

The correction procedure developed in
Section~\ref{sec:signed} depends on two
distinct ingredients, whose respective roles
deserve to be examined separately.

The first concerns the \emph{support of the
	transport}, namely the set of covering relations
along which mass is allowed to flow.
Throughout the preceding sections we have
restricted this support to singleton refinements.
Removing this restriction amounts to allowing
every splitting of a block into two nonempty
consecutive blocks.

The second concerns the \emph{initial allocation
	of mass} among the permitted refinements of
each source. Once the support has been specified,
we must choose, for every $D\in\Sset$,
a probability distribution $p_D$ on its
permitted children, thereby determining
the initial payments
\[
F_0(D,U)=w(D)p_D(U).
\]
Different choices of these probability
distributions generally produce different
initial target loads, different conductances
on the exchange graph and, consequently,
different solutions of the associated
Poisson equation.

Once the permitted edges have been chosen, the row law remains
free. For the correction in Section~\ref{sec:signed} we require
$p_D(U)>0$ on every permitted edge and $p_D(U)=0$ elsewhere.

For example, consider the source composition
$(4)$. Under the singleton-refinement restriction,
its permitted children are
\[
(1,3),\qquad (3,1).
\]
On the unrestricted refinement graph, the
additional child $(2,2)$ becomes available.
Even after the set of permitted children
has been fixed, the probabilities assigned
to them remain to be specified.

This distinction allows us to establish a
precise connection with the Poisson correction
developed by Aguilera~\cite[\S6.1]{aguileraC}
in his investigation of normalized matching
for finite Coxeter complexes.

For this purpose, we temporarily remove
the singleton-refinement restriction and
assign equal probability to every refinement
of each source composition. In missing-cut
notation, this amounts to deleting each of
the $k$ elements of a source set $D$ with
probability $1/k$.

To make the connection with Aguilera's more
general setting explicit, recall that the
symmetric group $\mathfrak S_n$, equipped with
the generating set of adjacent transpositions
\[
s_i=(i,i+1),
\qquad 1\leq i\leq n-1,
\]
constitutes the finite Coxeter system of
type $A_{n-1}$.

The faces of its Coxeter complex, including the empty simplex,
correspond to the nonempty faces of the permutohedron in reverse
inclusion order. Both are indexed by ordered partitions of $[n]$.
The empty simplex corresponds to the one-block partition and hence
to the whole permutohedron.
Passing to equivalence classes under relabelling
recovers precisely the compositions of $n$
used throughout the present investigation.

In particular, the $n-1$ simple generators
correspond to the $n-1$ possible cut positions
in our representation of compositions by
sets of missing cuts.

We shall show that, upon specializing
Aguilera's construction~\cite[\S6.1]{aguileraC}
to this Coxeter system, the unrestricted
uniform-deletion correction coincides with
the correction developed in
Section~\ref{sec:signed}, after accounting
for the different holding probabilities
of the two exchange chains and the opposite
sign conventions for their potentials.
Establishing this correspondence will also
allow us to identify precisely which features
of the unrestricted argument remain available
under the singleton-refinement restriction
and which require additional investigation.

Throughout this section we retain the notation
$D$ for a source configuration and use $U$
for a target configuration.
\subsection{Uniform deletion on the full graph}
Write $U+i=U\cup\{i\}$ for a vacant site $i\notin U$. In type
$A_{n-1}$, the subgroup $W_U$ generated by the adjacent transpositions
with indices in $U$ permutes the entries within each block independently.
For a word $(b_1,\ldots,b_{n-s})$ with $s=|U|$ missing cuts,
$|W_U|=\prod_{\ell=1}^{n-s} b_\ell!$. Thus Aguilera's weight
$2^s/|W_U|$ in~\cite[\S6.1]{aguileraC} equals $2^s w(U)/n!$ in
our notation. The Coxeter rank is $n-1$, so his proposal denominator
is $(n-1)-k+1=j$. The ratio of consecutive weights gives
\[
 u_i(U)=2\,\frac{w(U+i)}{w(U)},\qquad
 A(U)=\sum_{i\notin U}u_i(U),\qquad R=j.
\]
If insertion merges consecutive parts $a,b$ of the target, then
\[
                u_i(U)=\frac{2a!\,b!}{(a+b)!}
                       =\frac{2}{\binom{a+b}{a}}.
\]
Each of the $j$ insertion weights is at most one. Thus $A(U)\leq R$,
and all insertions, including mergers of two nonsingletons, have
positive weight.

Let $\bar A$ be the mean of $A$ under the prescribed target law
$w/T$. Each source $D$ occurs once for each of its $k$ possible
deletions, giving
\[
  \bar A=\frac1T\sum_Uw(U)A(U)
       =\frac2T\sum_U\sum_{i\notin U}w(U+i)
       =\frac{2kS}{T}=2k\gamma.
\]
The initial payment from $D$ to each of its children is $w(D)/k$.
Consequently the load and excess at a target have the common factor
$w(U)/(2k)$,
\[
 M(U)=\frac{w(U)}{2k}A(U),\qquad
 b(U)=\frac{w(U)}{2k}\bigl(A(U)-\bar A\bigr).
\]
These identities use global conservation. Uniform deletion need
not give the layer quotas of the canonical initialization.

\subsection{Holding probabilities and the sign of the potential}
In the chain $K$ of Section~\ref{sec:signed}, the conditional
probability of choosing the parent $U+i$ from $U$ is
\[
       \frac{w(U+i)/k}{M(U)}=\frac{u_i(U)}{A(U)}.
\]
After insertion the chain deletes a uniformly chosen site from the
parent. Deleting the newly inserted site returns to $U$.

We denote Aguilera's transition matrix $M$ by $P$, reserving $M(U)$
for the initial load. The chain $P$ assigns probability $u_i(U)/R$
to the same insertion followed by uniform deletion. The unused probability
$1-A(U)/R$ gives an additional way to stay at $U$. Thus, for any
function $f$ on targets,
\[
 (Pf)(U)=\left(1-\frac{A(U)}R\right)f(U)
                +\frac{A(U)}R(Kf)(U).
\]
The distinction between the two kinds of return accounts for the
change of normalization. In matrix form,
\[
 I-P=\operatorname{diag}(A/R)(I-K),\qquad
 L=\operatorname{diag}\bigl(wR/(2k)\bigr)(I-P).
\]
The stationary probabilities of $K$ and $P$ are respectively
$w(U)A(U)/(T\bar A)$ and $w(U)/T$. Indeed, for $U\ne V$ the
stationary mass sent from $U$ to $V$ under $P$ is $\bar A/R$ times
the corresponding mass under $K$. This also proves reversibility
of $P$.

Substituting the expression for $b$ into $Lh=b$ and cancelling
$w(U)/(2k)$ at each target gives the first equation below.
We place Aguilera's equation~\cite[\S6.1, p.~17]{aguileraC} alongside it for comparison.
\[
  R(I-P)h=A-\bar A,\qquad R(I-P)g=\bar A-A.
\]
Here $\bar A$ on each right-hand side denotes the constant function.
Since any two targets can be joined by unrestricted exchanges,
the kernel of $I-P$ consists of the constants. Hence
$g=-h+\text{constant}$, and the two correction factors agree edge by edge,
\[
 1+g(U)-\frac1k\sum_{i\in D}g(D\setminus\{i\})
                    =1+\barh_D-h(U).
\]
The identity compares the two signed corrections in the same mass
units. The bounds that guarantee nonnegativity in~\cite[\S6.1]{aguileraC}
use the unrestricted insertion rates.

\subsection{What changes under singleton refinement}
The construction in~\cite[\S2]{aguileraC} corrects the opposite
rank. The fine marginal is fixed initially and the coarse loads
require correction. A step of the coarse chain deletes a uniform
site and then resamples a parent of the remaining set according to
conditional factorial weight. In the target chain just considered,
the order of insertion and deletion is reversed.

To see the effect of restricting the support, consider the sources
\[
                 D=\{1,2,3\},\qquad D'=\{1,3,4\}.
\]
On the full graph, deleting site two from $D$ and site four from
$D'$ gives the common child $\{1,3\}$. In $D$ the site two is
interior to a run. Its deletion is forbidden by the singleton rule.
In particular, coupling the two exclusive deletions with probability
$1/k$ is no longer available for this pair.

More generally, the reciprocal-binomial formula assigns positive
weight to mergers of two nonsingletons, all of which disappear
under the restriction. A lower bound using all such covers therefore
requires a new argument. Symmetry of the conductances and cancellation
of common rates remain available. We next choose a row law that
allows the surviving common insertions to be compared by the lengths
of the runs they affect.

\section{An endpoint law and a harmonic estimate}\label{sec:harmonic}
We now prove Theorem~\ref{thm:large}. The sign test in
Section~\ref{sec:signed} reduces the problem to bounding potential
differences between children of the same source. The example in
Section~\ref{sec:aguilera} explains why comparing all pairs by the
number of sites in which they differ loses information. Two children
always differ by one exchange, but a further endpoint deletion can
shorten a long run while leaving the number of differing sites unchanged.
We shall assign a smaller cost to the resulting shorter run.

\subsection{Choosing a run and evaluating the incoming mass}
At a source $D$ choose a run of length $s$ with probability $s/k$,
then choose its left or right endpoint with equal probability.
The run lengths sum to $k$, so this is a probability law. For $s=1$
the two coin outcomes give the same deletion. Thus the probability
of deleting a specified site $x\in D$ is
\[
 p_D(D\setminus\{x\})=
 \begin{cases}
  1/k,&\text{if $x$ is a singleton run},\\
  s/(2k),&\text{if $x$ is an endpoint of a run of length $s\geq2$},\\
  0,&\text{if $x$ is interior to its run}.
 \end{cases}
\]
Use $F_0(D,U)=w(D)p_D(U)$. This array exhausts each source and is
positive on every permitted edge. Its directional totals may differ
from \eqref{eq:reserve}. Once the corrected array has both prescribed
marginals and is nonnegative, the uniqueness of the count coupling
in Theorem~\ref{thm:mainA} forces the aggregate totals automatically.

For a target $U$ and a vacant site $a$ define the insertion rate and
the sum of rates by
\[
 r_U(a)=2k\,\frac{w(U+a)}{w(U)}p_{U+a}(U),\qquad
 R_U=\sum_{a\notin U}r_U(a).
\]
The rate is the payment to $U$ from $U+a$ in units of $w(U)/(2k)$.
Inserting at an isolated site creates a run of length one and
multiplies the weight by $1/2$. Extending a run of length $s-1$
to length $s$ replaces the factorial $s!$ in the denominator by
$(s+1)!$. Inserting between two runs makes the new site interior,
so the reverse deletion has probability zero. Consequently
\[
 r_U(a)=
 \begin{cases}
   1,&\text{if the insertion is isolated},\\
   s/(s+1),&\text{if the insertion extends a run to length $s\geq2$},\\
   0,&\text{if the insertion joins two runs}.
 \end{cases}
 \qquad
 M(U)=\frac{w(U)}{2k}R_U.
\]

\paragraph{Counting the losses from the maximum rate.}
There are $j$ vacant sites. Suppose $U$ has $m$ runs and $b_1$
internal gaps consisting of a single vacancy. Each such gap accounts
for one unit of loss from the upper bound $j$. It also uses two of
the $2m$ ends of the runs. Each extension uses one remaining end
and loses $1/(s+1)\leq1/3$. An end abutting the boundary of the
word offers no extension, so counting all remaining ends gives an
upper bound. Isolated insertions incur no loss. Hence
\[
 j-R_U\leq b_1+\frac{2m-2b_1}{3}\leq m\leq k-1,
 \qquad\text{and therefore}\qquad
 j-k+1\leq R_U\leq j.
\]

\paragraph{Consequence for ordinary matching.}
The row law itself makes sense even outside the coverage region.
An isolated target then has $R_U=0$. Suppose that $3j\leq2n$,
or equivalently $j\leq2k$. Since $R_U\leq j$, we obtain
\[
       M(U)=\frac{w(U)R_U}{2k}\leq\frac{j}{2k}w(U)\leq w(U)
\]
at every target, while every source sends its full supply. Lemma~\ref{lem:rank} gives $S<T$ in this
range. Lifting the array uniformly to labelled covers gives a
fractional matching saturating the source side. Integrality of
bipartite matching gives an ordinary matching on the same permitted
support. This includes the entire region outside coverage, where
some positive target demands of normalized transport cannot be met.

\subsection{The local equation and the cost of an exchange}
Return to the coverage region. The calculation of the column
correction in Section~\ref{sec:signed} gives
\[
 (Lh)(U)=\sum_{a\notin U}F_0(U+a,U)
                    \bigl(h(U)-\barh_{U+a}\bigr).
\]
Multiply $Lh=b$ at $U$ by $2k/w(U)$ to obtain
\begin{equation}\label{held}
 \sum_{a\notin U}r_U(a)\bigl(h(U)-\barh_{U+a}\bigr)
                          = R_U-2k\gamma.
\end{equation}
When the same insertion has equal rates at two targets, its
contributions on the right cancel upon subtraction. Dividing the
two equations by $R_U$ and $R_V$ in advance could destroy this
equality of coefficients.

Set $H_0=0$ and $H_s=\sum_{a=1}^s1/a$ for $s\geq1$. For brevity
write $D-x=D\setminus\{x\}$. Adjacent targets $U=D-x$, $V=D-y$
determine their common source $D$ uniquely. Define the cost
\[
 \ell(U,V)=
 \begin{cases}
 H_{s-1},&\text{if $x,y$ are the ends of the same run of length $s$},\\
 (H_s+H_t)/2,&\text{if $x,y$ lie in different runs of lengths $s,t$}.
 \end{cases}
\]
In the first case $s\geq2$, and in the second $s,t\geq1$. Thus
$1\leq\ell(U,V)\leq H_k$. The harmonic increments are chosen because
shortening a run changes $H_s$ by $1/s$, while the probability of
selecting the run is proportional to $s$.

For the solution $h$ of \eqref{held}, put
\[
                C=\max_{U\asymp V}
                     \frac{|h(U)-h(V)|}{\ell(U,V)}.
\]
Along a specified path the absolute potential difference is at most
$C$ times the sum of the costs of its edges, by telescoping. We
assign cost zero to coincident endpoints. We shall use only direct
exchanges and paths of length two, so no triangle inequality for
$\ell$ is needed.

\subsection{Coupling the deletions after a common insertion}
For any set of missing cuts, an insertion is called legal if the
inserted site is an endpoint in the enlarged set. The affected runs
of $D$ are the one or two runs containing $x$ and $y$. We first
compare insertions far enough from these runs that their local
configuration is unchanged by either deletion.

\begin{lemma}\label{drift}
Let $U=D-x$ and $V=D-y$ be adjacent targets. Call a site $a$ safe
if it lies outside $D$, is a legal insertion in $D$, and is adjacent
to no site of either affected run. For each safe $a$,
\[
 r_U(a)=r_V(a),\qquad
 |\barh_{U+a}-\barh_{V+a}|\leq C\bigl(\ell(U,V)-1/k\bigr).
\]
The sum of the safe rates is at least $j-k-4$. The sum of all
remaining rates on each side is at most five.
\end{lemma}
\begin{proof}
\emph{The rate comparison.}
A vacancy outside $D$ touching neither affected run has the same
neighbouring runs in $D$, $U$ and $V$. If the insertion is legal
the rate formula gives equality. If it is illegal both rates vanish.
The other possibilities on the $U$ side are the site $x$ that
restores $D$ and at most four vacancies immediately outside the
affected runs. The same count holds on the $V$ side with $y$ in
place of $x$. Each rate is at most one. Subtracting five from the
lower bound $j-k+1$ proves the assertion about the safe rates.

\medskip
\noindent\emph{The two child laws.}
Fix a safe $a$ and put $B=D+a$. The two sources $U+a=B-x$ and
$V+a=B-y$ each have $k$ sites. Let $U'$ and $V'$ be children
drawn from their respective endpoint laws. For every coupling,
\[
 |\barh_{U+a}-\barh_{V+a}|
   =|\E(h(U')-h(V'))|\leq\E|h(U')-h(V')|.
\]
We construct a coupling and, for each outcome, a path joining the
two children. It suffices to bound the expected path cost by
$\ell(U,V)-1/k$.

All unaffected runs, including any run created or extended by $a$,
are identical in the two sources. Match their deletions using the
same run and the same endpoint. If this endpoint is $z$, the common
source of the children is $B-z$. The affected run or runs have their original lengths in this
common source. Thus these outcomes have cost $\ell(U,V)$.

\medskip
\noindent\emph{One affected run.}
Suppose $x$ and $y$ are opposite ends of a run of length $s$.
The two versions remaining after deletion have length $s-1$ and
are shifted by one site. With probability $(s-1)/k$ choose these
versions together and delete from the same side, left or right
with equal probability. For $s>2$ the two remaining intervals
have length $s-2$ and their union has length $s-1$. Its opposite
endpoints give the two deletions witnessing the new exchange.
The cost is $H_{s-2}$. For $s=2$ the two children coincide, in
agreement with $H_0=0$. The expected saving is therefore
\[
             \frac{s-1}{k}\bigl(H_{s-1}-H_{s-2}\bigr)=\frac1k.
\]

\medskip
\noindent\emph{Two affected runs.}
Suppose the run containing $x$ has length $s$ and that containing
$y$ has length $t$. Measure probabilities temporarily in units of
$1/k$. The numbers of units assigned by the two laws are
\[
\begin{array}{c|cc}
 &\text{run containing }x&\text{run containing }y\\ \hline
 B-x &s-1&t\\
 B-y &s&t-1
\end{array}
\]
with a zero denoting a run that has disappeared. We can match
$s-1$ units in the first column and $t-1$ units in the second.

For a matched unit in the first column choose the same left or
right orientation in both versions. If deletion is on the side
of $x$, the discrepancy moves one site inward. Otherwise it stays
at $x$. In both cases the two versions remain nested, with longer
length $s-1$, and the discrepancy is an endpoint. Their union,
together with the longer version of the other run and the common
background, witnesses an exchange of cost $(H_{s-1}+H_t)/2$.
There are no such matched units if $s=1$. The second column gives
cost $(H_s+H_{t-1})/2$ on its $t-1$ matched units.

One unit remains in each law. In $B-x$ it selects the longer
version of the run containing $y$, and in $B-y$ the longer version
of the run containing $x$. Use a fair orientation in each and
join the resulting children through the target
\[
                         Z=B\setminus\{x,y\}.
\]
On the first leg, deletion of $y$ gives $Z$ itself. Deletion of
the opposite endpoint gives a same-run exchange with $Z$ of cost
$H_{t-1}$, witnessed by $B-x$. If $t=1$, both orientations give
$Z$. The other leg has the analogous description with $x$ and $s$.
The expected cost on this unit is at most $(H_{s-1}+H_{t-1})/2$.

Each run has now been selected with its prescribed probability and
each orientation is fair. Subtracting the three costs from the
original cost $(H_s+H_t)/2$ and restoring the factor $1/k$ gives
an expected saving of at least
\[
 \frac{1}{2k}
 \left(\frac{s-1}{s}+\frac{t-1}{t}+\frac1s+\frac1t\right)
 =\frac1k.
\]
All paths used permitted endpoints, and shortening a run cannot
join it to another run. The expected path bound proves the claim.
\end{proof}

\subsection{From the local comparison to strict positivity}
\begin{proof}[Proof of Theorem~\ref{thm:large}]
The stated bound on $j$ implies coverage. If $C=0$, connectivity
makes $h$ constant, so every correction factor equals one and the
initial array already has the required margins. Otherwise choose a
maximizing exchange and order its endpoints so that
\[
                 h(U)-h(V)=C\ell(U,V)>0.
\]
Write $D=U\cup V$ and subtract \eqref{held} at $V$ from
\eqref{held} at $U$. The constant terms $2k\gamma$ cancel.
We compare the remaining terms in three groups.

\medskip
\noindent\emph{Safe insertions.}
For a safe site $a$ the common rate multiplies the difference
\[
 h(U)-h(V)-\bigl(\barh_{U+a}-\barh_{V+a}\bigr)
 \geq C\ell(U,V)-C\bigl(\ell(U,V)-1/k\bigr)=C/k
\]
by Lemma~\ref{drift}. These rates cancel on the right of the
subtracted equation. Their contribution on the left is at least
$C(j-k-4)/k$.

\medskip
\noindent\emph{Return to the common source.}
Restoring $x$ to $U$ or $y$ to $V$ gives the same source $D$.
Each restoration is legal and has rate at least $2/3$, the smallest
positive rate in the insertion formula. Extract exactly $2/3$ from
each rate. These portions cancel on the right and contribute
\[
 \frac23\bigl((h(U)-\barh_D)-(h(V)-\barh_D)\bigr)
              =\frac23C\ell(U,V)\geq\frac23C
\]
on the left. The two full rates may differ. For instance, restoring
a singleton run has rate one, while extending a run from length one
to length two has rate $2/3$. Any excess over the common portion
must be included in the remaining terms.

\medskip
\noindent\emph{Remaining rates.}
Let $a$ and $b$ now denote the sums of the remaining rates on the
$U$ and $V$ sides, respectively. Lemma~\ref{drift} bounds the
nonsafe rate on either side by five. Removing the common return
portion therefore gives
\[
                     0\leq a,b\leq 5-\frac23=\frac{13}{3}.
\]
A child and any of its siblings differ in potential by at most
$CH_k$. Averaging over the siblings gives the same bound on the
absolute difference from the row mean. Thus the remaining terms on
the left contribute at least $-(a+b)CH_k$, while the right side is
exactly $a-b$. Combining the three estimates yields
\[
          C\left(\frac{j-k-4}{k}+\frac23-(a+b)H_k\right)
                    \leq a-b\leq |a-b|.
\]

The hypothesis $j>4+k/3+(26/3)kH_k$ implies
\[
 \frac{j-k-4}{k}+\frac23-(a+b)H_k
       >H_k\left(\frac{26}{3}-a-b\right)\geq H_k|a-b|.
\]
For the last comparison use $a+b+|a-b|=2\max\{a,b\}\leq26/3$.
If $a=b$, the left side in the preceding bound on $C$ would be
positive and its right side zero. Hence $a\ne b$, and division
by $|a-b|$ gives $CH_k<1$. For every permitted edge we conclude
\[
            1+\barh_D-h(U)\geq1-CH_k>0.
\]
The corrected array has the required individual margins by
Section~\ref{sec:signed} and is strictly positive on every permitted
edge, as asserted.
\end{proof}

For each fixed $k$, the theorem leaves only finitely many values
of $j$ in the coverage region to consider. As $k$ grows, however,
the harmonic sum grows without bound, so the estimate does not
reach sequences with bounded $j/k$. The coverage boundary illustrates
the difficulty.

\paragraph{A positional bottleneck.}
At the coverage boundary $n=2j+1$ we have $k=j+1$.
Consider the target $U$ with its only singleton in the first position. Its unique predecessor is obtained by merging that
singleton with the adjacent part of size two, producing the word $(3,2,\ldots,2)$.
The reverse insertion extends a run to length two, giving $R_U=2/3$.
Conditional on selecting this predecessor, the probability of
recovering $U$ is $(2/k)(1/2)=1/k$. This is the holding probability
of the chain $K$ at this target.

With proposal denominator $j$, the probability of even attempting
this insertion is $2/(3j)$, so the holding probability is at least
$1-2/(3j)$. In the unrestricted doubled factorial rates of
Section~\ref{sec:aguilera}, each of the $k-2$ adjacent pairs of
twos contributes $2/\binom42=1/3$. The full rate sum is therefore
$2/3+(k-2)/3$. This comparison measures a local loss of neighbours
and insertion rate. It gives no global mixing-time lower bound for
the canonical chain without additional holding.

The position of a single singleton has thus determined the entire
incoming payment of one target. We next ask how these forced payments
constrain the mass available to targets with two singletons.

\section{Two target layers on the coverage boundary}\label{sec:boundary}

Set $n=2j+1$, so $k=j+1$. We return from missing cuts to words
of block sizes. The first target layer consists of words with a single
one. Its two end words each have just one predecessor. This forces
payments at the ends of a path. The next layer is the first place
where the position of a singleton interacts with the position of a
larger part. Completing these two layers together will determine the
least possible mass on either incoming edge at a corner.

\subsection{The partial transportation polytope}
Let $X_s$ and $Y_s$ be the sets of words with $s$ ones, of length
$j$ and $j+1$ respectively. In this section $X_s,Y_s$ always denote
sets. The subscript counts singletons, whereas $X,Y$ in
Theorem~\ref{thm:counts} count nonsingletons.
A permitted refinement creates one or two new singletons.
Thus all parents of $Y_1\cup Y_2$ lie in $X_0\cup X_1$, and every
child of $X_0$ lies in $Y_1\cup Y_2$.

Write $w_*=n!/(6\,2^{j-1})$. We measure mass in units of $w_*$
until we lift the allocations to labelled covers. Put
\[
 d=3\gamma,\qquad m=2\gamma,\qquad h=1-d,\qquad
 \tau=jh-d,\qquad L=[m-1/2]_+,\qquad U=\min(m,2h).
\]
Here $m$ is a demand, no longer a run count. The following table
follows by subtracting two from every nonsingleton part and distributing
the remaining excess. A type with a negative multiplicity is absent.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Layer & Parts other than twos & Number of words & Mass per word\\
\midrule
$X_0$ & $3$ & $j$ & $1$\\
$X_1$ & $1,4$ & $j(j-1)$ & $1/2$\\
$X_1$ & $1,3,3$ & $j\binom{j-1}{2}$ & $2/3$\\
$Y_1$ & $1$ & $j+1$ & $d$\\
$Y_2$ & $1,1,3$ & $(j-1)\binom{j+1}{2}$ & $m$\\
\bottomrule
\end{tabular}
\end{center}
For example, the ratio of the two source weights of types
$(1,3,3,2^{j-3})$ and $(3,2^{j-1})$ is
$6\cdot 2^2/6^2=2/3$. The sources with a four have two edges
into $Y_2$ and those with two threes have four.

Denote by $\mathcal B_j$ the nonnegative arrays on these incidences
satisfying
\begin{align}
 \sum_vF(a,v)&=1 &&(a\in X_0),\label{eq:top}\\
 \sum_vF(a,v)&\le w(a)/w_* &&(a\in X_1),\label{eq:secondary}\\
 \sum_aF(a,v)&=d &&(v\in Y_1),\label{eq:yone}\\
 \sum_aF(a,v)&=m &&(v\in Y_2).\label{eq:ytwo}
\end{align}
Call $X_0$ the top rows and $X_1$ the secondary rows. Write
$\mathcal B_j^+$ for arrays in $\mathcal B_j$ with every permitted
entry positive and every secondary inequality strict. When a top
array has been prescribed, a \emph{strict secondary completion}
requires only positive secondary entries and strict secondary slack.
The prescribed top may contain zeros.

Every full solution restricts, after rescaling, to $\mathcal B_j$.
Already at $j=3$ there is a reason for caution in the converse
direction. A permutation of $(1,3,3)$ has no two and can spend only
in $Y_2$. A full solution must exhaust it, while
\eqref{eq:secondary} allows a remainder. At $j\ge4$ every secondary
row has a two. Allocating its remainder to later columns is still a
separate problem.

\subsection{The first layer is a path}\label{sec:path}
Index a top row by the position $i$ of its three and a first-layer
column by the position of its one. Row $i$ can supply precisely
columns $i$ and $i+1$ of $Y_1$. Call its right payment $v_i$.
The column equations force the left payment to be $d-v_{i-1}$, where
\[
 v_0=0,\qquad v_j=d,\qquad 0\le v_i\le d.
\]
The row remainder for $Y_2$ is
\begin{equation}\label{eq:res}
 R_i=h+v_{i-1}-v_i\ge0,\qquad
 \sum_{i=1}^j R_i=\tau.
\end{equation}
We use $R_i$ without an argument for remainders only. Rank sizes
always have an argument, as in $R_j(n)$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.95cm,y=1cm,>=Stealth,thick,font=\small]
\foreach \i in {1,...,5}{
 \node[draw,circle,inner sep=3pt] (t\i) at (\i,0) {$\i$};
}
\foreach \i in {1,...,4}{
 \node[draw,rounded corners=2pt,inner sep=4pt] (s\i) at (\i+.5,1.35) {$\i$};
 \pgfmathtruncatemacro{\jnext}{\i+1}
 \draw[->] (s\i) -- (t\i);
 \draw[->] (s\i) -- (t\jnext);
 \draw[->,dashed] (s\i) -- ++(0,.68) node[above] {$R_{\i}$};
}
\node at (.52,1.35) {$X_0$};
\node at (.52,0) {$Y_1$};
\end{tikzpicture}
\caption{The first-layer equations at $j=4$. Each circle requires $d$.
The dashed arrows carry the remainders to the second layer.}
\end{figure}

Equivalently, if $a_i$ is the total committed by row $i$ to $Y_1$
and $A_i=\sum_{s\le i}a_s$, then $v_i=A_i-id$. Thus a prescribed
list $0\le a_i\le1$ works on the path if and only if
\[
 id\le A_i\le(i+1)d\quad(1\le i<j),\qquad A_j=(j+1)d.
\]
The split is unique. The constant choice gives $v_i=id/j$ and common
remainder $B=h-d/j$. This solves the path equations whenever $B\ge0$.
There is no reason yet to expect the remaining mass to divide equally
among the twos.

\subsection{Rank ratios and the three changes of sign}\label{sec:signs}
Three differences determine the thresholds. The first is the
corner demand less the capacity of its secondary parent.
From this difference we subtract, in turn, the corner payment
under equal division with equal first-layer commitments and an
upper bound on that payment when the commitments are free.
We determine the signs by finite rank comparisons and a uniform
estimate for the remaining indices.

\begin{lemma}[Boundary rank ratios and
	three sharp changes of sign]
	\label{lem:ratioB}
	
	At the coverage boundary $n=2j+1$, for
	every $j\geq3$, the ratio of the cardinalities
	of the two consecutive levels satisfies
	\[
	\frac{3}{14}
	<
	\gamma
	=
	\frac{R_j(2j+1)}{R_{j+1}(2j+1)}
	<
	\frac{13}{50}.
	\]
	
	Recall that
	\[
	d=3\gamma,\qquad
	m=2\gamma,\qquad
	h=1-3\gamma,
	\]
	and define
	\[
	\Delta_j^{(1)}=m-\frac12,\qquad
	\Delta_j^{(2)}=\Delta_j^{(1)}-\frac{h-d/j}{j-1},\qquad
	\Delta_j^{(3)}=\Delta_j^{(1)}-\frac{2h}{j-1}.
	\]
	
	None of these three quantities vanishes
	for any integer $j\geq3$. More precisely,
	their signs are characterized by the
	following equivalences:
	\begin{align*}
		\Delta_j^{(1)}<0 &\iff 3\leq j\leq28,
		& \Delta_j^{(1)}>0 &\iff j\geq29,\\
		\Delta_j^{(2)}<0 &\iff 3\leq j\leq52,
		& \Delta_j^{(2)}>0 &\iff j\geq53,\\
		\Delta_j^{(3)}<0 &\iff 3\leq j\leq77,
		& \Delta_j^{(3)}>0 &\iff j\geq78.
	\end{align*}
	
\end{lemma}

The proof combines exhaustive finite
verification with analytical estimates
valid for all sufficiently large values
of $j$.

For $3\leq j\leq255$, the rank ratios
and the signs of $\Delta_j^{(1)}$, $\Delta_j^{(2)}$ and $\Delta_j^{(3)}$ are
determined by exact integer comparisons
after clearing positive denominators.
The underlying rank cardinalities are
computed independently by recurrence and
by inclusion and exclusion.

For $j\geq256$, the required inequalities
follow from analytical estimates involving
two auxiliary functions. The establishment
of these estimates requires two further
finite collections of exact comparisons,
followed by analytical arguments extending
their validity to arbitrarily large arguments.

The finite verification procedures and their
respective domains are detailed in
Subsection~\ref{sec:cert-ratios}.
In particular, the identification of the
three thresholds requires no assumption
of monotonicity of the rank ratio $\gamma$
or of the quantities $\Delta_j^{(1)}$, $\Delta_j^{(2)}$ and $\Delta_j^{(3)}$.
\begin{proof}
For $2\le b\le t$, choose an ordered partition of $t$ labels into
$b$ blocks uniformly and denote its block sizes by $e_1,\ldots,e_b$.
Consider the functions
\begin{align*}
 g_b(t)&=\E\binom{e_1+e_2}{e_1}^{-1}
       =\frac{(t-b+1)R_{b-1}(t)}{(b-1)R_b(t)},\\
 f_b(t)&=\E\frac1b\sum_{i=1}^b(2^{e_i}-2)
       =\frac{R_{b+1}(t)}{R_b(t)}.
\end{align*}
Indeed, sum the first statistic over adjacent pairs. After merging,
a block of size $e$ contributes $e-1$ size splits since the binomial
multiplicity cancels. Summing over the coarser blocks gives $t-b+1$.
For the second identity count all ordered proper splits. Each finer
word of labelled blocks has $b$ inverse merges.

For $2\le s\le b$, let $M_s$ be the number of labels in the union
of the first $s$ blocks. Conditional on the union, its ordered
partition into $s$ blocks is uniform, since each such partition admits
the same number of completions. Exchangeability gives
$\E[M_s]/s=t/b$. Using $s=32$ on the
target rank and $s=64$ on the source rank gives, respectively,
\[
 \gamma=\frac{j}{j+1}\E g_{32}(M_{32})\quad(j\ge31),\qquad
 \frac1\gamma=\E f_{64}(M_{64})\quad(j\ge64).
\]
The means per block are $2-1/(j+1)$ and $2+1/j$. The factor
$j/(j+1)$ in the first identity comes from the adjacent-pair count.

For the following strict lower bounds write $u=t/b$. The last
column is the floor of $10^6$ times the smallest gap over the
indicated integer range.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Function & Lower bound & Range of $t$ & Minimum gap, scaled\\
\midrule
$g_{32}(t)$ & $101/400-(7/40)(u-2)$ & $32$--$110$ & $395$\\
$f_{64}(t)$ & $50/13+(13/2)(u-2)$ & $64$--$319$ & $8748$\\
\bottomrule
\end{tabular}
\end{center}
The exact comparisons use $R_0(0)=1$, impossible entries zero and
\[
 R_b(t)=b\bigl(R_{b-1}(t-1)+R_b(t-1)\bigr).
\]
The first line becomes negative at $t=111$. For $u\ge5$, Jensen's
inequality gives $f_{64}(t)\ge2^u-2$. At five this is $30$, above
the second line, and its derivative is at least $32\log 2>13/2$.
Thus both inequalities persist for all larger $t$.

Direct evaluation for $3\le j\le255$ gives the stated ratio bounds
and signs. For reproducibility, the entries in the last two columns
are the floors of $600\cdot10^6$ times the test at the indicated indices.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Test & Last negative & First positive & Last negative value & First positive value\\
\midrule
$\Delta_j^{(1)}$ &28&29&$-150431$&56826\\
$\Delta_j^{(2)}$ &52&53&$-39950$&72873\\
$\Delta_j^{(3)}$ &77&78&$-70264$&9080\\
\bottomrule
\end{tabular}
\end{center}
For $j\ge256$, taking expectations yields $\gamma<13/50$ and
\[
 \gamma>\frac{256}{257}\frac{101}{400}>
 \frac14+\frac{1}{4\cdot255}.
\]
In particular $\Delta_j^{(1)}>1/(2(j-1))$, whereas $h-d/j<h<1/4$ and $2h<1/2$.
This proves all three signs on the tail without assuming monotonicity.
\end{proof}

\section{Prescribed top payments and secondary completion}\label{sec:completion}
For $j\ge3$ let
\[
 x=(2,3,2^{j-2}),\qquad y=(1,1,3,2^{j-2}),\qquad z=(1,4,2^{j-2}).
\]
We call $y$ and $\rev y$ the two corners. Their top payments are
$p=F(x,y)$ and $q=F(\rev x,\rev y)$. A top array consists of the
payments on all edges out of $X_0$. Throughout this section it is
nonnegative, exhausts $X_0$ and fills $Y_1$. Put $t_v$ equal to its
payment into $v\in Y_2$ and $r_v=m-t_v$. A word of $Y_2$ receives
a top contribution only if its two ones are adjacent. In that case
their merger gives its unique top predecessor.

\begin{theorem}[Necessary and sufficient conditions
	for secondary completion.\enspace
	Proof in Sections~\ref{sec:completion}
	and~\ref{sec:grids}]
	\label{thm:fixed}
	
	Let $j\geq4$ and consider a nonnegative top
	array exhausting the supply of every source
	in $X_0$ and satisfying the demand of every
	target in $Y_1$.
	
	For each $v\in Y_2$, let $t_v$ denote the
	total payment received from sources in $X_0$
	and let
	\[
	r_v=m-t_v
	\]
	denote its residual demand.
	
	Then the following assertions hold.
	
	\begin{enumerate}
		
		\item
		The prescribed top array extends to a feasible
		allocation in $\mathcal B_j$ if and only if
		\[
		0\leq t_v\leq m
		\quad\text{for every }v\in Y_2,
		\qquad
		p,q\geq L.
		\]
		
		\item
		The prescribed top array admits a strict
		secondary completion, assigning strictly
		positive mass to every permitted edge from
		$X_1$ to $Y_2$ and leaving strictly positive
		unused supply at every source in $X_1$,
		if and only if
		\[
		r_v>0
		\quad\text{for every }v\in Y_2,
		\qquad
		r_y<\frac12,
		\qquad
		r_{\rev y}<\frac12.
		\]
		
	\end{enumerate}
\end{theorem}

The necessity of these conditions follows
directly from the prescribed target demands
and the supply capacities of the secondary
predecessors of the two corner targets.

The sufficiency argument relies on the
simultaneous upper allocation established
in Lemma~\ref{lem:upper} below. Its construction
involves the finite network certificates
described in Subsection~\ref{sec:cert-pieces}.

Once this upper allocation has been established,
an analytical rescaling of its columns yields
a feasible secondary completion for arbitrary
admissible residual demands. A further
perturbation argument establishes strict
positivity and strict slack whenever the
conditions in the second assertion hold.

In particular, the characterization applies
to arbitrary real-valued top payments,
irrespective of the integer scaling employed
in the computational certificates.

\subsection{A simultaneous upper allocation}
The key is to supply all secondary columns simultaneously at levels
which dominate their possible residual demands. This separates
the finite construction from the continuously varying top payments.

\begin{lemma}[Simultaneous upper allocation
	for secondary demands.\enspace
	Proof in Section~\ref{sec:grids}]
	\label{lem:upper}
	
	For every $j\geq4$, there exists a nonnegative
	array $G$ supported on the permitted refinement
	edges from $X_1$ to $Y_2$, respecting the
	supply capacity of every source in $X_1$
	and simultaneously realizing the column sums
	\[
	\sum_{a\in X_1}G(a,v)=U_v,
	\qquad v\in Y_2,
	\]
	where
	\[
	600U_v=
	\begin{cases}
		300 & v\in\{y,\rev y\},\\
		269 & v\notin\{y,\rev y\},\quad j=4,\\
		275 & v\notin\{y,\rev y\},\quad j=5,\\
		312 & v\notin\{y,\rev y\},\quad j\geq6.
	\end{cases}
	\]
	In particular, at each of the two corner
	targets the prescribed upper demand equals
	the entire supply capacity of its unique
	secondary predecessor, whereas at every
	other target $v\in Y_2$ one has
	\[
	U_v>m.
	\]
\end{lemma}

The proof of Lemma~\ref{lem:upper} combines
a combinatorial decomposition with the exact
verification of a finite collection of
network allocations.

For $4\leq j\leq7$, the four corresponding
secondary networks are treated individually.
For $j\geq8$, the secondary transport problem
is decomposed into triangular and rectangular
networks whose dimensions are bounded
independently of $j$.

Taking into account all admissible boundary
configurations, the decomposition requires
the verification of $96$ triangular and
$192$ rectangular networks. For each of
these $288$ networks, an explicit integer-flow
certificate establishes the existence of an
allocation satisfying all prescribed demands
and resource capacities.

The analytical argument developed in
Section~\ref{sec:grids} establishes that
these finitely many certified allocations
can be assembled consistently for every
$j\geq8$, including the contributions of
sources shared by different grids.

The construction and independent verification
of the corresponding certificates are
described in Subsection~\ref{sec:cert-pieces}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed} assuming Lemma~\ref{lem:upper}]
Necessity follows from the target demands and the sole secondary
parent of capacity $1/2$ at each corner. Every column has a secondary
parent, obtained by merging a one with an adjacent nonsingleton.
For sufficiency, the weak inequalities give $0\le r_v\le U_v$.
Pay $G(a,v)r_v/U_v$ on each secondary edge. This meets the residual
demands and only reduces row loads.

For strict completion, necessity follows from positivity at every
column and slack at the two secondary corner parents.
Conversely assume $0<r_v<U_v$. Let $k_v$ count secondary incidences
at $v$ and put
\[
 \eta=\min_v(1-r_v/U_v),\qquad
 \epsilon=\tfrac18\min\{\min_v r_v,\eta/2\}.
\]
Replace the preceding payment by
\[
 \epsilon+G(a,v)\frac{r_v-k_v\epsilon}{U_v}.
\]
Both the secondary row degree and $k_v$ are at most four. The
multiplier is positive and at most $1-\eta$. Thus a row of capacity
$c\ge1/2$ spends at most $(1-\eta)c+4\epsilon<c$.
The new column sum is $r_v$, as required.
\end{proof}

\subsection{Which first-layer commitments extend?}
The previous theorem fixes every top entry. In applications one may
know only how much each top row has committed to the first layer.
There is an exact test in the same units.

\begin{corollary}[Freedom of first-layer budgets]\label{cor:free}
Let $j\ge4$ and fix a feasible first-layer path with remainders
$R_i$ as in \eqref{eq:res}. It extends to $\mathcal B_j$ precisely when
\[
                 R_2\ge L,\qquad R_{j-1}\ge L.
\]
If every first-layer incidence is positive, it extends to
$\mathcal B_j^+$ precisely when every $R_i>0$ and
$R_2,R_{j-1}>L$.
\end{corollary}
\begin{proof}
Rows $2$ and $j-1$ contain the prescribed corner edges, one apiece.
Each row has $j-1$ downward children. Their total demand exceeds one
since $(j-1)m>1$, by Lemma~\ref{lem:ratioB}. Each such child has a
unique top parent. Thus the rows can choose their individual top
payments independently. In an ordinary row divide the remainder equally.
In a corner row of remainder $R$, choose a corner payment in
\[
 [L,m]\cap[R-(j-2)m,R].
\]
The interval is nonempty exactly when $R\ge L$, since $R\le1$.
Divide the balance equally among the other $j-2$ children.
Theorem~\ref{thm:fixed} gives the extension. Under the strict
hypotheses both intervals may be taken open, by $L<m$,
$R>L$ and $R<(j-1)m$. Conversely every positive row spends
positive mass on each downward edge. Strict slack at the secondary
corner parent forces the top corner payment to exceed $m-1/2$.
This proves both tests.
\end{proof}

For example, the sufficient requirement that every row retain more
than $85/600$ of its supply for $j\ge8$ can be reduced to the two
special inequalities above and positivity elsewhere. In fact
$L<12/600$ by Lemma~\ref{lem:ratioB}. The distinction becomes important
when some first-layer payments nearly exhaust their rows.

\section{A finite grid construction for all sizes}\label{sec:grids}
We prove Lemma~\ref{lem:upper}. In this section only, multiply all
payments by $600$. Then the two secondary capacities are $300$ and
$400$. The upper demands are integers. The computation can be made
with a network having a source arc for each resource, an arc from
that resource to each target it can serve, and a sink arc of the
specified demand for each target. Internal arcs have capacity at
least the corresponding resource budget.

\subsection{The four smallest networks}
For $4\le j\le7$ build the entire secondary graph by merging adjacent
parts in $Y_2$ whenever exactly one of the parts is a one. Identify
identical parent words before allocating any capacity. The following
table gives the exact maximum flows. Each equals the sum of the upper
demands, so the four arrays exist.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$j$ & Rows & Columns & Incidences & Flow & $600m$\\
\midrule
4&24&30&72&8132&$88800/331$\\
5&50&60&160&16550&$4486000/16317$\\
6&90&105&300&32736&$349200/1249$\\
7&147&168&504&52392&$4763885/16832$\\
\bottomrule
\end{tabular}
\end{center}
In particular the ordinary upper demand at five exceeds the actual
demand by just $1175/16317$ in these units. For $j\ge8$ we use
$600m<312$ from Lemma~\ref{lem:ratioB}.

\subsection{The two gaps and the shared sources}
Deleting the two ones of $v\in Y_2$ leaves a word of length $j-1$
with a three at position $r$ and twos elsewhere. Call $r$ the mark.
Number the gaps $0,\ldots,j-1$, where gap $a$ follows $a$ letters.
The two ones occupy an unordered pair of gaps with repetition.
For example $(1,2,3,1,2)$ has mark $2$ and gaps $0,2$.
The targets of a fixed mark are the vertices $(a,b)$ with
$0\le a\le b\le j-1$. The diagonal consists of the words having a
top parent.

A resource in this grid is specified by a fixed gap $a$ and moving
link $i$ joining gaps $i-1,i$. Its source word has a one at $a$
and the skeleton letter $i$ increased by one. Its two possible
targets have gap multisets
\[
                    \{a,i-1\},\qquad\{a,i\}.
\]
If $i=r$, its four supplies $300$ and the resource occurs just once.
Otherwise it has two threes. The same source appears in grid $i$
with moving link $r$ and the same fixed gap $a$. The two occurrences
must share $400$. These are all the identifications, since removing
the unique one recovers its gap and the two positions of the threes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=.75cm,font=\scriptsize]
\foreach \a in {0,...,4}{
 \foreach \b in {\a,...,4}{
  \ifnum\a<\b \draw[gray!65] (\a,\b)--(\a+1,\b);\fi
  \ifnum\b<4 \draw[gray!65] (\a,\b)--(\a,\b+1);\fi
 }}
\draw[line width=1.7pt,teal!85!black] (1,2)--(1,3);
\foreach \a in {0,...,4}{
 \foreach \b in {\a,...,4}{
 \fill (\a,\b) circle(1.7pt);
 \node[above right,inner sep=2pt] at (\a,\b) {$(\a,\b)$};
 }}
\node[align=left,anchor=west,font=\small] at (5,2)
 {Fixed gap $a=1$\\Moving link $i=3$\\Targets $(1,2),(1,3)$};
\end{tikzpicture}
\caption{The gap grid for five gaps. An edge represents the two possible
uses of one resource. When the mark differs from the moving link, a second
grid contains the other use of the same source budget.}
\end{figure}

For $i\ne r$, measure from the physical end nearest the fixed gap.
On the right reflect the full triple
$(a,i,r)\mapsto(j-1-a,j-i,j-r)$. Ties are ordinary. Use the
following split, reading the middle column for moving link $1$ and
the last column for the other moving link in the indicated pair.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Condition & Link $1$ & Exchanged occurrence\\
\midrule
$a=0$, one index is $1$ &320&80\\
$a=1$, $\{i,r\}=\{1,2\}$ &156&244\\
$a=1$, $\{i,r\}=\{1,t\}$, $t\ge3$ &216&184\\
All other pairs &200&200\\
\bottomrule
\end{tabular}
\end{center}
Every pair sums to $400$. The adjustment at gap one is consequential.
For example at $j=8$ the three vertices $(0,0),(0,1),(1,1)$ together
need $924$ at mark $1$ and $936$ at mark $3$. Retaining the extreme
gap rule but dividing equally at gap one gives only $880$ and $920$
respectively. The displayed split gives the required totals exactly.

\subsection{Separating triangles and rectangles}
Partition the $j$ gaps consecutively into intervals of eight, appending
any remainder to the last. Their lengths lie in $[8,15]$. A pair in
one interval belongs to its triangle. A pair in two different intervals
belongs to the rectangle formed by those intervals.

At a cut $c\mid c+1$ use the crossing link $c+1$ twice, once with
fixed gap $c$ and once with fixed gap $c+1$. Send $200$ from each
of these resources to its own diagonal vertex and zero to the mixed
vertex. Both fixed gaps are at least seven steps from either physical
end. The resources therefore have budgets $200$ or $300$. No such
link is internal to a piece. Distinct cuts use distinct moving links.
All other crossing resources may be left unused. An artificial end
of a triangle now needs only $112$ on its end diagonal.

\paragraph{Triangles.}
Each side has one of four states. Write $A$ for artificial, $P$ for
physical without a mark at either of the first two links, and $1,2$
for physical with the mark at that link counted from the end. At most
one side can carry a numerical state. This gives $4^2-2^2=12$ ordered
pairs per length. A physical end diagonal needs $300$ in state $1$
and $312$ otherwise. Every remaining vertex needs $312$.

For an internal resource use the split table at physical ends with
their indicated mark. At an artificial end no physical exception can
occur there. A link known to be marked has capacity $300$.
When the exact mark is unrecorded, a nonexceptional link can safely
be assigned $200$ in place of a possible $300$. At a physical end
with state $P$ and moving link one, the fixed gaps zero and one still
give $320$ and $216$ respectively. This is because the mark has
distance at least three. Padding an artificial side by eight gaps
places every omitted physical exception outside the triangle. Thus
these rules are lower bounds for every compatible larger host.

\paragraph{Rectangles.}
Let the two intervals have lengths $s,t$ in left-to-right order.
A fixed coordinate is in the interval opposite the moving link.
The only possible reduction below $200$ is caused by a physical
first-link mark at the outer left or outer right. With a left mark,
links moving the left coordinate have budget $300$ for its first
link and $200$ otherwise. Links moving the right coordinate have
budget $80,184,200$ according as the fixed left coordinate has
local index $0,1,$ or at least $2$. Reflect these rules for a right
mark. In the neutral case every budget is at least $200$, attained
simultaneously by placing the mark at an intervening cut in a
two-interval host. A closer inspection of the split table explains
why the entry $156$ cannot arise here. Its moving link and the other
marked link must both lie beside the same physical end as the fixed
gap. The moving coordinate of a rectangle lies in the other interval.
Every rectangle vertex needs $312$.

\subsection{Finite verification and assembly}
For each piece list its vertices in lexicographic order, adding a
resource between each pair that differs by one in a single coordinate.
The fixed coordinate is the unchanged gap and the moving link is the
larger value of the changed coordinate in its gap numbering.
Solve the integer network described at the start of the section.
The following finite test suffices.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Piece & Sizes & States per size & Successful tests\\
\midrule
Triangle & $8$ & $12$ & $96$\\
Rectangle & $8^2$ & $3$ & $192$\\
\bottomrule
\end{tabular}
\end{center}
Across the $288$ networks the certificates give two nonnegative
integer payments for each of $58\,464$ resources. Verification sums
the two payments against the resource capacity and the incident
payments against each vertex demand. Every check holds.

Each vertex belongs to exactly one piece. Each internal resource
occurrence appears in only one network, and the crossing credits were
charged separately. The two occurrences of any shared source have
already been assigned compatible budgets. Restoring the credits
therefore gives the simultaneous column sums of Lemma~\ref{lem:upper}
for arbitrary $j\ge8$. Together with the four full secondary networks,
this proves the lemma and hence Theorem~\ref{thm:fixed}. The finite
verification concerns bounded pieces. The extension to arbitrarily
many gaps follows from the assembly just proved.

\section{The joint corner projection}\label{sec:polygon}
We return to units in which a top word supplies one. Write
$\pi(F)=(p,q)$ for the corner payments.
Our goal is to prove both equalities
\begin{equation}\label{eq:poly}
 \pi(\mathcal B_j)=\mathcal P_j
 =\{(p,q)\in[L,U]^2:p+q\le\tau\},
 \qquad \pi(\mathcal B_j^+)=\operatorname{int}\mathcal P_j
 \quad(j\ge3).
\end{equation}
The interior is taken in the ordinary plane. The proof first treats
the closed polygon. One strictly feasible point will then suffice
for the entire interior.

\subsection{The inequalities}
The secondary parent of each corner supplies at most $1/2$, forcing
$p,q\ge L$. Neither payment exceeds $m$. The endpoint rows of the
path force $v_1\le h$ and $v_{j-1}\ge d-h$. Hence
\[
 R_2=h+v_1-v_2\le 2h,\qquad
 R_{j-1}=h+v_{j-2}-v_{j-1}\le 2h .
\]
These rows supply the two corner payments. They may coincide, but
the payments are distinct and their sum cannot exceed the total
remainder $\tau$. Thus every point satisfies the claimed inequalities.
This argument gives necessary bounds on any full transport as well.

\subsection{Constructing both coordinates for \texorpdfstring{$j\ge4$}{j >= 4}}
For $4\le j\le7$, direct rank evaluation gives
\[
 0<h<d,\qquad 2h<(j-2)m,\qquad \tau>m.
\]
For $j\ge8$ these follow from Lemma~\ref{lem:ratioB}.
Fix $(p,q)\in\mathcal P_j$. Put
\begin{align*}
 v_1&=h,\qquad v_{j-1}=d-h,\qquad
 b=[d-2h+q]_+,\\
 v_i&=[b-(j-2-i)h]_+\qquad(2\le i\le j-2)
\end{align*}
with $v_0=0$ and $v_j=d$. Since $q\le2h$, one has $b\le d$.
The two outer remainders vanish. On the right
$R_{j-1}=2h-d+b\ge q$. On the left
\[
 v_2=[d-(j-2)h+q]_+\le 2h-p
\]
by $p\le2h$ and $p+q\le jh-d$. Thus $R_2\ge p$. At four the
two tests both concern the single intermediate value $v_2=b$.
For $3\le i\le j-2$ the formula for $v_i$ gives
$0\le v_i-v_{i-1}\le h$, so $0\le R_i\le h$.
In the two corner rows $R_2,R_{j-1}\le2h$, as above.

Pay $p,q$ at the corners. Divide the balance of each of these two rows
among its remaining $j-2$ twos and the other rows' remainders among
all their $j-1$ twos. Each payment outside the corners is at most
$2h/(j-2)<m$. A target has at most one top parent. Theorem~\ref{thm:fixed}
now completes the array.

At four and five, $L=0$ and $U=m<\tau<2U$. At six and seven,
$\tau>2U$ by direct evaluation. For $j\ge8$ the ratio bound gives
$(j-4)h>d$, so $\tau>4h\ge2U$. This establishes the transition
from a truncated square to the entire square.

\paragraph{A vertex at four.}
The case $(n,j,k)=(9,4,5)$ also appeared in the sign test.
Here $\gamma=74/331$. Multiply all payments by $331$. The coordinate
square is $[0,148]^2$ and the sum bound is $214$. At the vertex
$(148,66)$ the path construction gives the following allocation.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Row & Left & Right & Remainder & Left corner & Right corner\\
\midrule
1 &222&109&0&0&0\\
2 &113&70&148&148&0\\
3 &152&113&66&0&66\\
4 &109&222&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
Each first-layer column receives $222$. The left corner needs
no secondary payment, the right corner needs $82$, and every other
second-layer column needs $148$. Theorem~\ref{thm:fixed} supplies all
these residual demands at once. The top entries here illustrate a
boundary point of the projection. The full positive transport at
these parameters is a separate certificate.

\subsection{The exceptional triangle at three}\label{sec:three}
Here $\gamma=43/200$, so
\[
 (d,m,h,\tau)=(387,258,213,252)/600.
\]
The two payments both leave $(2,3,2)$. In particular the actual
coordinate maximum is $252/600$, below $U=258/600$.

Let $p,q\ge0$, $p+q\le\tau$. Set
$c=(\tau-p-q)/2$, $v_1=h-c$, $v_2=d-h+c$. The remainders
are $c,p+q,c$ and the path entries lie in $[0,d]$. The middle
row has exactly the two indicated children. Give them $p,q$ and
divide each outer remainder equally.

\begin{lemma}[Strict secondary completion for $j=3$]
	\label{lem:residual}
	At the coverage boundary $n=2j+1$, with $j=3$,
	every nonnegative top array satisfying
	\eqref{eq:top} and \eqref{eq:yone} admits
	a strictly positive secondary completion
	meeting every residual demand in $Y_2$
	and leaving strictly positive unused supply
	at every source in $X_1$.
\end{lemma}

The proof reduces the existence of a strict
secondary completion for arbitrary admissible
top payments to the verification of six
explicitly specified finite network
feasibility problems, corresponding to the
vertices of a simplex.

For each of these six configurations, an
explicit integer-flow certificate establishes
strict positivity of the secondary payments
and strict slack in every secondary source
capacity. The extension to the entire simplex
then follows by convexity.

The corresponding certificates and an
alternative exhaustive verification of the
weighted Hall inequalities are described
in Subsection~\ref{sec:cert-pieces}.

\begin{proof}
Fix a top array as in the statement. Its payments to the six columns
with adjacent ones form a vector $t\ge0$ of sum $\tau$ by \eqref{eq:res}.
The other six columns have no top payment. Since $\tau<m$, every
residual demand is positive. For each of the six vectors
$\tau e_i$ an exact secondary network with these residual demands
admits positive payments and slack in all nine rows. To verify this
in integer units, reserve one unit on each secondary edge and one
unused unit in every row. Reduce the demands and capacities accordingly
and test for a saturating integral flow. All six tests succeed.
The vectors need not themselves come from legal top arrays.
Only the residual column totals enter this network.
Mix the six secondary arrays with weights $t_i/\tau$. The column
payments are $m-t_v$ and strictness survives.

There is also a check by target cuts. For $s=1,\ldots,12$, minimize
the total secondary capacity of the neighbours of $s$ columns minus
$258s$, in integer units. The $4095$ nonempty subsets give the minima
\[
 42,\ 84,\ 226,\ 268,\ 310,\ 252,\ 294,\ 336,\ 78,\ 120,\ 162,\ -96 .
\]
Only the last is negative. The top contributes exactly $252$ to the
full set and nonnegative amounts elsewhere. All residual cut slacks
are therefore positive, permitting a small positive reserve on each
incidence and at each row.
\end{proof}
This proves the closed projection also at three.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \offset/\lab in {0/{$j=3$},4.75/{$j=4,5$},9.5/{$j\ge6$}}{
 \begin{scope}[shift={(\offset,0)}]
 \draw[->] (-.15,0)--(3.1,0) node[right] {$p$};
 \draw[->] (0,-.15)--(0,3.05) node[above] {$q$};
 \draw[densely dashed,gray] (0,0) rectangle (2.65,2.65);
 \node at (1.325,-.48) {\lab};
 \end{scope}}
\begin{scope}[draw=teal!80!black,fill=teal!12,thick]
 \filldraw (0,0)--(2.5884,0)--(0,2.5884)--cycle;
 \filldraw (4.75,0)--(7.4,0)--(7.4,1.1818)--(5.9318,2.65)--(4.75,2.65)--cycle;
 \draw[densely dashed] (7.4,2.4167)--(7.1667,2.65);
 \filldraw (9.5,0) rectangle (12.15,2.65);
\end{scope}
\end{tikzpicture}
\caption{The attainable pairs in coordinates translated by $(L,L)$ and
scaled by $U-L$. Each frame is the coordinate square. In the middle
panel the solid cut is for four and the dashed cut for five.
Strict feasibility removes the boundary of each shaded region.}
\end{figure}

\subsection{Strict positivity and the interior}\label{sec:interior}
First construct one member of $\mathcal B_j^+$. At $j=3$ take the
constant path with equal division, giving $42/600$ on each of its
six downward edges. Lemma~\ref{lem:residual} supplies the secondary rows.
For $j\ge4$, use $v_i=id/j$. By Lemma~\ref{lem:ratioB}, every row
has the same remainder $B$ and
\[
 B=h-d/j>\frac{132-468/4}{600}=\frac{15}{600},
 \qquad L<\frac{12}{600}.
\]
Thus $B>L$ and Corollary~\ref{cor:free} gives a strictly positive
extension. For instance, pay $14/600$ at each corner and divide
each row's balance equally among its remaining twos.
All these payments lie in $(0,m)$ since $B<h<m$.

Every member of $\mathcal B_j^+$ has $p,q>L$ by secondary slack
and top positivity. The secondary payments give $p,q<m$.
Positive downward payments outside each corner force $p,q<2h$
and $p+q<\tau$. These are all the strict inequalities in
\eqref{eq:poly}. Conversely take the image $u_0$ of the strictly
feasible array just constructed. For another interior point $u$,
extend the ray from $u_0$ through $u$ until it meets the boundary at
$u_1$. The closed result supplies a lift of $u_1$. Mixing the lifts
in the proportions expressing $u$ as a convex combination of $u_0,u_1$
retains a positive share of the strictly feasible array. All entries
are positive and every secondary row retains slack. This proves the
second equality in \eqref{eq:poly}.

\begin{proof}[Proof of Theorem~\ref{thm:layers}]
The preceding construction covers $j\ge3$. At one the only source
$(3)$ pays $1/2$ to each of $(1,2),(2,1)$. At two,
$\gamma=1/5$. Each top row pays $3/5$ to its end column and $3/10$
to the middle first-layer column. Its remaining $1/10$ goes to its
unique downward child. Each secondary row pays $3/10$ to the child
with adjacent ones and $1/5$ to $(1,3,1)$. Each second-layer demand
is $2/5$, as required.
\end{proof}

\begin{corollary}[Strict weighted Hall inequalities]
For $j\ge4$, every nonempty $C\subseteq Y_1\cup Y_2$ satisfies
\[
                 \gamma\sum_{v\in C}w(v)<\sum_{a\in\Pred C}w(a).
\]
\end{corollary}
\begin{proof}
Use a strictly feasible allocation. A family meeting $Y_2$ has a
secondary predecessor retaining unused supply. If the family lies
entirely in $Y_1$, every predecessor pays positive mass to a child
in $Y_2$. In either case some neighbouring supply is unused by $C$.
\end{proof}

\subsection{Two minima at one corner}
For $j\ge4$ every value of $p\in[L,U]$ is feasible at $q=L$.
Consequently
\[
 \min F(x,y)=L,\qquad
 \min F(z,y)=m-U=[m-2h]_+=4[m-1/2]_+=4L.
\]
The identity uses $2h=2-3m$. Lemma~\ref{lem:ratioB} gives $L>0$
exactly from $j=29$. This completes Theorem~\ref{thm:corner}.
The two numbers are separate minima. The first is attained at
$p=L$ and the second at $p=U$. They cannot occur together at the same
corner. In a particular array the split is always $(p,m-p)$.
At three the respective minima are $0$ and $6/600=1/100$.
Under strict positivity and slack, all these minima become unattained
infima by \eqref{eq:poly}.

For example, at $j=29$ the mandatory top contribution is small.
In the integer scaling $600L$ lies between $0.056826$ and $0.056827$.
Exact comparisons distinguish this positive value from zero. The
secondary minimum is four times as large, even though its derivation
uses the path and the top minimum comes from a single column.

\section{Two sharp thresholds for equal division}\label{sec:division}
Equal division is an attractive way to dispense with the individual
downward choices. The two thresholds below depend on when this
rule is imposed. Throughout, the \emph{entire} remainder $R_i$ is
divided equally among all $j-1$ twos of row $i$. No advance payment
is made at either corner.

\begin{theorem}[Sharp thresholds for equal division]
	\label{thm:equal}
	
	For every $j\geq3$, the following statements
	hold for the two-layer transport problem
	at the coverage boundary $n=2j+1$.
	
	\begin{enumerate}
		
		\item
		Suppose that every source in $X_0$ commits
		the same total mass to the first target
		layer $Y_1$ and divides its remaining supply
		equally among its $j-1$ children in $Y_2$.
		
		A strictly feasible completion exists for
		$3\leq j\leq52$, whereas no nonnegative
		completion exists for $j\geq53$.
		
		\item
		Suppose that the amounts committed by the
		sources in $X_0$ to the first target layer
		$Y_1$ are allowed to vary, subject to the
		prescribed first-layer demands, while each
		source divides its remaining supply equally
		among its $j-1$ children in $Y_2$.
		
		A strictly feasible completion exists for
		$3\leq j\leq77$, whereas no nonnegative
		completion exists for $j\geq78$.
		
		Moreover, for $j\geq78$, imposing equal
		division on the second source row alone
		already precludes the existence of a
		nonnegative completion. The reflected
		assertion holds for source row $j-1$.
		
	\end{enumerate}
\end{theorem}

The two thresholds arise from different
restrictions on the mass available at the
corner targets. Their determination reduces
to the study of the signs of the quantities
$\Delta_j^{(2)}$ and $\Delta_j^{(3)}$ introduced in
Lemma~\ref{lem:ratioB}.

The exact changes of sign are established
through the finite rank comparisons described
in Subsection~\ref{sec:cert-ratios}, together
with the analytical estimates extending
these comparisons to all remaining values
of $j$.

The existence assertions additionally rely
on the completion criterion of
Theorem~\ref{thm:fixed} and its underlying
finite network certificates, described in
Subsection~\ref{sec:cert-pieces}.
The exceptional case $j=3$ is treated
separately in Subsection~\ref{sec:three}.

\begin{proof}
Equal first-layer commitments give $v_i=id/j$. Each row has
remainder $B=h-d/j$ and pays $C=B/(j-1)$ to each downward child.
For $j=3$ we use the construction in Section~\ref{sec:three}.
For $j\ge4$ we have $0<B<h<m$, so the strict completion
criterion of Theorem~\ref{thm:fixed} reduces to $C>\Delta_j^{(1)}=m-1/2$.
For $j\ge53$ one has $C<\Delta_j^{(1)}$, so even the weak corner bound fails.
These are exactly the two signs of $\Delta_j^{(2)}=\Delta_j^{(1)}-C$ in Lemma~\ref{lem:ratioB}.

With free commitments, $R_2\le2h$ still holds. Thus row $2$ can
pay at most $P=2h/(j-1)$ at the left corner if it divides equally.
For $j\ge78$, $P<\Delta_j^{(1)}$ by the sign of $\Delta_j^{(3)}$, proving impossibility.

It remains to construct examples for $53\le j\le77$. Start with
\[
 v_0=0,\quad v_1=h,\quad
 v_i=\frac{(i-2)d}{j-4}\quad(2\le i\le j-2),\quad
 v_{j-1}=d-h,\quad v_j=d.
\]
The outer remainders vanish, the next pair equal $2h$ and the
intervening remainders equal $h-d/(j-4)>0$. Every downward payment
after equal division is below $m$. In this range $C<\Delta_j^{(1)}<P$.
Mix the constant path into the displayed path with weight
\[
                  \theta=\frac{P-\Delta_j^{(1)}}{2(P-C)}.
\]
All path entries on actual incidences become positive and all
remainders are positive. Equal division is linear and is preserved.
The new corner payments are $(P+\Delta_j^{(1)})/2>\Delta_j^{(1)}$, so strict secondary
completion follows from Theorem~\ref{thm:fixed}.
\end{proof}

The obstructions apply to a full solution satisfying the same rules,
since it restricts to the partial problem. The positive constructions
make no assertion about the later target layers.

\section{From essential classes to individual labelled covers}\label{sec:tournaments}
The two minima in Theorem~\ref{thm:corner} concern sums
over classes of labelled covers. We now show that each member of
either class can be omitted. This uses the freedom to redistribute
mass inside one group of labelled blocks while keeping the total
at every labelled endpoint unchanged.

\begin{theorem}[Complementary local supports]\label{thm:label}
For $j\ge4$ there is a two-layer allocation with $p=q=\gamma$.
For either corner, after fixing its ordered tail of $j-2$ labelled
pairs, exactly twenty of the forty incoming labelled covers in that
group suffice. There are two such choices with disjoint supports.
The choices can be made independently across tails and at both ends.
\end{theorem}
\begin{proof}
The point $p=q=m/2$ belongs to the polygon. Indeed $L<m/2<U$
by Lemma~\ref{lem:ratioB}, and $m<\tau$ by the small checks and
the uniform bound in Section~\ref{sec:polygon}. At three the last
inequality fails.

Lift any realizing array uniformly as in Section~\ref{sec:essential}.
For a composition edge $a\to v$ with $N_{av}$ covers this gives each
cover $w_*F(a,v)/N_{av}$ in units of one per labelled source.
Each corner target has exactly one merge of each type, and
$w(y)=2w_*$. Each incoming cover therefore carries $\gamma/2$.

Fix the ordered trailing pairs. Of the five remaining labels choose
distinct $A,B$ in order. The target starts with
$\{A\}\mid\{B\}$, followed by the complementary triple.
Its first parent is indexed by the unordered pair $\{A,B\}$,
and its second by $A$. There are ten pair parents with two covers
each and five first-label parents with four covers each.

Orient the complete graph on the five labels so that every vertex
has outdegree two. For instance, identify them cyclically with
$\mathbb Z/5\mathbb Z$ and direct an edge from $a$ to $a+1,a+2$.
For the target $(A,B)$ pay the whole demand $\gamma$ from its
pair parent if $A\to B$ and from its first-label parent otherwise.
Each pair parent pays once and each first-label parent pays twice.
The following local totals are unchanged.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Endpoint & Number & Uniform lift & Oriented lift\\
\midrule
Pair parent &10& $2(\gamma/2)$ & $\gamma$\\
First-label parent &5& $4(\gamma/2)$ & $2\gamma$\\
Target &20& $2(\gamma/2)$ & $\gamma$\\
\bottomrule
\end{tabular}
\end{center}
Every affected parent determines its own tail. At opposite ends
the top parents have threes in distinct positions $2$ and $j-1$.
The four-parents have singletons at opposite ends. The targets
themselves have different compositions. Thus the local modifications
are independent. Reversing all arrows uses exactly the complementary
covers. Since every target has positive demand, twenty is the minimum
for this group.
\end{proof}

\begin{corollary}
For every $j\ge29$ both incoming composition classes at a corner
are essential in the two-layer problem, but each individual labelled
cover in either class has essential mass zero.
\end{corollary}
The count of twenty is local. The proof does not minimize the
support of the whole allocation. The possibility of choosing
complementary local supports is exactly what is lost upon averaging
over relabellings.

\section{Exact certificates and the role of computation}
\label{sec:certs}

Consider the conclusion of Section~\ref{sec:tournaments}. At $j=29$
every feasible two-layer allocation must use both classes of covers
entering the corner $y$, yet any one labelled cover can be omitted.
Which calculations would a reader need to check in order to establish
this assertion?

The two parts of the assertion call for different arguments.
To force both classes we need to know that the demand at $y$ has
crossed a particular threshold. This amounts to a comparison of two
integers, the sizes of the adjacent ranks. To omit a given labelled
cover we need an allocation whose mass we can redistribute.
The existence of that allocation depends on the secondary networks
of Sections~\ref{sec:completion} and~\ref{sec:grids}. Once it is
available, a single regular tournament and its reversal suffice
for the redistribution.

This example explains why we specify the role of each calculation.
An array of payments that a reader can check against the prescribed
margins is a \emph{certificate} of feasibility for that instance.
When an argument reduces every possible size to a finite list of
networks, certificates for the whole list become part of the proof
for all sizes. A calculation at selected sizes can also test a
construction whose validity has already been proved.

We begin with the full transport problem, which remains open in
general. We then return to the two-layer problem and identify the
finite calculations on which Theorems~\ref{thm:layers}
and~\ref{thm:corner} depend. The proofs of stochastic interlacing
and aggregate transport in Theorem~\ref{thm:counts} and of strict
transport in the range of Theorem~\ref{thm:large} are analytical.

\begin{center}
	\begin{tabular}{@{}lll@{}}
		\toprule
		Assertion & Evidence or proof required & Details\\
		\midrule
		Strict transport at a specified rank pair & Positive integer payments
		& \S\ref{sec:cert-flow}\\
		Sign of a corrected payment & Exact solution or rational enclosure
		& \S\ref{sec:cert-sign}\\
		Boundary ratios and changes of sign & Integer comparisons and tail estimates
		& \S\ref{sec:cert-ratios}\\
		Secondary completion for all sizes & Finite allocations and assembly
		& \S\ref{sec:cert-pieces}\\
		Checks on the constructions & Tests on words and labelled covers
		& \S\ref{sec:cert-controls}\\
		\bottomrule
	\end{tabular}
\end{center}

\subsection{Strict transport between two entire ranks}
\label{sec:cert-flow}

Theorem~\ref{thm:counts} supplies the correct total mass to each
layer of targets. Two targets in the same layer may nevertheless
receive different amounts from those prescribed for them.
Conjecture~\ref{conj:transport} asks for a positive payment on every
permitted edge that also meets \emph{each individual demand}.
For a fixed pair of ranks, how can we verify such a claim?

Recall the units of \eqref{eq:margins}. A source $D$ supplies
$w(D)$ and a target $E$ requires $(S/T)w(E)$, where $S$ and $T$
are the sizes of the source and target ranks. The only denominator
in these prescriptions comes from $S/T$. Put $g=\gcd(S,T)$ and
multiply both margins by $T/g$. We can now look for an array of
integers $A(D,E)\ge1$ on the permitted singleton refinements with
\[
\sum_{\substack{E\in\Tset\\D\sim E}} A(D,E)=\frac{T}{g}w(D),\qquad
\sum_{\substack{D\in\Sset\\D\sim E}} A(D,E)=\frac{S}{g}w(E).
\]
Its total is $ST/g$. Thus $F=(g/T)A$ satisfies \eqref{eq:margins},
and dividing $A$ by its total gives the required joint probability
distribution.

For example, at $(n,j,k)=(4,2,2)$ we have $S=14$, $T=36$ and $g=2$.
In missing-cut notation the rows are $12,23,13$ and the columns
are $1,2,3$, in the order used in Section~\ref{sec:failure}.
Multiplication by $18$ turns the corrected array of
Section~\ref{sec:failure} into
\[
\begin{pmatrix}
	30&42&0\\
	0&42&30\\
	54&0&54
\end{pmatrix}.
\]
The row sums are $72,72,108$, and each column sums to $84$.
For instance, the middle target receives $42+42=84$.
The three zeros in the matrix correspond to forbidden edges.

\paragraph{How positivity is recorded.}
To impose strict positivity, the search first puts one unit on each
permitted edge. It subtracts these units from the corresponding
supplies and demands and solves for the remaining payments.
Only the remainders $A(D,E)-1$ need to be stored. Thus an entry
of $30$ in the displayed matrix would be recorded as $29$, and
a stored zero on a permitted edge represents a payment of one.
The verifier restores the reserved units before checking the sums.

A successful search proves strict feasibility. If the reservation
were to fail, a positive real allocation could still exist with some
payments smaller than one in these units.

\paragraph{Checking every edge.}

The search represents a composition by its missing cuts. The verifier
enumerates compositions directly and constructs every permitted split
of each part. In particular a two has only one split. The verifier
recovers the factorial weights, requires each source row exactly once,
checks the number and positivity of its payments, and subtracts each
payment from the corresponding target demand. Every row must be
exhausted and every residual demand must vanish. As a further check,
the payments decreasing the run count from $m$ to $m-1$ must sum to
$(T/g)u_m$, with $u_m$ determined independently by \eqref{eq:u}.

\begin{center}
	\begin{tabular}{@{}lrrr@{}}
		\toprule
		Range & Rank pairs & Positive certificates & Permitted edges\\
		\midrule
		$3\leq n\leq20$, $\lfloor n/2\rfloor\leq j\leq n-2$
		&90&90&$4\,989\,299$\\
		$n=21$, $10\leq j\leq19$ &10&10&$5\,910\,772$\\
		$n=22$, $j=15,16$ &2&2&$1\,065\,900$\\
		\midrule
		Total &102&102&$11\,965\,971$\\
		\bottomrule
	\end{tabular}
\end{center}
Of these pairs, $62$ satisfy $S\leq T$ and $40$ satisfy $S>T$.
The verification is exhaustive in the coverage region through
$n=21$ for $k\geq2$. It establishes the conjecture for the listed
pairs only. In particular, the two additional certificates at
$n=22$ do not exhaust that size.

\subsection{Certifying failure of the canonical correction}
\label{sec:cert-sign}

At $(n,j,k)=(9,4,5)$ the preceding test gives a strictly positive
transport. Why, then, do two negative entries appear in
Section~\ref{sec:signed}? The first calculation allows any positive array
satisfying the constraints. The second asks whether one particular
procedure produces such an array.

We start from the canonical initialization. Each source receives the
reserve \eqref{eq:reserve} and divides each directional budget equally
among its children in that direction. Recall the corrected payment
from Section~\ref{sec:signed},
\[
 F_h(D,E)=F_0(D,E)\bigl(1+\barh_D-h(E)\bigr),\qquad
 \barh_D=\sum_{E^\prime\in\Tset}p_D(E^\prime)h(E^\prime).
\]
Here $\barh_D$ is the mean potential of the children of $D$ under
the initial row law. Since $F_0(D,E)>0$ on every permitted edge,
a payment becomes negative exactly when the potential at its target
exceeds this mean by more than one.

\paragraph{Exact solution at nine labels.}
A target with five blocks is determined, up to relabelling, by
four cuts among eight positions. There are therefore
$\binom84=70$ unknowns in the potential equation $Lh=b$.
Fixing one value at zero removes the additive ambiguity and leaves
a system of order $69$. Fraction-free elimination gives rational
potentials. Substitution checks the corrected margins and identifies
the negative entries. The two offending edges are reflections of
one another. One is
$\{1,3,5,6,7\}\to\{1,5,6,7\}$. On each, the initial payment $55080/331$ is
multiplied by a factor strictly between $-0.122540$ and $-0.122539$. The positive integer certificate for the same pair
in Subsection~\ref{sec:cert-flow} shows that the obstruction concerns
this particular correction.

\paragraph{A rational test for every edge.}
For larger systems it suffices to decide on which side of one
each difference lies. A bound on the error can settle this question even
when the exact solution is unknown. Start with a rational approximation
$v$ to the potential. For a target function $v$ put
$\bar v_D=\sum_E p_D(E)v(E)$. Using the exact residual $b-Lv$,
the number $d$ of targets and the least positive off-diagonal
conductance $c_*$, form
\[
\delta=\frac{(d-1)\lVert b-Lv\rVert_1}{2c_*},
\qquad z_{D,E}=v(E)-\bar v_D .
\]
The residual measures how far $v$ falls short of solving the
linear equations. By Section~\ref{sec:signed}, the largest difference
between two values of the error $h-v$ is at most $\delta$. Its value
at $E$ therefore differs from its weighted mean over the children of
$D$ by at most $\delta$. Consequently
\[
z_{D,E}-\delta\leq h(E)-\barh_D\leq z_{D,E}+\delta .
\]
Thus $z_{D,E}+\delta<1$ certifies a positive payment, whereas
$z_{D,E}-\delta>1$ certifies a negative payment. An interval
containing one would require a sharper calculation. Every recorded
edge passes one of the two strict tests. At nine labels the separate
residual calculation gives $\delta<5\cdot10^{-31}$.

Among the $56$ covered pairs with $k\geq2$ and $n\leq16$, exactly
the following six have negative entries. Here $\Lambda$ is the
largest value of $h(E)-\barh_D$ over permitted edges. The rounded values of
$\Lambda$ are included for orientation. The sign counts use the
rational bounds above.

\begin{center}
	\begin{tabular}{@{}rrrrr@{}}
		\toprule
		$n$ & $j$ & $k$ & $\Lambda$ (approx.) & Negative entries\\
		\midrule
		9&4&5&1.122540&2\\
		11&5&6&1.421118&28\\
		13&6&7&1.706743&138\\
		14&7&7&1.075272&18\\
		15&7&8&2.014112&662\\
		16&8&8&1.332577&180\\
		\bottomrule
	\end{tabular}
\end{center}

All six pairs admit strictly positive transports. Three further
potential records, for $(17,12,5)$, $(18,13,5)$ and $(19,13,6)$,
pass the positivity test. These bring the number of potential
records to $59$. The last also supplies the example in
Section~\ref{sec:signed} in which the maximum oscillation among
siblings exceeds one while $\Lambda<1$.

\subsection{Exact rank comparisons at the coverage boundary}
\label{sec:cert-ratios}

At the boundary $n=2j+1$ we prescribe the demands of targets
with one or two singletons. Consider first the left corner
$y=(1,1,3,2^{j-2})$ of Section~\ref{sec:completion}. In units of
one top source the demands in $Y_1$ and $Y_2$ are $d=3\gamma$
and $m=2\gamma$, respectively. Put $h=1-d$. The corner $y$ belongs
to $Y_2$. Its sole secondary
predecessor can supply at most $1/2$. Thus the top predecessor
must contribute whenever
\[
  m>\tfrac12
  \quad\Longleftrightarrow\quad
  4R_j(2j+1)>R_{j+1}(2j+1).
\]
This is the integer comparison behind the first threshold.
Why does the same comparison force a contribution from the
secondary parent? The first two columns of $Y_1$ require $2d$ from
the first two rows, whose combined supply is two. Thus
$R_2\le 2-2d=2h$, as in Section~\ref{sec:polygon}. The secondary parent must pay at least
\[
 [m-2h]_+=[2\gamma-2(1-3\gamma)]_+=4[m-1/2]_+.
\]
Both lower bounds become positive at the same index.
Theorem~\ref{thm:corner} proves that for $j\ge4$ they are separately
attainable. This last assertion requires the completion argument
of Subsection~\ref{sec:cert-pieces} below.

\paragraph{Computing the ranks in two ways.}

Recall that $R_b(t)$ counts ordered partitions of $t$ labels into
$b$ blocks. The generator uses the recurrence of
Subsection~\ref{sec:signs}. The verifier recomputes the same ranks
by counting surjections onto $b$ specified positions. Inclusion
and exclusion over the omitted positions gives
\[
R_b(t)=\sum_{a=0}^b(-1)^{b-a}\binom ba a^t .
\]
The two expressions count the same objects by different methods.
Comparing their integer values checks the ranks used to form
$\gamma$. The table also includes the two auxiliary estimates
needed to pass from the finite range to arbitrary $j$.

\begin{center}
	\begin{tabular}{@{}llr@{}}
		\toprule
		Quantity checked in Lemma~\ref{lem:ratioB} & Integer range & Values tested\\
		\midrule
		Lower bound for $g_{32}(t)$ & $32\leq t\leq110$ &79\\
		Lower bound for $f_{64}(t)$ & $64\leq t\leq319$ &256\\
		Rank ratio and signs of $\Delta_j^{(1)},\Delta_j^{(2)},\Delta_j^{(3)}$ & $3\leq j\leq255$ &253\\
		\bottomrule
	\end{tabular}
\end{center}

For clarity, the first five values of
$\gamma=R_j(2j+1)/R_{j+1}(2j+1)$ are
\[
\begin{array}{c|ccccc}
	j&3&4&5&6&7\\ \hline
	\gamma&43/200&74/331&11215/48951&291/1249&952777/4039680 .
\end{array}
\]
Each lies strictly between $3/14$ and $13/50$. The verifier
compares the recorded ratios with the surjection formula for the
entire finite range and explicitly tests these bounds from $j=8$
through $255$.

\paragraph{What the three signs decide.}
Recall from Section~\ref{sec:path} that the demand of a first-layer
column is $d=3\gamma$ and $h=1-d$. The first difference in Lemma~\ref{lem:ratioB} is the shortfall
$\Delta_j^{(1)}=m-1/2$ before the top payment. It is positive
precisely when that payment is compulsory. Section~\ref{sec:division}
asks whether equal division can cover the shortfall. With equal
first-layer commitments the payment is $(h-d/j)/(j-1)$.
With free commitments it is at most $2h/(j-1)$, by the bound
$R_2\le2h$ on the second row's remainder. Subtracting these
two amounts from the shortfall gives $\Delta_j^{(2)}$ and
$\Delta_j^{(3)}$, respectively. A positive difference means
that the corresponding rule leaves a deficit at the corner.

For each $j$ write $S=R_j(2j+1)$ and $T=R_{j+1}(2j+1)$.
Substituting $\gamma=S/T$ in Lemma~\ref{lem:ratioB} gives three
integer tests after multiplication by positive factors.
\begin{align*}
 2T \Delta_j^{(1)} &=4S-T,\\
 2j(j-1)T \Delta_j^{(2)} &=(4j^2+2j+6)S-j(j+1)T,\\
 2(j-1)T \Delta_j^{(3)} &=(4j+8)S-(j+3)T.
\end{align*}
The verifier computes the three differences in units scaled by $600$,
under the local names \file{A}, \file{E} and \file{H}.
None vanishes on the tested range. The first positive indices are
$29$, $53$ and $78$, respectively.

\paragraph{Why the finite comparison settles all later indices.}
Checking $j=28$ and $j=29$ in isolation would show a change of
sign without ruling out a later reversal. The direct computation
covers every $j$ through $255$. For $j\ge256$,
Subsection~\ref{sec:signs} expresses $\gamma$ and $1/\gamma$
as expectations, with the factor $j/(j+1)$ in the first identity.
The functions being averaged depend on the number $t$ of labels
in $32$ or $64$ blocks. This explains the two ranges of $t$
in the table.

Beyond $t=110$ the affine lower bound for $g_{32}$ is negative,
whereas $g_{32}$ is positive. From $t=320$ onward Jensen's
inequality gives the required bound for $f_{64}$. Taking expectations
now yields, for every $j\ge256$,
\[
 \tfrac14+\frac{1}{4\cdot255}<\gamma<\frac{13}{50}.
\]
In particular $\Delta_j^{(1)}>1/(2(j-1))$ and $2h<1/2$.
Even the upper bound $2h/(j-1)$ for the corner payment
under equal division is then smaller than the shortfall. All three differences remain
positive. No monotonicity assumption on $\gamma$ is needed.

\subsection{Finite allocations used in the two-layer proofs}
\label{sec:cert-pieces}

A lower bound on a corner payment gives a necessary condition.
To prove that the bound is sharp, we must show that a top array
attaining it can be completed at \emph{all} columns of $Y_2$.
A secondary source may serve several columns, so checking each
column separately could spend the same supply more than once.

For $j\ge4$, Lemma~\ref{lem:upper} resolves this difficulty by
constructing a single array $G$ that meets auxiliary demands $U_v$
simultaneously. Each corner receives $1/2$ and every other column
receives more than $m$. If the prescribed top array leaves residual
demand $r_v$ with $0\le r_v\le U_v$, multiplying column $v$ by
$r_v/U_v$ can only decrease the row loads. Thus one certificate
for the upper demands can serve many choices of top payments.
We explain how the required arrays are certified, beginning with
the exceptional size for which a different argument is needed.

\paragraph{The unit of mass.}
In the boundary certificates the unit of mass is $w_*/600$, where
$w_*$ is the weight of a top source in Section~\ref{sec:boundary}.
A top row therefore supplies $600$ units and a secondary row has
capacity $300$ or $400$. The amount $600m$ demanded by a second-layer
target may be rational. The auxiliary upper demands in
Lemma~\ref{lem:upper} were chosen to be integral in these units.

\paragraph{The exceptional case $j=3$.}
At $j=3$ there are three top rows of $600$ units each. Since
$\gamma=43/200$, each of the four first-layer columns requires
$600d=387$ units. The top rows must therefore send
\[
 3\cdot600-4\cdot387=252
\]
units to the second layer. Only the six words with adjacent ones
can receive a top payment, since their two ones can merge into a two.
These are the diagonal columns of Subsection~\ref{sec:three}.
Each of the twelve columns requires $600m=258$ units, so even a
column receiving all $252$ units still needs a secondary contribution.

For each of the six ways of
concentrating these units on a single diagonal column, the verifier
checks the twelve residual column equations, positivity of every
secondary payment and strict slack in each of the nine secondary
rows. The extreme distributions of the top payment need not themselves
come from feasible paths. They are used only to specify residual
demands. The six allocations suffice because every nonnegative
distribution of the $252$ units is a convex combination of these
six vectors. The same combination of the allocations meets its
residual demands and preserves strictness. The uniform payment of
$42$ units to each diagonal column is also checked separately.
An alternative verification examines all $2^{12}-1=4095$ nonempty
sets of target columns as described in Subsection~\ref{sec:three}.

\paragraph{The four complete secondary networks.}
For $4\leq j\leq7$ each distinct secondary source word has a single
capacity, even when it supplies several columns. The verifier
reconstructs the permitted incidences from the words and checks
the four allocations of Section~\ref{sec:grids}. Their totals,
in increasing order of $j$, are
\[
8132,\quad16550,\quad32736,\quad52392 .
\]
For example, at $j=4$ the two corners require $300$ units apiece
and the other $28$ columns require $269$ apiece, giving
$2\cdot300+28\cdot269=8132$. Each total equals the sum of the
corresponding upper demands.
Feasibility of the displayed allocations therefore also establishes
optimality for those four auxiliary networks.

\paragraph{The bounded pieces for $j\geq8$.}
Remove the two ones of a second-layer word and record the two
gaps into which they must be reinserted. As in Section~\ref{sec:grids},
partition the $j$ gaps into intervals of eight, appending any
remainder to the last interval. Two gaps in the same interval
give a point of a triangle, since we put them in increasing order
and allow equality. Two gaps in distinct intervals give a point
of a rectangle.

For example, at $j=17$ the intervals have lengths eight and nine.
For each fixed position of the three we obtain two triangles and
one $8$ by $9$ rectangle. At a cut between the intervals the proof
assigns $200$ units to each neighbouring diagonal endpoint. Thus
an endpoint requiring $312$ units needs only $112$ from its triangle.
The data for a piece must specify which ends are produced by such
cuts and where the three lies relative to the physical ends.

There are eight possible lengths, from $8$ to $15$. For a triangle
the four states at each end give $4^2-2^2=12$ admissible pairs,
since the mark cannot be near both ends. For a rectangle the two
lengths are chosen independently and there are three cases for
the mark. These counts give the following list, which the verifier
reconstructs and checks for omissions and repetitions.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Shape & Length choices & States per choice & Networks & Resources\\
\midrule
Triangle & $8$ & $12$ & $96$ & $12\,096$\\
Rectangle & $8^2$ & $3$ & $192$ & $46\,368$\\
\midrule
Total &&& $288$ & $58\,464$\\
\bottomrule
\end{tabular}
\end{center}

A resource represents the part of a source's capacity assigned
to two neighbouring target words. A source containing two threes
appears in two grids. Its two budgets together may use at most
its supply of $400$ units.

For a resource $e$ joining vertices $v$ and $v'$, let $c_e$ be the
budget assigned by the construction and $a_{e,v},a_{e,v'}$ its
two recorded payments. Let $d_v$ be the demand remaining at $v$
after subtraction of the payments already made across interval boundaries. On every
piece the verifier reconstructs the resources and their endpoints,
the budgets and the demands. It then checks
\[
a_{e,v},a_{e,v'}\in\mathbb Z_{\geq0},\qquad
a_{e,v}+a_{e,v'}\leq c_e,\qquad
\sum_{e\ni v}a_{e,v}=d_v .
\]
Each expected resource must occur once, with the correct endpoints
and budget. These comparisons verify the proposed allocation directly.
They require no calls to the flow solver that produced it.

\paragraph{Why a finite list suffices.}
The proof in Section~\ref{sec:grids} assigns each vertex to one
piece, accounts for crossing credits, and distributes the capacity
of each shared source between its occurrences. The resulting local
budgets dominate the budgets used in the certified pieces. We can
therefore use a certified allocation each time its piece occurs,
regardless of the number of occurrences. Restoring the crossing
credits gives the upper allocation of Lemma~\ref{lem:upper}.

Returning to the column rescaling at the start of this subsection,
Theorem~\ref{thm:fixed} also explains how to preserve strict
positivity. When $0<r_v<U_v$ at every column, the rescaling leaves
room to reserve a small positive amount on every secondary edge.
The resulting completion works for real top payments. This is how
the finite integer allocations enter the proof of the entire
polygon in Theorem~\ref{thm:corner}.

\subsection{Checking the constructions on words and labelled faces}
\label{sec:cert-controls}

The preceding subsection explains why the same $288$ networks
can be used for arbitrarily large $j$. We can also check particular
instances by going back to ordered partitions. Three questions
arise as we pass from the corner polygon to equal division and
finally to individual labelled covers.

\paragraph{Can the corner payments be realized on the original words?}
A source with two threes appears in two grids but corresponds to
a single row of the original array. Charging that row directly
tests whether the two uses of its supply are compatible.
We carry out this check at the fifteen values
\[
j\in\{3,4,5,6,7,8,15,16,17,28,29,52,53,77,78\}.
\]
The list includes $j=15,16,17$ around the first subdivision of the
gaps into two intervals, as well as the last negative and first
positive indices for each sign test in Lemma~\ref{lem:ratioB}.

For each point $(p,q)$ tested directly, the construction deducts the
two corner payments from their source budgets and target demands.
At $j=3$ both debits concern the same source. The remaining
network must fill the reduced demands using the reduced budgets.
This is a way to ask for a particular point of the polygon while
leaving all other payments free. The dummy column of
Section~\ref{sec:essential} accounts for unused secondary supply.
The verifier reconstructs the permitted splits, restores the prescribed
payments and checks the original row and column conditions. For a convex combination of verified points we can combine their
arrays with the same coefficients. The table counts the two ways of
certifying points across the fifteen sizes.

\begin{center}
	\begin{tabular}{@{}lrrr@{}}
		\toprule
		Points in the proposed projection & Direct arrays & Convex combinations & Total\\
		\midrule
		Vertices &61&0&61\\
		Additional points &55&36&91\\
		\midrule
		Total &116&36&152\\
		\bottomrule
	\end{tabular}
\end{center}

For the $36$ combinations the verifier checks the rational
coefficients and the resulting coordinates. Feasibility follows
by convexity. A further $63$ points outside the proposed projection
are excluded by explicit inequalities, including nonnegativity,
the demand or capacity at a corner, the two-row bound and the bound
on $p+q$. The separate check of the placement of the pieces for
$8\leq j\leq78$ examines $9\,172\,632$ resource occurrences and
$30\,912$ crossing credits. These checks test the translation between
words and grids. The proof for all $j$ uses the assembly in
Section~\ref{sec:grids}.

\paragraph{How long can every top row divide its remainder equally?}
In Section~\ref{sec:division} we impose an additional rule. After
row $i$ has paid its two first-layer neighbours, it sends
$R_i/(j-1)$ to each of its $j-1$ second-layer children.
The first-layer payments determine $R_i$, so changing those
payments can change the answer even when equal division is retained.

The verifier checks one choice of first-layer payments and the
resulting equal shares for each of the $75$ values $3\le j\le77$.
For $3\le j\le52$ all top rows commit the same total to $Y_1$.
For $53\le j\le77$ the construction increases the amounts available
in rows $2$ and $j-1$ by varying the first-layer commitments.
In both ranges the verifier checks the row equations, positivity
on the top edges and positive residual demands. At each corner the
residual must also be less than the secondary capacity $1/2$.
Theorem~\ref{thm:fixed} supplies the strict secondary completion for
$j\ge4$, and Lemma~\ref{lem:residual} does so for $j=3$.

At $j=53$ the difference between the two rules can be seen
directly. Measure payments in millionths of a top row and round
down. The equal share under equal commitments is $4402$,
whereas the minimum required at the corner is $4524$.
The construction of Section~\ref{sec:division} raises the corner
share to $6939$ by changing the first-layer payments. At $j=78$
even the upper bound for the share under free commitments is
only $6249$, below the required $6264$.

The rounded figures illustrate the two obstructions. To reproduce
them, put $C=(h-d/j)/(j-1)$ and $P=2h/(j-1)$ as in
Section~\ref{sec:division}. The share in the modified allocation at
$j=53$ is $(P+\Delta_j^{(1)})/2$. Multiply this share, $C$, $P$
and $\Delta_j^{(1)}$ by $10^6$ before taking integer parts.
The tests themselves use exact fractions. To exclude every
later index we use the signs of $\Delta_j^{(2)}$ and $\Delta_j^{(3)}$
from Lemma~\ref{lem:ratioB}. A failed search for payments would
not establish either impossibility.

\paragraph{Which labelled covers can carry a prescribed corner payment?}
We now fix $p=q=\gamma$, as in Theorem~\ref{thm:label}, and keep
the total paid by each labelled parent unchanged. Fixing the ordered
tail of pairs leaves five labels. Each of the $20$ ordered pairs
$(A,B)$ of distinct labels gives a target with two possible parents.
An orientation of the edge $\{A,B\}$ decides which parent pays the
target beginning with $A|B$ and makes the complementary choice
for $B|A$.

There are $\binom52=10$ edges and hence $2^{10}$ orientations.
The verifier finds $24$ in which each label has outdegree two.
We now measure payments in units of one labelled source, so that
the demand at a labelled target is $\gamma$.
For a target beginning with $A|B$ the unordered-pair parent pays
if $A$ points to $B$. Otherwise the first-label parent pays.
Each unordered pair therefore pays once. For a fixed $A$, exactly
two other labels point to $A$, so its first-label parent pays twice.
For each regular orientation the verifier checks that every target receives $\gamma$,
each unordered-pair parent pays $\gamma$ and each first-label
parent pays $2\gamma$. Reversing all arrows preserves these totals
and switches the paying parent at every target. Thus any specified
cover is omitted in one of the two allocations.

The proof needs only one such orientation and its reversal.
Section~\ref{sec:tournaments} constructs one by arranging the five
labels cyclically. The enumeration checks all the choices on those
five labels. The reason the construction works for every $j\ge4$
is that fixing the tail always leaves exactly five labels and the
redistributions for different tails preserve the parent totals
independently.

\subsection{Replaying the certificates and regenerating the data}
\label{sec:cert-replay}

A reader with a proposed allocation in hand can check its sums
without knowing how the allocation was found. This is what we mean
by \emph{replaying} a certificate. A different question is whether
running the original construction again produces the same data.
We call this \emph{regeneration}. The two procedures are available
separately so that checking the proof does not require repeating
the search.

The working supplement contains the generators, the data and the
verification programs. We use Linux and CPython~3.12 with the
standard library. Python assertions must be enabled. All comparisons
deciding whether a mathematical condition holds use integer or
rational arithmetic. Rounded displays, elapsed times and memory
measurements have no role in these decisions.

\paragraph{Certificate replay.}
From the root directory of the supplement, run
\begin{verbatim}
	python3 -B verify.py
\end{verbatim}
The program first checks the file digests listed in
\file{SHA256SUMS.txt}. This identifies the data being tested.
The mathematical checks then reconstruct the constraints and
evaluate the certificates. The principal files are grouped as follows.

\begin{center}
	\begin{tabular}{@{}ll@{}}
		\toprule
		Records in \file{ranks/records/} & Contents\\
		\midrule
		\file{sharp.jsonl}, \file{sharp21.jsonl}, \file{band.jsonl} &
		$90+10+2$ positive rank flows\\
		\file{canonical.jsonl}, \file{poissonband.jsonl} &
		$56+3$ potential records\\
		\file{exact9.json} & Exact nine-label solution\\
		\file{geometry.json} & Small exchange and coupling checks\\
		\midrule
		Files in \file{boundary/certificates/} & Contents\\
		\midrule
		\file{ranks.json.gz}, \file{equal.json.gz} & Rank comparisons and equal division\\
		\file{three.json}, \file{local.json.gz} & Exceptional case and bounded pieces\\
		\file{upper*}, \file{direct*}, \file{flow*}, \file{paths*} & Allocations and tests on words\\
		\file{tournaments.json} & Labelled support checks\\
		\bottomrule
	\end{tabular}
\end{center}

The rank records identify the compressed files containing the
payments and potentials. The replay also recomputes the exact solution at nine
labels and checks two arguments from earlier sections.

At $(n,j,k)=(16,11,5)$ the nine sources in
Proposition~\ref{prop:obstruction} have only one downward child
apiece, and it is the same target for all nine. The verifier
reconstructs those sources and adds their prescribed reserves.
The sum exceeds the target capacity. Yet the rank certificate at
this size is positive. As in the nine-label example, a restriction on the
construction can prevent it from finding a feasible transport.

For the exchange argument the program checks $15\,954$ safe
insertions through $n=11$. These examples test the coupling in
Lemma~\ref{drift}. The estimate for arbitrary size and the use
of a common return rate of $2/3$ in Theorem~\ref{thm:large}
follow from the analytical argument in Section~\ref{sec:harmonic}.

\paragraph{Testing the verifier.}
The boundary verifier is also tested with eight deliberate alterations
to copies of the data. In one test a unit of payment is moved between
two sources serving the same column. The column total and both
prescribed corner payments are unchanged, but two row sums are
incorrect. The verifier must reject this alteration, as it must
reject a missing rectangle or a changed resource budget. These
tests exercise the verifier itself.

\paragraph{A shorter replay.}
The shorter command \file{python3 -B verify.py --quick} retains the exact nine-label calculation, the small exchange
checks, the finite boundary comparisons, the bounded pieces and
the smaller direct tests. It omits the collections of rank flows
and potentials, the larger direct graphs and the sweep of placements
through $j=78$.

\paragraph{Regeneration of boundary data.}
From the same root directory, choose a
destination that does not already exist and run
\begin{verbatim}
	bash boundary/PFL_RA11_Reproduce.sh ../boundary-new standard
\end{verbatim}
The standard procedure regenerates $145$ of the $165$ boundary
certificate files and compares their contents after decompression.
It reuses the remaining $20$ files for the direct calculations at
$j=52,53,77,78$ and verifies them against the original constraints.
To regenerate those files as well, use the same command with
\file{full} in place of \file{standard} and a fresh destination.
In either mode the mathematical test is whether the payments satisfy
the prescribed constraints.

No formal proof-assistant certification is claimed.

Returning to the corner at $j=29$, the rank comparison forces
positive mass in each class. The completion argument provides
an array for which the two classes contribute equally. Reversing
a tournament then allows us to omit a chosen labelled cover.
All three conclusions concern the first two target layers.
Whether the resulting allocations can be extended to all remaining
targets is a further transport problem.

\section{Two conjectures at the coverage boundary}
Conjecture~\ref{conj:transport} asks for a strictly positive transport.
At $n=2j+1$, which payments can we prescribe in advance?
We first fix all top payments and add one target layer.
We then fix only the two corner payments and include every target layer.
As in Section~\ref{sec:boundary}, each source in $X_0$ supplies one unit.

\begin{conjecture}[Extension to the third target layer]\label{conj:third}
Let $j\ge4$. Fix any payments from $X_0$ that admit a two-layer
completion under Theorem~\ref{thm:fixed}. Keeping these payments
fixed and allowing the payments from $X_1$ to vary, one can meet
every demand in $Y_1\cup Y_2\cup Y_3$ by nonnegative payments on
permitted edges, exhausting every source in $X_1$ and respecting
the supply bound at every source in $X_2$.
\end{conjecture}

\begin{conjecture}[Corner projection for full transport]\label{conj:fullcorners}
For every $j\ge3$, the projection of the polytope of nonnegative
normalized singleton transports between the two full ranks onto
the corner payments $(p,q)$ is exactly the polygon $\mathcal P_j$
in~\eqref{eq:poly}.
\end{conjecture}

\section*{Acknowledgments}
I warmly thank Andr\'es Aguilera for his personal communication and
for the opportunity to study the relation between his matching
arguments and transport with a prescribed set of covers.
I used \mbox{ChatGPT} as the mathematical interlocutor in exploring the
questions and preparing the manuscript. Codex assisted with
independent mathematical checks, exact computations and the preparation
of reproducible certificates. I retain responsibility for the
mathematical arguments and the text.


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\bibitem{aguileraA} A. Aguilera, \emph{Hall's Condition and the Sperner Property
for the Permutohedron}, version 1.1.1, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.24641338}{doi:10.5281/zenodo.24641338}.
\bibitem{aguileraC} A. Aguilera, \emph{Hall matchings and the Sperner property
in finite Coxeter complexes}, Hexagon 2612.08964v1 (2026).
\url{https://hexagonmath.org/2612.08964v1}.
\bibitem{bona} M. B\'ona and I. Mez\H{o}, Real zeros and partitions without
singleton blocks, \emph{European J. Combin.} 51 (2016), 500--510.
\bibitem{brenti}
F. Brenti, \emph{Unimodal, Log-Concave and P\'olya Frequency
	Sequences in Combinatorics},
Memoirs of the American Mathematical Society,
81, no.~413 (1989).
\bibitem{efron} B. Efron, Increasing properties of P\'olya frequency
functions, \emph{Ann. Math. Statist.} 36 (1965), 272--279.
\bibitem{beta} J. Gismatullin and P. Tardivel, Beta distribution and
associated Stirling numbers of the second kind, \emph{Probability and
Mathematical Statistics} 44 (2024), 119--132.
\bibitem{gkp1994}
R.~L. Graham, D.~E. Knuth and O. Patashnik,
\emph{Concrete Mathematics: A Foundation for Computer Science},
2nd ed., Addison-Wesley, 1994.
\bibitem{hoggar} S. G. Hoggar, Chromatic polynomials and logarithmic
concavity, \emph{J. Combin. Theory Ser. B} 16 (1974), 248--254.
\bibitem{janson} S. Janson, Simply generated trees, conditioned
Galton--Watson trees, random allocations and condensation,
\emph{Probability Surveys} 9 (2012), 103--252.
\bibitem{karlin} S. Karlin, \emph{Total Positivity}, Vol. I, Stanford
University Press, 1968.
\bibitem{patil} G. P. Patil and C. R. Rao, Weighted distributions and
size-biased sampling with applications to wildlife populations and human
families, \emph{Biometrics} 34 (1978), 179--189.
\bibitem{pinkus}
A. Pinkus, \emph{Totally Positive Matrices},
Cambridge Tracts in Mathematics, vol.~181,
Cambridge University Press, 2010.
\bibitem{rossi2026cuts}
G. Rossi, Beyond geometric lattices: pseudo-atoms and redundant
join representations in the face lattice of the permutohedron,
arXiv:2611.25741 [math.CO] (2026).
\bibitem{rossi} G. Rossi, Hall's condition between adjacent levels of the
face lattice of the permutohedron, arXiv:2611.34537v1 (2026).
\bibitem{rossi2026atomic}
G. Rossi, \emph{Atomic size and weighted Sperner theory
	in the partition lattice},
Hexagon preprint, 2612.06559v1 (2026).
\bibitem{saumard} A. Saumard and J. A. Wellner, Log-concavity and strong
log-concavity: a review, \emph{Statistics Surveys} 8 (2014), 45--114.
\bibitem{shaked} M. Shaked and J. G. Shanthikumar, \emph{Stochastic Orders},
Springer, 2007.
\bibitem{shanthikumar} J. G. Shanthikumar and D. D. Yao, The preservation
of likelihood ratio ordering under convolution, \emph{Stochastic Process.
Appl.} 23 (1986), 259--267.
\end{thebibliography}
\endgroup
\end{document}